\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=35mm]{geometry}
\usepackage{amssymb,mathtools}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Euler Characteristics of Out(F\_n) and Aut(F\_n)},pdfauthor={Toshiyuki Akita}}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\DeclareMathOperator{\Out}{Out}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Log}{Log}
\DeclareMathOperator{\Arg}{Arg}
\DeclareMathOperator{\Rea}{Re}
\DeclareMathOperator{\Ima}{Im}
\newcommand{\orb}{\mathrm{orb}}
\newcommand{\dd}{\,d}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}

\newcommand{\ii}{\mathrm i}
\newcommand{\Zrel}{Z_{\mathrm{rel}}}

\title[Euler characteristics of free-group automorphisms]{Euler Characteristics of $\Out(F_n)$ and $\Aut(F_n)$}
\author{Toshiyuki Akita}
\address{Department of Mathematics, Faculty of Science, Hokkaido University, Sapporo, 060-0810 Japan}
\email{akita@math.sci.hokudai.ac.jp}
\date{January 3, 2027. Revised preliminary manuscript.}
\begin{document}
\begin{abstract}
Let $a_n$ and $c_n$ denote the orbifold Euler characteristics of $\Out(F_{n+1})$ and $\Aut(F_{n+1})$, respectively, for $n\geq1$.
Consider the Sophomore's dream function $f(z)=\sum_{j\geq1}z^j/j^j$.
For $\Rea s>1$, define $Z_f(s)$ as the sum of $(-\rho)^{-s}$ over all nonzero zeros $\rho$ of $f$, counted with multiplicity, using the principal logarithm.
We give an argument that $Z_f$ extends to an entire function and that
\[
 a_n=\frac{(-1)^{n+1}}{ne^n}Z_f(-n),\quad
 c_n=\frac{(-1)^n}{e^n}Z_f(-n).
\]
Using weighted sums over forested graphs, we identify the coefficients of the formal series $\exp(\sum_{n\geq1}a_nt^n)$ with those in the asymptotic expansion of $f(z)/z$ after removing its leading factor.
We also give a finite formula in Hurwitz zeta values, a nonnegative rational matrix formula, and formal generating functions from graph decompositions.
Using the Landau function, we obtain integral and moment representations and explicit Borel--Laplace sums of the Euler characteristic series.
As consequences, we obtain strict total positivity of the associated Hankel matrices and give alternative proofs of known sign, growth, and denominator results.
The arguments were developed primarily by AI under the author's direction.
Pending verification by human experts, the author presents the principal results as well-supported conjectures.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\hypersetup{bookmarksdepth=2}
\tableofcontents

\section{Introduction}
Let $F_r$ denote the free group of rank $r$.
We use the orbifold (or virtual) Euler characteristic $\chi_{\orb}$.
If a group $G$ has a torsion-free subgroup $H$ of finite index with a finite classifying space $BH$, then $\chi_{\orb}(G)=\chi(H)/[G:H]$, where $\chi(H)=\sum_{i\geq0}(-1)^i\dim_{\mathbb Q}H_i(BH;\mathbb Q)$ is the ordinary Euler characteristic of $BH$.

Special values of the Riemann and Dedekind zeta functions occur in formulas for the orbifold Euler characteristics of several classes of groups.
Harer and Zagier \cite{HZ} expressed the orbifold Euler characteristic of the mapping class group of the closed orientable surface of genus $g$ with one marked point as $\zeta(1-2g)$ for $g\geq1$.
For a related matrix-integral approach, see Penner \cite{Penner}.
Kontsevich \cite[Appendix D]{Kontsevich} also gave a proof of the Harer--Zagier formula.
Harder's formula for arithmetic groups \cite[Section 2.2]{Harder}, specialized to the symplectic group, gives
\[
 \chi_{\orb}(\operatorname{Sp}_{2g}(\mathbb Z))=\prod_{j=1}^g\zeta(1-2j)\quad(g\geq1).
\]
Another example arises from Teichm\"uller curves of genus two.
If $D>1$ is a positive fundamental discriminant with $D\not\equiv1\pmod8$, the Teichm\"uller curve $W_D$ is connected, and Bainbridge's formula \cite[Theorem 1.1 and the following remark]{Bainbridge} gives $\chi(W_D)=-9\zeta_{\mathbb Q(\sqrt D)}(-1)$.
This is the orbifold Euler characteristic of its orbifold fundamental group, since the curve is uniformized by the hyperbolic plane.
It is natural to ask whether analogous formulas hold for $\Out(F_r)$ and $\Aut(F_r)$.

Smillie and Vogtmann \cite{SV,SV2} gave a formal generating function and established arithmetic results for the Euler characteristics of $\Out(F_r)$.
Borinsky and Vogtmann \cite{BV} (hereafter BV) proved strict negativity for $r\geq2$ and determined the leading asymptotics.
They also related these Euler characteristics to the gamma and Lambert $W$ functions.
A different weighting of graphs in their work gives special values of the Riemann zeta function.
The purpose of this paper is to express the Euler characteristics of $\Out(F_r)$ and $\Aut(F_r)$ as special values of a zeta function, and to give explicit representations of their generating functions.

For $n\geq1$ put
\[
 a_n\coloneqq\chi_{\orb}(\Out(F_{n+1})),\quad
 c_n\coloneqq\chi_{\orb}(\Aut(F_{n+1})),\quad m_n\coloneqq-a_n .
\]
Since a free group of rank at least two has trivial center, the kernel of the natural epimorphism $\Aut(F_{n+1})\to\Out(F_{n+1})$ is isomorphic to $F_{n+1}$.
Multiplicativity of the orbifold Euler characteristic and $\chi(F_{n+1})=-n$ give $c_n=-na_n$.

Our main result uses the entire function
\[
 f(z)\coloneqq\sum_{j\geq1}\frac{z^j}{j^j}
 =z\int_0^1\exp(-zx\log x)\dd x,
\]
known as the Sophomore's dream function (see Irkhin \cite{Irkhin}).
Let $\rho$ range over all nonzero zeros of $f$, counted with multiplicity.
Since $f(z)/z>0$ for positive real $z$, none of these zeros lies on the positive real axis.
The series $Z_f(s)=\sum_\rho(-\rho)^{-s}$, with the principal logarithm used in each term, converges absolutely for $\Rea s>1$.
It extends to an entire function on $\C$.
Theorem~\ref{thm:zero} states that, for every $n\geq1$,
\begin{align*}
 \chi_{\orb}(\Out(F_{n+1}))&=\frac{(-1)^{n+1}}{ne^n}Z_f(-n),\\
 \chi_{\orb}(\Aut(F_{n+1}))&=\frac{(-1)^n}{e^n}Z_f(-n).
\end{align*}
Thus each Euler characteristic is given by a single special value of a function defined without reference to these groups.
Appendix~\ref{app:spectral} realizes $Z_f$ as the spectral zeta function of a differential operator.

In rank one, $F_1\cong\mathbb Z$, so $\Aut(F_1)=\Out(F_1)\cong\mathbb Z/2\mathbb Z$; their orbifold Euler characteristic is $1/2$.
In rank two, the action on the abelianization gives the classical isomorphism $\Out(F_2)\cong\operatorname{GL}_2(\mathbb Z)$ of Nielsen \cite{Nielsen}.
Since $\operatorname{SL}_2(\mathbb Z)=\operatorname{Sp}_2(\mathbb Z)$ has index two in $\operatorname{GL}_2(\mathbb Z)$, Harder's formula gives $a_1=-1/24$, and hence $c_1=1/24$.
We put $c_0\coloneqq1/2$.

For the proof of the main formulas and the study of the generating functions, we use the following formal series.
\[
 Y(t)\coloneqq\sum_{n\geq1}a_nt^n,\quad
 C_{\rm form}(t)\coloneqq\sum_{n\geq1}c_nt^n,\quad
 B(t)\coloneqq\exp Y(t)=\sum_{j\geq0}b_jt^j .
\]

The connection between the groups and $f$ is explained by the power series $\phi(x)=(1+x)\log(1+x)-x$.
In the forest formula of Smillie and Vogtmann, contraction of the forest gives the vertex series $x^2/2-\phi(x)$.
In the integral defining $f$, the substitution $u=(1+x)/e$ gives $-u\log u=(1-\phi(x))/e$.
Consequently the same series $\phi$ determines the coefficients of the asymptotic expansion of $f(z)/z$.
The contributions from all forested graphs give the series $B(t)$, and taking the logarithm $Y(t)=\log B(t)$ selects the contributions from connected graphs.
Consequently, the coefficient of $z^{-n}$ in the logarithmic asymptotic expansion of $f(z)/z$ is $e^na_n$.
A Mellin integral and analytic continuation then identify the resulting coefficients with the negative integer values of $Z_f$.
The combinatorial part of the argument is also useful on its own.
In Section~\ref{sec:finite}, formal identities give a finite formula in the values $\zeta(-k,1/2)$ of the Hurwitz zeta function and a nonnegative rational matrix formula, neither of which requires the Euler characteristics of groups of smaller rank.
We also relate the two graph sums studied by BV and derive formal generating functions from the block decomposition of a graph.

Our second objective is to give analytic representations of the generating functions.
The ordinary series $Y$ and $C_{\rm form}$ have radius of convergence zero.
Define their Borel transforms by
\[
 \widehat Y(z)=\sum_{n\geq1}\frac{a_n}{n!}z^n,\quad
 \widehat C(z)=\sum_{n\geq1}\frac{c_n}{n!}z^n.
\]
Both converge for $|z|<1$ and extend holomorphically to $\C\setminus[1,\infty)$.
In Section~\ref{sec:borel} we express their Borel--Laplace sums in the negative real direction in terms of the Landau function
\[
 L(w)=\frac1\pi\int_0^\infty e^{-u\log u-wu}\sin(\pi u)\dd u.
\]
More precisely, for $p>0$ we obtain
\begin{align*}
 \mathcal S_\pi Y(-1/p)&=p+\tfrac12\log(2\pi/p)+\log L(-1-\log p),\\
 \mathcal S_\pi C_{\rm form}(-1/p)&=p\,\frac{d}{dp}\bigl(\mathcal S_\pi Y(-1/p)\bigr).
\end{align*}
Here $\mathcal S_\pi$ denotes the Borel--Laplace sum defined in Section~\ref{sec:borel}.
The same function $L$ yields a probability distribution on $(0,\infty)$ whose moments give the Euler characteristics (Section~\ref{sec:landau}).
If $U_0$ has this distribution, then $a_n=-\E[U_0^n]/(2n)$ and $c_n=\E[U_0^n]/2$.

The formulas lead to relations between Euler characteristics in different ranks.
In Section~\ref{sec:tpall} we prove strict total positivity of the Hankel matrices associated with the sequences $(m_{n+1})_{n\geq0}$ and $(c_n)_{n\geq0}$ by an algebraic argument.
We also obtain inequalities between Euler characteristics and between the special values of $Z_f$.
Section~\ref{sec:known} gives alternative proofs of the sign and leading asymptotic formulas of BV and of the denominator theorem of Smillie and Vogtmann.
These are applications of the new formulas rather than the main results of the paper.
Detailed analytic arguments and further results, including asymptotics for Hankel determinants and the homotopy types of certain relative quotients of configuration spaces, are given in the appendices.

The first version of this paper relied largely on analytic arguments.
To make the paper more accessible to readers in topology, algebra, and combinatorics, we have replaced several analytic proofs with algebraic or combinatorial proofs.
We have also added new results on graph decompositions and the homotopy types of certain relative quotients of configuration spaces.
The paper has been reorganized to emphasize our main results expressing the Euler characteristics in terms of special values of the zeta function associated with the zeros of the Sophomore's dream function.

\section{Special values of \texorpdfstring{$Z_f$}{Zf}}\label{sec:zero}
\subsection{The main theorem}
\begin{theorem}\label{thm:zero}
Let $\rho$ range over the nonzero zeros, counted with multiplicity, of the entire function
\[
 f(z)\coloneqq\sum_{k\geq1}\frac{z^k}{k^k}
     =z\int_0^1\exp(-zx\log x)\dd x.
\]
Using the principal logarithm, define
\[
 Z_f(s)\coloneqq\sum_{\rho\ne0}(-\rho)^{-s},\quad \Rea s>1.
\]
The series converges absolutely, and $Z_f$ extends to an entire function on $\C$.
For every $n\geq1$,
\begin{equation}\label{eq:zero}
 a_n=\frac{(-1)^{n+1}}{ne^n}Z_f(-n),\quad
 c_n=\frac{(-1)^n}{e^n}Z_f(-n).
\end{equation}
\end{theorem}

The values in \eqref{eq:zero} are obtained by analytic continuation, not by substituting negative integers into the defining sum over zeros.
For direct rational computation, Section~\ref{subsec:hurwitz} gives a finite alternative.
We first establish identities in formal power series using forested graphs, and then pass to the asymptotic expansion and analytic continuation.
\subsection{Forested graphs and Euler characteristics}\label{subsec:forests}
The forest formula expresses $a_n$ in terms of a finite sum over connected graphs.
Our aim is to compute the coefficients $b_j$ of $B(t)=\exp Y(t)$ by counting forested graphs, without using an asymptotic expansion.
This construction is based on the forest formula of Smillie and Vogtmann \cite[(1.12)]{SV}; compare also \cite[Section 4]{BVQ}.
We regard a graph as a finite set of vertices and a finite set of half-edges, with an incidence map to the vertices and a fixed-point-free involution pairing the half-edges into edges.
In particular, loops and multiple edges are allowed, and automorphisms include permutations of half-edges.
For a connected graph $\Gamma$ let $e(\Gamma)$ and $v(\Gamma)$ denote its numbers of edges and vertices, and let $|\Gamma|\coloneqq e(\Gamma)-v(\Gamma)=b_1(\Gamma)-1$ be its degree.
A forest $F$ in $\Gamma$ is a spanning subgraph with no cycles.
Let $|F|$ denote the number of edges of $F$, and put $\tau(\Gamma)=\sum_F(-1)^{|F|}$.
The forest formula for rank $n+1\geq2$ is
\begin{equation}\label{eq:forestsum}
 a_n=\sum_{e(\Gamma)-v(\Gamma)=n}\frac{\tau(\Gamma)}{|\Aut(\Gamma)|},
\end{equation}
where the sum runs over connected isomorphism classes with all vertex valences at least three.
The original formula restricts to graphs without separating edges; allowing separating edges does not change the sum, since inserting or deleting a fixed separating edge pairs forests with opposite signs.
The orbit--stabilizer formula expresses each summand as the sum of $(-1)^{|F|}/|\Aut(\Gamma,F)|$ over the orbits of forests.

For a formal series in a variable $t$, the notation $[t^j]$ means extraction of its coefficient of $t^j$.
For a formal variable $t$ define the linear operation $\mathcal G_t$ by $\mathcal G_t(x^{2m})=(2m-1)!!t^m$ and $\mathcal G_t(x^{2m+1})=0$, with $(-1)!!=1$.
It counts pairings of labelled half-edges.
Put
\[
 \phi(x)\coloneqq(1+x)\log(1+x)-x,\quad V(x)\coloneqq x^2/2-\phi(x).
\]
For an indeterminate $\alpha$, define
\begin{equation}\label{eq:rootB}
 B_\alpha(t)\coloneqq\mathcal G_t\bigl((1+x)^\alpha\exp(V(x)/t)\bigr)
 =\sum_{j\geq0}b_j(\alpha)t^j.
\end{equation}
The operation is interpreted coefficientwise.
Suppose that a term of degree $m$ from $(1+x)^\alpha$, multiplied by a term from $V^l$, contributes to the coefficient of $t^j$.
Its total degree in $x$ is $2(j+l)$ and is at least $3l+m$.
Hence $l+m\leq2j$.
Thus the coefficients are polynomials in $\alpha$ with rational coefficients, of degree at most $2j$, and $b_0(\alpha)=1$.

\begin{lemma}\label{lem:forestcoef}
We have $B_0(t)=B(t)$ and $[\alpha]B_\alpha(t)=0$.
Furthermore,
\begin{equation}\label{eq:rootshift}
 B_{\alpha+1}(t)=(1+(\alpha+1/2)t)B_\alpha(t)-t^2 B'_\alpha(t).
\end{equation}
\end{lemma}
\begin{proof}
Contract the selected forest edges in a forested graph, retaining each contracted tree with its incident external half-edges.
Use $x$ to count labelled external half-edges in an exponential generating function.
A branch entered along a selected edge has a factor $-1$ and at least two remaining branches; a leaf consists of a single external half-edge.
Consequently the series $L_*(x)$ for a branch satisfies $L_*=x-(e^{L_*}-1-L_*)$, hence $L_*=\log(1+x)$.
For a tree with an external half-edge distinguished, the remaining branches at its incident vertex form an unordered set of at least two branches.
The series for unrooted trees with external half-edges therefore has derivative $e^{L_*}-1-L_*=x-L_*$ and constant term zero; it is $V(x)$.
In particular its weight for $d$ labelled external half-edges is $d![x^d]V=(-1)^{d-1}(d-2)!$ for $d\geq3$.
Give each edge a factor $t$, each vertex a factor $t^{-1}$ and each selected forest edge an additional sign $-1$.
The net power of $t$ contributed by the vertices and selected edges of each tree is $t^{-1}$.
The remaining half-edges are paired by $\mathcal G_t$; compare the unrooted pairing construction in \cite[Section 4.2]{BVQ}.
The factorial divisors of the exponential series implement the automorphism weights, including stabilizers of pairings; no free action is required.
By the exponential formula for sets of connected components and \eqref{eq:forestsum}, $\mathcal G_t(e^{V/t})=\exp Y(t)$.

For $B_\alpha$ introduce one distinguished vertex (the root), without a valence restriction or a factor $t^{-1}$.
This is an additional weighting of the forest formula used here to obtain a formal difference equation.
At the root use an unordered set of branches and give each incident half-edge a factor $\alpha$, before contracting any forest edge.
Its tree factor is $\exp(\alpha L_*)=(1+x)^\alpha$.
The other trees are as before.
At $\alpha=0$ the root is isolated; valence one at the root forces a separating edge, so its entire forest sum vanishes.
This proves $[\alpha]B_\alpha=0$.
Notice that $B_1/B_0$ counts connected rooted graphs, including the isolated root and the one-loop graph, while the other vertices have valence at least three.

For the difference equation write $\langle p\rangle=\mathcal G_t(p e^{V/t})$.
On monomials, $\mathcal G_t(xp)=t\mathcal G_t(\partial_xp)$ and $t\partial_t\mathcal G_t(p)=\mathcal G_t(t\partial_tp+x\partial_xp/2)$.
These identities remain valid coefficientwise in the above series by the degree bound.
They imply $\langle\phi'p\rangle=t\langle p'\rangle$.
For $g=(1+x)^\alpha$ we obtain
\begin{align*}
 t^2\partial_t B_\alpha
 &=\langle(\phi-x\phi'/2)g+txg'/2\rangle\\
 &=\langle\phi g\rangle-tB_\alpha/2,\\
 \langle\phi g\rangle&=t(\alpha+1)B_\alpha-B_{\alpha+1}+B_\alpha.
\end{align*}
The first simplification uses $p=xg$ and the last uses $p=(1+x)g$ and $\phi=(1+x)\phi'-x$.
This proves \eqref{eq:rootshift}.
\end{proof}

We will also use the coefficient formula that follows from the same pairing operation.
Let $q=x\sqrt{2\phi(x)/x^2}$, with the square root having constant term one, and let $x=X(q)$ be its formal inverse.
\begin{equation}\label{eq:forestcoeff}
 b_j(\alpha)=(2j-1)!![x^{2j}](1+x)^\alpha
 \left(\frac{x^2}{2\phi(x)}\right)^{j+1/2}
 =(2j-1)!![q^{2j}](1+X(q))^\alpha X'(q).
\end{equation}
Indeed, in the first expression expansion of $(1-2V/x^2)^{-j-1/2}$ gives the pairing factor $(2j+2l-1)!!/(2j-1)!!=2^l(j+1/2)_l$ for the term from $V^l$.
Here and below $(a)_l=a(a+1)\cdots(a+l-1)$ denotes the rising factorial, with $(a)_0=1$.
The second equality is the change of variables in a formal residue, with $q^{2j+1}$ in the denominator.
The construction of the coefficients up to this point is purely formal.
The series $\phi$ will now occur as the phase of an integral.

\subsection{Asymptotic expansion of the Sophomore's dream function}\label{subsec:dreamasymp}
For real $\alpha>-1$ put
\[
 F_\alpha(z)\coloneqq\int_0^1 u^\alpha e^{-zu\log u}\dd u,
 \quad f_\alpha(z)\coloneqq zF_\alpha(z).
\]
These are entire functions, since $0\leq-u\log u\leq1/e$ and $u^\alpha$ is integrable on $(0,1)$.
In particular $F_0(z)=f(z)/z$.
The substitution $u=(1+x)/e$ gives
\[
 F_\alpha(z)=e^{z/e-1-\alpha}\int_{-1}^{e-1}(1+x)^\alpha e^{-z\phi(x)/e}\dd x.
\]
The phase $\phi$ has its unique minimum at zero, with $\phi(0)=\phi'(0)=0$ and $\phi''(0)=1$.
Near zero use $q=x\sqrt{2\phi(x)/x^2}$, now as an analytic coordinate.
On a symmetric small interval in $q$, expand $(1+X(q))^\alpha X'(q)$ through degree $2N+1$.
The odd terms integrate to zero and the even terms yield Gaussian moments after extension to the full real line.
In each sector $|\arg z|\leq\pi/2-\varepsilon$, the error from the Taylor remainder is $O(|z|^{-N-3/2})$ before multiplication by the exponential prefactor, by integration against $\exp(-c|z|q^2)$ for some $c>0$.
Outside the small interval the phase is bounded below by a positive constant and the remaining amplitude is integrable, including the endpoint $x=-1$.
It follows from \eqref{eq:forestcoeff} that, uniformly in this sector,
\begin{equation}\label{eq:dreamalpha}
 F_\alpha(z)=e^{z/e-1-\alpha}\sqrt{2\pi e/z}
 \left(\sum_{j=0}^N b_j(\alpha)(e/z)^j+O(|z|^{-N-1})\right).
\end{equation}
The square root is positive on the positive real axis.
This identifies the coefficients without using the shifted gamma expansion of BV.

\subsection{Analytic continuation and proof of the main theorem}\label{subsec:zerocont}
The following argument identifies the coefficients of the logarithmic asymptotic expansion with special values of $Z_f$.
The main ingredients are Hadamard factorization (which expresses an entire function in terms of its zeros) and a Mellin integral.
The role of the Mellin integral is to detect the coefficients of the asymptotic expansion as residues.

\begin{proof}[Proof of Theorem~\ref{thm:zero}]
The leading term of \eqref{eq:dreamalpha} with $\alpha=0$ excludes zeros in every fixed sector $|\arg z|\leq\pi/2-\varepsilon$ for sufficiently large $|z|$.
Taking logarithms in \eqref{eq:dreamalpha} and using $B(t)=\exp Y(t)$, we obtain
\begin{equation}\label{eq:g}
 g(z)\sim z/e-\tfrac12\log z+\tfrac12\log(2\pi/e)+\sum_{n\geq1}e^na_nz^{-n},
\end{equation}
where $g(z)=\log(f(z)/z)$ and the branch of the logarithm is real on the positive axis.

The integral representation gives $|f(z)/z|\leq e^{|z|/e}$.
The asymptotic formula on the positive real axis shows that $f(z)/z$ has order one and exponential type $1/e$.
Let $N(R)$ denote the number of its zeros in $|z|\leq R$, counted with multiplicity.
Jensen's formula gives $N(R)\log 2\leq 2R/e$.
In particular $\sum_\rho|\rho|^{-\sigma}<\infty$ for every real $\sigma>1$.
Since $f(t)/t>0$ for real $t>0$ and $F_0(0)=1$, the finitely many zeros in any fixed disk, together with the sector estimate, show that there is a zero-free sector about the entire positive ray.

Use the Hadamard product of $f(z)/z$ with canonical factors of genus one.
The exponent of its exponential factor is at most linear.
Since $\sum_\rho|\rho|^{-2}<\infty$, differentiating its logarithm twice gives
\[
 g''(t)=-\sum_\rho(t-\rho)^{-2},\quad t>0,
\]
with locally uniform convergence away from the zeros.
There is a constant $\delta>0$ such that $|t-\rho|\geq\delta(t+|\rho|)$ for $t\geq0$ and every zero, by the zero-free sector.
Consequently, for $1<\sigma<2$,
\[
 \sum_\rho\int_0^\infty\frac{t^{1-\sigma}}{|t-\rho|^2}\dd t
 \leq C_\sigma\sum_\rho|\rho|^{-\sigma}<\infty.
\]
For $1<\Rea s<2$, the beta integral gives
\[
 \int_0^\infty t^{1-s}(t+w)^{-2}\dd t=\Gamma(2-s)\Gamma(s)w^{-s}
\]
for real $w>0$.
Both sides are holomorphic in $w$ off the nonpositive real axis, so we may set $w=-\rho$.
The absolute convergence proved above allows us to integrate the sum term by term, giving
\begin{equation}\label{eq:mellinzero}
 Z_f(s)=-\frac1{\Gamma(s)\Gamma(2-s)}
           \int_0^\infty t^{1-s}g''(t)\dd t,\quad 1<\Rea s<2.
\end{equation}
This is an instance of the general method for zero zeta functions in \cite[Proposition 1]{FJS}.
The integral itself converges on $0<\Rea s<2$.

To continue the integral, split it at $t=1$ and subtract successively the Taylor terms at zero and the asymptotic terms at infinity.
Since $f(t)/t$ takes the value $1$ at zero, $g$ is analytic there.
For large positive $t$, Cauchy's estimates on circles of radius $t/2$ centered at $t$ allow us to differentiate the uniform expansion \eqref{eq:g} twice.
In particular
\[
 g''(t)\sim\frac1{2t^2}+\sum_{n\geq1}n(n+1)e^na_nt^{-n-2}.
\]
The contributions of these individual terms to the integral over $[1,\infty)$ in \eqref{eq:mellinzero} are
\[
 \frac1{2s},\quad \frac{n(n+1)e^na_n}{s+n},
\]
respectively, initially on half-planes where the corresponding integrals converge.
For nonnegative integers $J,N$, subtract the Taylor polynomial of $g''$ through degree $J$ on $(0,1]$ and the displayed asymptotic expansion through the term indexed by $n=N$ on $[1,\infty)$.
The remaining integrals converge locally uniformly on $-N-1<\Rea s<J+3$ and are holomorphic there.
A Taylor term proportional to $t^j$ contributes a simple pole at $s=j+2$.
Increasing $J$ and $N$ gives the continuation on successively larger strips.
Thus the integral is meromorphic with at most simple poles at the indicated integers and at $s=0,-1,-2,\ldots$.
All these poles are canceled by the zeros of $1/(\Gamma(s)\Gamma(2-s))$.
It follows that $Z_f$ extends to an entire function.

Finally, at $s=-n$ with $n\geq1$, we have $1/\Gamma(s)=(-1)^nn!(s+n)+O((s+n)^2)$ and $\Gamma(2+n)=(n+1)!$.
The pole term $n(n+1)e^na_n/(s+n)$ in \eqref{eq:mellinzero} gives
$Z_f(-n)=(-1)^{n+1}ne^na_n$.
The two formulas in \eqref{eq:zero} follow from $c_n=-na_n$.
At $s=0$, the term $1/(2s)$ gives $Z_f(0)=-1/2$.
\end{proof}

For later use the same proof applies to $f_\alpha$ for every real $\alpha>-1$.
The factor $F_\alpha(0)=1/(1+\alpha)$ only changes the normalization in Jensen's formula; there are no zeros on the positive real axis.
The coefficient of $z^{-n}$ in the logarithmic expansion in \eqref{eq:dreamalpha} is $e^n[t^n]\log B_\alpha(t)$.
Thus the sum over nonzero zeros of $f_\alpha$, denoted by $Z_{f_\alpha}$ and defined with the same branch as $Z_f$, extends to an entire function and satisfies
\begin{equation}\label{eq:rootzeta}
 Z_{f_\alpha}(-n)=(-1)^{n+1}ne^n[t^n]\log B_\alpha(t),\quad n\geq1.
\end{equation}

\section{Finite formulas and formal generating functions}\label{sec:finite}
\subsection{Formal shift identities}\label{subsec:formalshift}
The difference equation \eqref{eq:rootshift} has two consequences: one gives a nonnegative matrix, while the other gives a formula in Hurwitz zeta values.
We derive both in the ring of formal series, without any assumption about convergence.
Set
\[
 D_\alpha(s)\coloneqq\sum_{j\geq0}\frac{b_j(\alpha)}{(s+1/2)_j}.
\]
Write $D(s)=D_0(s)$.
The series $D_\alpha(s)$ is obtained from $B_\alpha(t)$ by the linear map $t^j\mapsto(s+1/2)_j^{-1}$.
Since the leading term of $(s+1/2)_j^{-1}$ is $s^{-j}$, this map is a unit triangular linear isomorphism.
It is not a ring homomorphism.

\begin{lemma}\label{lem:formalshift}
In the ring of formal series at infinity,
\begin{align}
 D_{\alpha+1}(s)&=\frac{s+1+\alpha}{s+1/2}D_\alpha(s+1),\label{eq:dshift}\\
 D_\alpha(s)&=D(s)\exp\{\alpha-s\log(1+\alpha/s)\}.\label{eq:dalpha}
\end{align}
Furthermore,
\begin{equation}\label{eq:dbernoulli}
 \log D(s)=\sum_{k\geq1}\frac{B_{k+1}(1/2)}{k(k+1)}s^{-k}
 =-\sum_{k\geq1}\frac{\zeta(-k,1/2)}{k}s^{-k},
\end{equation}
where $B_j(x)$ are the Bernoulli polynomials.
\end{lemma}
\begin{proof}
The difference of the coefficients of $t^j$ in \eqref{eq:rootshift} is $(\alpha+3/2-j)b_{j-1}(\alpha)$ for $j\geq1$.
Dividing by $(s+1/2)_j$ and summing gives \eqref{eq:dshift}.
Write $Q_\alpha(s)=\partial_\alpha\log D_\alpha(s)$.
The difference equation gives
\[
 Q_{\alpha+1}(s)=1/(s+1+\alpha)+Q_\alpha(s+1),\quad Q_0(s)=0,
\]
where the last equality is Lemma \ref{lem:forestcoef}.
The solution is $Q_\alpha(s)=\alpha/(s+\alpha)$: substitution verifies the equation and its initial value, and the difference of any two solutions vanishes for all nonnegative integers $\alpha$, hence identically by polynomiality of every coefficient.
Integration in $\alpha$ gives \eqref{eq:dalpha}.
Comparing the two formulas for $D_1(s)$ yields
\begin{equation}\label{eq:logDshift}
 \log D(s+1)-\log D(s)=\log(1+1/(2s))+1-(s+1)\log(1+1/s).
\end{equation}
The kernel of the difference operator on formal series consists only of constants, since the first nonzero inverse power $cs^{-k}$ has difference beginning with $-kcs^{-k-1}$.
The solution with constant term zero is therefore unique.
Under the formal linear transform $s^{-k}\mapsto u^{k-1}/(k-1)!$ for $k\geq1$, translation by one becomes multiplication by $e^{-u}$, and multiplication by $s$ followed by omission of the constant term becomes differentiation in $u$.
The image of $\log(1+a/s)$ is $(1-e^{-au})/u$.
If $H_D(u)$ is the image of $\log D(s)$, equation \eqref{eq:logDshift} becomes
\[
 (e^{-u}-1)H_D(u)=\frac{1-e^{-u}-ue^{-u/2}}{u^2},\quad
 H_D(u)=\frac{ue^{u/2}/(e^u-1)-1}{u^2}.
\]
By the generating function of the Bernoulli polynomials and $B_1(1/2)=0$, inversion gives the first equality in \eqref{eq:dbernoulli}; the second is the usual Hurwitz zeta value formula.
\end{proof}

Equation \eqref{eq:dbernoulli} gives the finite Hurwitz zeta formula by inverting the change of basis.
Equations \eqref{eq:dshift} and \eqref{eq:dalpha} also yield the nonnegative matrix formula in Section~\ref{subsec:matrix}.
The symbol $D(s)$ here denotes a formal series; the corresponding convergent inverse factorial expansion is considered in Proposition~\ref{prop:invshift}.

\subsection{A finite formula in Hurwitz zeta values}\label{subsec:hurwitz}
Using Lemma \ref{lem:formalshift}, the formula below computes $a_n$ using only the values $\zeta(-k,1/2)$ for odd $k\leq n$ and rational arithmetic.
Set
\[
 u_k\coloneqq\frac{(-1)^k}{k}\zeta(-k,1/2)
 =\frac{(-1)^k(1-2^{-k})B_{k+1}}{k(k+1)},\quad
 C_{j,k}\coloneqq[X^k]X\prod_{i=0}^{j-2}(X+\tfrac12+i),
\]
where $B_{k+1}$ is a Bernoulli number and the product is empty for $j=1$.
Then
\begin{equation}\label{eq:hurwitz}
 b_j=\sum_{k=1}^j C_{j,k}[x^k]\exp\left(\sum_{l=1}^j u_l x^l\right),
 \quad a_n=[t^n]\log\left(1+\sum_{j=1}^n b_jt^j\right).
\end{equation}
This formula requires no earlier Euler characteristics.

\begin{proof}[Derivation of \eqref{eq:hurwitz}]
For use also in the denominator estimates, define the linear map $\mathcal N_{\alpha,h}(t^j)=\prod_{i=0}^{j-1}(z+\alpha+ih)^{-1}$ on formal series, where $z$ is a formal variable at infinity.
Its matrix in the bases $(t^j)$ and $(z^{-j})$ is unit triangular.
For $j\geq1$,
\[
 z\mathcal N_{\alpha,h}(t^j)=\mathcal N_{\alpha,h}(t^{j-1})-(\alpha+(j-1)h)\mathcal N_{\alpha,h}(t^j).
\]
Multiplying by $X\prod_{i=0}^{j-2}(X+\alpha+ih)$ and summing over $j\geq1$ gives a telescoping sum.
Comparing coefficients of $X^k$ yields, for $k\geq1$,
\begin{equation}\label{eq:invnewton}
 \mathcal N_{\alpha,h}^{-1}(z^{-k})=\sum_{j\geq k}[X^k]X\prod_{i=0}^{j-2}(X+\alpha+ih)t^j.
\end{equation}
In particular $\mathcal N_{1/2,1}(B)=D(z)$.
The even coefficients of \eqref{eq:dbernoulli} vanish, so its odd coefficients equal $u_k$.
Apply \eqref{eq:invnewton} to $D(z)=\exp(\sum_{k\geq1}u_k z^{-k})$ and take the ordinary logarithm to obtain \eqref{eq:hurwitz}.
\end{proof}

\subsection{A nonnegative matrix formula}\label{subsec:matrix}
Set
\[
 \begin{aligned}
 H(x)&\coloneqq e(1-x)^{1/x-1}
       =\exp\left(\sum_{r\geq1}\frac{x^r}{r(r+1)}\right),\\
 J(x)&\coloneqq1/H(x),\quad \mathcal W(x)\coloneqq J(x)/(1-x),\\
 d(x)&\coloneqq\frac{1-x/2-J(x)}{x^2}.
 \end{aligned}
\]

\begin{theorem}\label{thm:matrix}
For $0\leq i,m<n$, define
\[
 P_{im}=[x^{m+1-i}]\mathcal W(x)(1-x)^{-i},\quad
 d_i=[x^i]d(x).
\]
Coefficients of negative powers are taken to be zero.
With $\boldsymbol d=(d_0,\ldots,d_{n-1})^{\mathsf T}$ and
$\boldsymbol e_0=(1,0,\ldots,0)^{\mathsf T}$, we have
\[
 c_n=\boldsymbol d^{\mathsf T}P^{n-1}\boldsymbol e_0,\quad
 a_n=-\frac1n\boldsymbol d^{\mathsf T}P^{n-1}\boldsymbol e_0 .
\]
The matrix $P$ has nonnegative rational entries, and every entry of $\boldsymbol d$ is a positive rational number.
\end{theorem}

\begin{proof}
We first use the formal shift identities to obtain a basis expansion for $d(x)$.
Put $x=1/s$ and use $\log H(u)=1+(1/u-1)\log(1-u)$.
Equations \eqref{eq:dshift} and \eqref{eq:dalpha} give
\begin{align*}
 (s-1/2)D(s-1)/D(s)&=sJ(x),\\
 D_k(s)&=\frac{(s+k)^k}{(s+1/2)_k}D(s+k),\\
 \frac{D(s+k)}{(s+1/2)_k D(s)}&=x^k H(-kx)^k\quad(k\geq1).
\end{align*}
The second formula follows by iterating \eqref{eq:dshift}; the third follows by substituting \eqref{eq:dalpha} into it.
Transform the coefficient identity $jb_j=-\sum_{k=1}^jc_k b_{j-k}$, which is obtained from $B=\exp Y$.
Separating the first $k$ factors of each rising factorial on the right gives
\[
 (s-1/2)(D(s-1)-D(s))=-\sum_{k\geq1}c_k\frac{D(s+k)}{(s+1/2)_k}.
\]
The left side follows from the identity $(s-1/2)((s-1/2)_j^{-1}-(s+1/2)_j^{-1})=j/(s+1/2)_j$.
Dividing by $D(s)$ and using the preceding three formulas gives
\begin{equation}\label{eq:basis}
 d(x)=\sum_{k\geq1}c_k\mathcal E_{k-1}(x),\quad \mathcal E_j(x)=x^jH(-(j+1)x)^{j+1}.
\end{equation}
The operator $\mathcal T h=(\mathcal W(x)h(x/(1-x))-h(0))/x$ satisfies $\mathcal T\mathcal E_0=0$ and $\mathcal T\mathcal E_j=\mathcal E_{j-1}$ for $j\geq1$, as follows by direct substitution of the formula for $H$.
Since $\mathcal E_0(0)=1$ and $\mathcal E_j(0)=0$ for $j\geq1$, we get $c_n=(\mathcal T^{n-1}d)(0)$.
The matrix entry $P_{im}=[x^m]\mathcal T x^i$ has input degree $i$ and output degree $m$, so the coefficients of $\mathcal T h$ are obtained by right multiplication of the row of coefficients of $h$ by $P$.
Each application reduces the degree by at most one; hence degrees $n$ and above cannot contribute to the constant coefficient after $n-1$ applications.
This yields the stated finite matrix formula.

To prove positivity, use $\mathcal W(x)=\exp(\sum_{r\geq1}x^r/(r+1))$.
Write $J(x)=1-\sum_{j\geq1}s_jx^j$, so $s_1=1/2$ and $d_i=s_{i+2}$.
Logarithmic differentiation gives
\[
 ns_n=\frac1{n+1}-\sum_{j=1}^{n-1}\frac{s_j}{n+1-j}.
\]
Subtracting consecutive equations after multiplication by $n+1$ and $n$, respectively, gives
\begin{equation}\label{eq:spositive}
 n(n+1)s_n=\left(n(n-1)-\frac{n+1}{2}\right)s_{n-1}
 +\sum_{j=1}^{n-2}\frac{j s_j}{(n-j)(n+1-j)}\quad(n\geq2).
\end{equation}
The coefficient of $s_{n-1}$ is positive for $n\geq2$.
It follows inductively that all $s_j>0$, so all $d_i>0$ as well.
The recurrence for the coefficients of $J=1/H$ and the positivity argument are due to Gyllenberg and Ping \cite{GP}. Their coefficients of positive degree in $-J$ are our $s_j$.
All the entries of $P$ are nonnegative, since they are coefficients of products of series with nonnegative coefficients.
\end{proof}
The matrix formula immediately gives the signs of the Euler characteristics (Section~\ref{subsec:sign}).
It also admits a weighted path interpretation: $c_n$ is the sum over all sequences of $n$ indices ending at zero, with weight $d_i$ at the initial index $i$ and weight $P_{im}$ for each step from $i$ to $m$.
The coefficients of $\mathcal W$ themselves have a permutation interpretation: the coefficient of $x^j$ is the average over permutations of $j$ letters of the product of $l/(l+1)$ over their cycle lengths $l$.
This follows from the exponential formula for cycles.
The path interpretation is not a sign-reversing involution on the original forested graphs.

For example, the entries needed for $n=3$ are
\[
 P=\begin{bmatrix}
 1/2&11/24&7/16\\
 1&3/2&47/24\\
 0&1&5/2
 \end{bmatrix},\quad
 \boldsymbol d=\begin{bmatrix}1/24\\1/48\\73/5760\end{bmatrix}.
\]
The formula gives $a_3=-161/5760$.
The first few values are
\[
\begin{array}{c|rrrr}
 n&1&2&3&4\\
 \text{rank }n+1&2&3&4&5\\ \hline
 a_n&-1/24&-1/48&-161/5760&-367/5760\\
 c_n&1/24&1/24&161/1920&367/1440
\end{array}
\]
in agreement with the graph-enumeration formulas.

\subsection{Graph sums and the Riemann zeta function}
We explain the relation of the preceding formulas to the graph Hopf algebra of BV.
In the Hopf algebra of core graphs, the forest character $\tau$ and the character $\sigma(\Gamma)=(-1)^{e(\Gamma)}$ are convolution inverses \cite[Proposition 5.2]{BV}.
This convolution uses subgraphs and contractions, rather than ordinary multiplication of one-variable series.

In the numerical sums below, we allow separating edges and sum over connected graphs in which every vertex has valence at least three.
Loops and multiple edges are allowed.
We use the degree $|\Gamma|=e(\Gamma)-v(\Gamma)$ and the automorphism weights of BV.
For $n\geq1$, the sums of $\tau(\Gamma)/|\Aut(\Gamma)|$ and $\sigma(\Gamma)/|\Aut(\Gamma)|$ over these graphs of degree $n$ are $a_n$ and $\zeta(-n)/n$, respectively \cite[Theorem 2.4 (no leaves), Corollary 2.6 and Proposition 5.3]{BV}.
BV note after Proposition 5.3 the relation of the signed graph sum to Penner's model \cite{Penner}; see also Kontsevich \cite[Appendix D]{Kontsevich}.
We give a formal proof of the signed sum, using the same pairing operation as in Section~\ref{subsec:forests}.

\begin{proposition}\label{prop:graph}
Let
\[
 q_n=\sum_{\substack{\Gamma\text{ connected}\\ |\Gamma|=n}}
             \frac{(-1)^{e(\Gamma)}}{|\Aut(\Gamma)|},
 \quad \Sigma(t)=\exp\biggl(\sum_{n\geq1}q_nt^n\biggr).
\]
With the BV graph conventions, $q_n=\zeta(-n)/n$.
The inverse of the linear map $\mathcal N_{1/2,1}$ defined in Section~\ref{subsec:hurwitz} also gives the following identity of formal series:
\[
 B(t)=\mathcal N_{1/2,1}^{-1}
          \left(\frac{\Sigma(-1/(2z))}{\Sigma(-1/z)}\right),
 \quad Y(t)=\log B(t).
\]
\end{proposition}
\begin{proof}
Put $U(x)=e^x-1-x$, and define an auxiliary formal series and its logarithm by
\[
 I_\alpha(t)=\mathcal G_t\bigl(e^{\alpha x+(x^2/2-U(x))/t}\bigr),\quad J_\alpha(t)=\log I_\alpha(t).
\]
The same degree bound as in \eqref{eq:rootB} ensures that the coefficients are well defined.
Applying the formal derivative identities of Lemma \ref{lem:forestcoef} with $U$ in place of $\phi$ gives
\[
 I_{\alpha+1}=(1+\alpha t)I_\alpha,\quad
 (\partial_\alpha+t^2\partial_t)J_\alpha=(\alpha-1/2)t.
\]
For the first equation use $U'=e^x-1$ and $\langle U'g\rangle=t\langle g'\rangle$ with $g=e^{\alpha x}$.
For the second, $\langle Ug\rangle=t\alpha I_\alpha-\partial_\alpha I_\alpha$ since $U=U'-x$, and $t^2\partial_t I_\alpha=\langle Ug\rangle-t I_\alpha/2$ by the same calculation as before.
Writing $j_k(\alpha)=[t^k]J_\alpha$, we obtain $j_k(\alpha+1)-j_k(\alpha)=(-1)^{k+1}\alpha^k/k$, $j'_1(\alpha)=\alpha-1/2$ and $j'_k(\alpha)=-(k-1)j_{k-1}(\alpha)$ for $k\geq2$.
The unique polynomial solution is
\[
 j_k(\alpha)=\frac{(-1)^{k+1}B_{k+1}(\alpha)}{k(k+1)}.
\]
The Bernoulli polynomial difference and derivative formulas verify this solution.
For uniqueness the difference of two solutions is constant in $\alpha$ for every $k$, and the derivative equation in degree $k+1$ forces that constant to vanish.
In $I_0(t)$ a vertex of valence at least three contributes $-x^d/(d!t)$, so a pairing contributes sign $(-1)^{v(\Gamma)}$ and degree $e(\Gamma)-v(\Gamma)$.
The substitution $t\mapsto-t$ changes this to $(-1)^{e(\Gamma)}$.
The pairing and exponential formulas then show $I_0(-t)=\Sigma(t)$.
Thus $q_n=-B_{n+1}/(n(n+1))=\zeta(-n)/n$.
Since $\zeta(s,1/2)=(2^s-1)\zeta(s)$, \eqref{eq:dbernoulli} gives $D(z)=\Sigma(-1/(2z))/\Sigma(-1/z)$, and the assertion follows by applying $\mathcal N_{1/2,1}^{-1}$.
\end{proof}

In consequence,
\[
 \sum_{|\Gamma|=n}\frac{\sigma(\Gamma)}{|\Aut(\Gamma)|}
 =\frac{\zeta(-n)}n,\quad
 \sum_{|\Gamma|=n}\frac{\tau(\Gamma)}{|\Aut(\Gamma)|}
 =\frac{(-1)^{n+1}}{ne^n}Z_f(-n),
\]
where both sums are over connected graphs in the above conventions.
The transformation relates the two weighted sums; it does not recover the subgraphs used in the Hopf algebra coproduct or give an identity between the two zeta functions on $\C$.

\subsection{Generating functions from block decompositions}\label{subsec:blocks}
We give a second interpretation of the series $B_\alpha/B$, using the decomposition of a rooted graph into blocks.
For a connected graph without separating edges, consider the equivalence relation on its edges generated by the relation of belonging to a common cycle.
A block is the subgraph corresponding to an equivalence class of this relation.
Equivalently, the blocks correspond to the connected components of the cycle matroid.
In particular each loop is a block, and every block has positive first Betti number.
Form the bipartite incidence graph whose vertices are the blocks and the vertices of the original graph that lie in at least two blocks, with an edge for each incidence.
It is connected and is a tree: a cycle in it would give a cycle of the original graph obtained by joining paths in distinct blocks, contrary to the definition of a cycle-matroid component.
This formulation includes vertices incident to loop blocks, even if such a vertex is not a cut vertex in the usual graph-theoretic sense.
The isolated root is treated separately.
For a graph with a distinguished root, each block has a distinguished point, its entry point on the path of blocks towards the root.
If the block contains the root, its entry point is the root itself.
Suppress the bivalent vertices of each block other than its entry point.
The resulting rooted block has all nonroot vertices of valence at least three, while a circle with its entry point is allowed as a block of rank one.

Define $K_{\alpha,k}$ for $k\geq1$ to be the sum over these rooted blocks of rank $k$ of $\alpha^d\tau(\Gamma)/|\Aut(\Gamma,*)|$, where $d$ is the valence of their entry point and $\Aut(\Gamma,*)$ preserves it.
The entry point is a vertex, if necessary obtained by subdivision.
The only block of rank one is the rooted circle, giving $K_{\alpha,1}=\alpha^2/2$.
Write $K_\alpha(z)=\sum_{k\geq1}K_{\alpha,k}z^k$ and $K=K_1$.
For any fixed rank the number of block types is finite by the valence bound.
For example, a rooted block of rank two is obtained from a theta graph either by choosing one of its trivalent vertices as entry or by subdividing an edge and using the new bivalent vertex.
The two forest weights divided by the rooted automorphism orders are $-2/6$ and $2/4$, respectively, giving $K_{1,2}=1/6$.
Together with $K_{1,1}=1/2$, this gives $a_1=[z^2]\exp(-K(z))=1/8-1/6=-1/24$ by \eqref{eq:blockexplicit}.
We now fix the rooted blocks and consider the possible positions at which they are joined.
The following lemma computes the compactly supported Euler characteristic of the space of such configurations.
We will then show that this Euler characteristic gives the attachment coefficient in the weighted forest sum.

\begin{lemma}\label{lem:blockcoef}
Let $X_1,\ldots,X_b$ be labelled finite connected based graphs of positive ranks $k_1,\ldots,k_b$, let $S\subseteq\{1,\ldots,b\}$ be nonempty, and put $q=b-|S|$, $r=\sum_i k_i$, and $k_S=\sum_{i\in S}k_i$.
The compactly supported Euler characteristic of the configurations of these blocks in which precisely the blocks in $S$ meet the global root at their entry points is $1$ for $q=0$ and
\begin{equation}\label{eq:attach}
 L(\mathbf k,S)=(-1)^q k_S r^{q-1}
 \quad(q\geq1).
\end{equation}
\end{lemma}
\begin{proof}
A configuration determines a forest of parent relations, oriented towards its roots $S$.
For each nonroot block $j$, its parent $p(j)$ is the block immediately preceding it on the path to the global root.
The entry of $j$ is joined to a point in $X_{p(j)}\setminus\{*_{p(j)}\}$.
Several children of a parent may be joined at the same point; these choices must not be excluded.
Conversely the forest and these points determine the configuration.
In the notation of Appendix~\ref{app:configuration}, the configurations in the lemma form the locally closed subset $M_{\geq S}\setminus M_{>S}$.
For each forest the space of choices is a locally closed product stratum, and $\chi_c(X_i\setminus\{*_i\})=-k_i$.
We use additivity of compactly supported Euler characteristic for this finite stratification.
Thus its contribution is $\prod_{j\notin S}(-k_{p(j)})$.
For arbitrary variables $x_1,\ldots,x_b$, let $X=\sum_i x_i$, and let $\mathbf x_U$ be the column of $x_i$ for $i\in U=\{1,\ldots,b\}\setminus S$.
The directed matrix-tree theorem for forests rooted at $S$ gives
\[
 \sum_F\prod_{j\in U}x_{p(j)}
 =\det(XI_q-\mathbf1\mathbf x_U^{\mathsf T})=X^{q-1}\sum_{i\in S}x_i\quad(q\geq1).
\]
The determinant follows also by the rank-one determinant identity.
Alternatively, repeatedly remove the smallest nonroot leaf and record its parent: the resulting word of length $q$ has last letter in $S$, with all previous letters arbitrary.
Reconstructing by removing the smallest nonroot label not appearing in the remaining word gives the inverse, with parent weights unchanged.
Substituting $x_i=-k_i$ gives \eqref{eq:attach}; when $q=0$ there is one configuration.
\end{proof}

We explain why this Euler characteristic is the attachment coefficient for forest weights.
All cycles are internal to individual blocks, so the forest sign sum factors over the blocks of a graph with fixed attachment points.
Subdividing an edge once multiplies the forest sign sum by $-1$.
Indeed if the original edge is not selected, the corresponding choices are neither new edge or exactly one of the two (sum $1-2=-1$); if it is selected, the two new edges are selected together and the sign is again the negative of the original sign.
This also works for a loop, for which the selected case does not arise.
For a stratum with a specified number and order of distinct subdivision points in each open edge, the Euler characteristic with compact supports of its position simplex is $(-1)$ to the number of subdivision points.
If some attachments coincide, the corresponding diagonal stratum is counted with its actual number of distinct points.
The signs from suppressing subdivisions are therefore exactly the Euler characteristics in Lemma \ref{lem:blockcoef}.
For labelled blocks the product of the automorphism groups of the rooted blocks acts on the finite collection of attachment strata, including permutations of positions on edges and loop reversals.
The automorphism group of a glued graph preserving the block labels and the global root is precisely the stabilizer of its stratum, not the pointwise stabilizer of a configuration of real coordinates.
Indeed, a tuple of rooted block automorphisms preserving the parent relations, the coincidence classes of attachments and their order on each edge (with order reversed on an edge when its orientation is reversed) extends uniquely to the subdivided and glued graph.
Conversely, restriction to each block followed by suppression of the added subdivision vertices recovers such a tuple from any automorphism preserving the labels.
Thus summing over the orbits of strata with inverse stabilizer weights is equivalent to summing over the strata and dividing by the product of the rooted automorphism orders.
The factor on a vertex incident to the global root is $\alpha^d$, multiplied over the blocks in $S$.
Consequently, for fixed labelled ranks and a fixed root set, the weighted forest sum is
\begin{equation}\label{eq:blockweight}
 \frac{k_S}{r}(-r)^{b-|S|}\prod_{i\in S}K_{\alpha,k_i}\prod_{i\notin S}K_{1,k_i}.
\end{equation}
This includes the case $S=\{1,\ldots,b\}$, with coefficient one.
Appendix \ref{app:configuration} gives a homotopy-theoretic interpretation of the signed integer in \eqref{eq:attach}.

We now sum the block contributions over all connected rooted graphs.
\label{subsec:blockgf}
Let $R_\alpha(t,w)$ be the series for connected rooted graphs from Lemma \ref{lem:forestcoef}, with $w$ marking the number of blocks and including the isolated root as constant term one.
The exponent of $t$ is the rank (there is no factor $t^{-1}$ at the root).
We omit graphs with separating edges, since their forest sums vanish within each graph.
In particular $R_\alpha(t,1)=B_\alpha(t)/B(t)$.

\begin{theorem}\label{thm:blockgf}
Let $z=z(t,w)$ be the unique formal solution of $z=t\exp(-wK(z))$ with zero constant term.
Then
\begin{equation}\label{eq:blockgf}
 R_\alpha(t,w)=\exp(wK_\alpha(z)),\quad z=t/R_1(t,w).
\end{equation}
For every $r\geq2$ this gives
\begin{equation}\label{eq:blockexplicit}
 a_{r-1}=\frac1{(r-1)^2}[z^r]\exp(-(r-1)K(z)).
\end{equation}
\end{theorem}
\begin{proof}
For $r\geq1$ sum \eqref{eq:blockweight} over all $b$, over the ordered rank lists of sum $r$, and over nonempty $S$, dividing by $b!$ and multiplying by $w^b$.
If a fixed rank multiset is used instead, the divisor is the product of the multiplicity factorials after summing over all root sets; if the root and nonroot multisets are fixed separately, their multiplicity factorials must be taken separately.
The factor $k_S$ differentiates the series for the root blocks and the remaining blocks carry the factor $-r$ each.
It follows that
\[
 [t^r]R_\alpha(t,w)=\frac1r[z^{r-1}]\frac{\dd}{\dd z}\exp(wK_\alpha(z))\cdot\exp(-rwK(z)).
\]
Lagrange inversion yields \eqref{eq:blockgf}.
At $\alpha=w=1$ we obtain $[t^r]R_1(t,1)=-[z^r]\exp(-(r-1)K(z))/(r-1)$ for $r\geq2$ by differentiating the exponential in the latter expression.
On the other hand, setting $\alpha=0$ in \eqref{eq:rootshift} gives $R_1(t,1)=1+t/2-t^2Y'(t)$.
Thus $[t^r]R_1(t,1)=-(r-1)a_{r-1}$, which gives \eqref{eq:blockexplicit}.
\end{proof}

This is a formal generating function from the block decomposition; it is distinct from the analytic Borel transform in Section \ref{sec:borel}.
It gives a further connection with $Z_f$: for real $\alpha>-1$, equations \eqref{eq:rootzeta} and \eqref{eq:blockgf} imply
\begin{equation}\label{eq:blockzeta}
 Z_{f_\alpha}(-n)-Z_f(-n)=(-1)^{n+1}e^n[z^{n-1}]K_\alpha'(z)\exp(-nK(z)),\quad n\geq1.
\end{equation}
Indeed, the difference of the logarithms of $B_\alpha$ and $B_0$ is $K_\alpha(z(t,1))$, to which Lagrange inversion applies.
Equation \eqref{eq:blockzeta} is an identity at the indicated special values, not an identity between the two zeta functions at arbitrary complex arguments.

\medskip
\noindent\emph{A polynomial associated with vertex weights.}
A related finite polynomial can be obtained by changing the weight of each vertex in the contracted graph rather than by marking the blocks.
For $n\geq1$, let $\Delta$ run over all connected half-edge graphs of degree $n$ with all valences $d_i\geq3$, allowing separating edges.
Define
\begin{equation}\label{eq:kernelpoly}
 P_{n+1}(y)\coloneqq y^n\sum_{[\Delta]}\frac{(-1)^{v(\Delta)}}{|\Aut\Delta|}
 \prod_{i=1}^{v(\Delta)}(d_i-2)!\{1+(d_i-2)(1-y)\}.
\end{equation}
This formula uses only finitely many ordinary graphs and has rational coefficients.
It has degree $3n$ and satisfies
\[
 P_{n+1}(1)=a_n,\quad P_{n+1}'(1)=c_n.
\]
To prove the evaluation at one, use the weight $d![x^d]V=(-1)^{d-1}(d-2)!$ in Lemma \ref{lem:forestcoef}; the total sign is $(-1)^{v(\Delta)}$ because the sum of the valences is even.
For the derivative, the logarithmic derivative of each summand at $y=1$ is $n-\sum_i(d_i-2)=-n$.
Since $v(\Delta)\leq2n$, the degree is at most $3n$ and all contributions in degree $3n$ from trivalent graphs are positive.
Such graphs exist: for $n=1$ use the theta graph, and for $n\geq2$ add a perfect matching to a cycle on $2n$ vertices (multiple edges are allowed).
For example $P_2(y)=y/12-y^2/3+5y^3/24$.
This version of the polynomial requires no analytic argument or lower-rank Euler characteristics.

\section{Integral and moment representations}\label{sec:landau}
\subsection{The Landau function}
We use the Landau density with the following normalization (\cite{KS}):
\[
 L(w)\coloneqq\frac1\pi\int_0^\infty
        e^{-u\log u-wu}\sin(\pi u)\dd u.
\]
The function $L$ is entire in $w$.
For $p\in\C\setminus(-\infty,0]$, define
\begin{equation}\label{eq:phi}
 \Phi(p)\coloneqq\sqrt{2\pi/p}\,e^pL(-1-\Log p),
 \quad \Lambda(p)\coloneqq\log\Phi(p),
\end{equation}
using the principal branches in the formula for $\Phi$.
We choose $\Lambda$ to be real on the positive axis.
The proof of Theorem \ref{thm:landau} shows that this branch exists throughout the slit plane and that $\Lambda(p)\to0$ as $p\to+\infty$.
The integral and moment formulas in this section require some additional analytic facts.
Unlike the proof of Theorem~\ref{thm:zero}, they use BV's shifted gamma expansion and a branch-cut integral.
We specify the input here.
For $s\in\C\setminus(-\infty,0]$ put $M(s)\coloneqq\exp(s(\Log s-1))$, using the principal logarithm, and put $M(0)\coloneqq1$ by continuity.
Theorem B of BV gives
\begin{equation}\label{eq:bv}
 \sqrt{2\pi}M(s)\sim\sum_{j\geq0}(-1)^j b_j\Gamma(s+1/2-j)
 \quad(s\to+\infty,\ s\in\mathbb N).
\end{equation}
We combine equation (8.1) of Proposition 8.1 of BV with the integral for $v_k$ reproduced on p.~733 of BV and attributed there to Volkmer \cite{Volkmer}, taking $k=2j-1$ to obtain a branch-cut formula for $-b_j$.
The full analytic argument is given in Appendix~\ref{app:analytic}.

\subsection{Integral representations of the Euler characteristics}
\begin{theorem}\label{thm:landau}
The function $\Phi$ has no zeros in $\C\setminus(-\infty,0]$.
Define
\[
 \theta(y)\coloneqq\frac1\pi\Arg\Phi(-y-\ii0),\quad y>0
\]
using the boundary values on the lower side of the negative real axis.
Then $0<\theta(y)<1/2$, $\theta(0+)=1/2$, and
$\theta(y)=O(e^{-y}/\sqrt y)$ as $y\to\infty$. Furthermore,
\begin{equation}\label{eq:landau}
 \Lambda(p)=\int_0^\infty\frac{\theta(y)}{p+y}\dd y,
 \quad
 a_n=-\int_0^\infty y^{n-1}\theta(y)\dd y .
\end{equation}
In particular, the function
\[
 \Zrel(s)\coloneqq-s\int_0^\infty y^{-s-1}\theta(y)\dd y
\]
is holomorphic for $\Rea s<0$ and satisfies
$c_n=\Zrel(-n)=\frac{(-1)^n}{e^n}Z_f(-n)$ for every integer $n\geq1$.
\end{theorem}
The proof first gives $\Phi(p)=1+\int_0^\infty\eta(y)/(p+y)\dd y$ with a positive density $\eta$, so that $\Ima\Phi(-y-\ii0)=\pi\eta(y)$.
One then obtains a Stieltjes representation for $\log\Phi$, whose density is determined by the argument of the lower boundary value of $\Phi$.
Expanding the kernel $1/(p+y)$ by the finite geometric formula with remainder, one obtains expansions for both $\Phi$ and $\Lambda=\log\Phi$.
The coefficient of $p^{-n}$ in $\log\Phi$ is $(-1)^na_n$, while the one in the Stieltjes transform of $\theta$ is $(-1)^{n-1}\int_0^\infty y^{n-1}\theta(y)\dd y$.
Their equality gives the asserted sign and formula.
See Appendix~\ref{app:analytic}, Sections~\ref{subsec:mellin}--\ref{subsec:boundarylandau}, for the details.

\subsection{Moment representations of the Euler characteristics}
\begin{theorem}\label{thm:prob}
The function $\theta$ is strictly decreasing, with $\theta'(y)<0$ for $y>0$. There is a random variable $U_0>0$ with probability density $-2\theta'(y)$ such that
\[
 a_n=-\frac{\E U_0^n}{2n},\quad
 c_n=\frac12\E U_0^n\quad(n\geq1).
\]
\end{theorem}
\begin{proof}
In Section~\ref{subsec:monotone}, the ratio of the real to the imaginary part of $\Phi(-y-\ii0)$ is expressed using Laplace integrals.
Its derivative is strictly positive, as shown by comparing the integrals and using the covariance of a variable with a strictly decreasing function of that variable.
Taking the arctangent gives $\theta'(y)<0$.
The endpoint limits in Theorem~\ref{thm:landau} give total mass one to the density $-2\theta'(y)$.
The corresponding random variable satisfies $\Pr(U_0>y)=2\theta(y)$.
Integration by parts in \eqref{eq:landau} gives the moment formulas and, more generally, $\Zrel(s)=\E[U_0^{-s}]/2$ for $\Rea s<0$.
\end{proof}

\subsection{Stieltjes moment sequences}\label{subsec:stieltjesmoments}
A sequence $(u_j)_{j\geq0}$ of real numbers is called a Stieltjes moment sequence if there is a positive measure $\nu$ on $[0,\infty)$ such that $u_j=\int y^j\dd\nu(y)$ for all $j\geq0$.
It is determinate if this measure is unique.

The two positive measures from Theorems \ref{thm:landau} and \ref{thm:prob} yield more than the sign of each Euler characteristic.
For a sequence $q=m$ or $q=c$ define
\[
 d\sigma_n^m(y)=y^{n-1}\theta(y)\dd y,\quad
 d\sigma_n^c(y)=y^n(-\theta'(y))\dd y.
\]
The notation is used for $n\geq1$ for $m$, and $n\geq0$ for $c$. Their moments satisfy
\begin{equation}\label{eq:shiftmoment}
 \int_0^\infty y^j\dd\sigma_n^q(y)=q_{n+j}\quad(j\geq0).
\end{equation}
In particular the measures have full support on $[0,\infty)$, with positive densities on $(0,\infty)$, and finite moments of all orders.
\begin{corollary}\label{cor:determinacy}
Both $(m_{n+1})_{n\geq0}$ and $(c_n)_{n\geq0}$, with $c_0=1/2$, are determinate Stieltjes moment sequences.
\end{corollary}
\begin{proof}
The moment identities follow from Theorems~\ref{thm:landau} and \ref{thm:prob}.
The exponential decay of $\theta$ ensures finite exponential moments of $U_0$ and of the measure $\theta(y)\dd y$ at every rate less than one.
A positive measure with the same moments also has such an exponential moment by monotone convergence.
Its Laplace transform then agrees with the original one near zero, which gives uniqueness.
\end{proof}

\section{Analytic representations of generating functions}\label{sec:borel}
\subsection{Generating functions and Borel transforms}
The growth estimate in BV \cite[Theorem A]{BV} shows that the ordinary generating series have radius of convergence zero.
An alternative proof of that estimate is given in Section~\ref{subsec:elementaryasymp}.
We use the Borel transform of a series $\sum_{n\geq1}u_nt^n$, namely $\sum_{n\geq1}u_nz^n/n!$, to give an analytic representation of the formal series.

\begin{theorem}\label{thm:borelhalf}
Put $\widehat Y(z)=\sum_{n\geq1}a_nz^n/n!$ and $\widehat C(z)=\sum_{n\geq1}c_nz^n/n!$. These series have radius one and admit the representations
\begin{align*}
 \widehat Y(z)&=-\int_0^\infty(e^{zy}-1)\frac{\theta(y)}y\dd y,\quad \Rea z<1,\\
 \widehat C(z)&=-z\widehat Y'(z)=\tfrac12(\E e^{zU_0}-1),\quad \Rea z<1.
\end{align*}
\end{theorem}
\begin{proof}
The radii of convergence follow from BV's growth estimate.
For $|z|<1$, the integrable function $(e^{|z|y}-1)\theta(y)/y$ bounds the sum of the absolute values in the first integral.
Both formulas extend to $\Rea z<1$ by the exponential decay of $\theta$ and the tail identity $\Pr(U_0>y)=2\theta(y)$.
\end{proof}

\subsection{Borel--Laplace sums}
Theorem~\ref{thm:borelhalf} gives analytic continuations of the Borel transforms along the negative real axis.
We now use Laplace integrals to obtain analytic functions having the original formal series as their asymptotic expansions.
For a formal series $U$ with Borel transform $\widehat U$, we use the negative-direction Borel--Laplace sum
$\mathcal S_\pi U(-1/p)=p\int_0^\infty e^{-px}\widehat U(-x)\dd x$ for $p>0$, whenever this integral exists.

\begin{theorem}\label{thm:borelsum}
For $p>0$ the Borel--Laplace sums along the negative real axis are
\begin{align*}
 \mathcal S_\pi Y(-1/p)&=p\int_0^\infty e^{-px}\widehat Y(-x)\dd x\\
   &=\Lambda(p)=p+\tfrac12\log(2\pi/p)+\log L(-1-\log p),\\
 \mathcal S_\pi C_{\rm form}(-1/p)&=p\Lambda'(p).
\end{align*}
\end{theorem}
\begin{proof}
Fubini's theorem applied first for $p>0$ gives
\[
 \int_0^\infty e^{-px}\widehat Y(-x)\dd x
 =\frac1p\int_0^\infty\frac{\theta(y)}{p+y}\dd y
 =\frac{\Lambda(p)}p .
\]
This identity also holds for $\Rea p>0$ by holomorphy.
Write $F(x)=\widehat Y(-x)$ and $A(p)=\Lambda(p)/p$.
Since $0\leq F'(x)\leq m_1$ and $0\leq F(x)\leq xm_1$, differentiation under the integral and integration by parts give
\[
 p\int_0^\infty e^{-px}\widehat C(-x)\dd x
 =-p\int_0^\infty xe^{-px}F'(x)\dd x
 =p(A(p)+pA'(p))=p\Lambda'(p).
\] The expression for $\Lambda$ is \eqref{eq:phi}.
\end{proof}
As $p\to+\infty$, the finite kernel expansion of the Stieltjes representation \eqref{eq:landau} recovers the formal series $Y(-1/p)$ from $\Lambda(p)$.
For $p\Lambda'(p)$, expand $(1+y/p)^{-2}$ in
\[
 p\Lambda'(p)=-p^{-1}\int_0^\infty (1+y/p)^{-2}\theta(y)\dd y.
\]
The remainder after $N$ terms is bounded by $(N+1)(y/p)^N$ in the kernel.
This gives $C_{\rm form}(-1/p)$ as the asymptotic expansion.

\subsection{Analytic continuation of the Borel transforms}
The estimates needed to extend the Borel transforms are proved in Section~\ref{subsec:sector}.
In particular, Lemma~\ref{lem:sector} gives a zero-free sector for $\Phi$ and bounds for its logarithm.
Since $|\arg w|<\pi/2$ on a right vertical line and $|\Arg(-z)|<\pi$ off the nonnegative real axis, the difference of the two arguments lies in $(-3\pi/2,3\pi/2)$.
This is why the larger sector on the logarithmic covering is needed.

\begin{theorem}\label{thm:borel}
For $z\notin[0,\infty)$ and $w=d+\ii v$, $d>0$,
\begin{equation}\label{eq:borel}
 \widehat Y(z)=\frac1{2\pi}\int_{-\infty}^{\infty}
            \frac{e^w}{w}\Lambda(w/(-z))\dd v ,
 \quad \log(w/(-z))=\Log w-\Log(-z).
\end{equation}
The integral converges absolutely and is independent of $d$. Together with the representation in Theorem~\ref{thm:borelhalf}, it gives a single-valued holomorphic continuation to $\C\setminus[1,\infty)$.
\end{theorem}
\begin{proof}
By the Laplace identity in Theorem~\ref{thm:borelsum}, the Laplace transform of $x\mapsto\widehat Y(-x)$ is $\Lambda(p)/p$ for $\Rea p>0$.
For $x>0$, invert this transform on $\Rea p=d/x$.
The function $\widehat Y(-x)$ is continuous and grows at most linearly. Lemma~\ref{lem:sector} gives absolute integrability of $\Lambda(p)/p$ on this line.
The substitution $w=xp$ yields \eqref{eq:borel} at $z=-x$.
For general $z\notin[0,\infty)$ the prescribed branch has $|\arg(w/(-z))|<3\pi/2$.
On compact $z$-sets the integrand is $O(|v|^{-3/2})$ uniformly, so it defines a holomorphic function there.
The integral in \eqref{eq:borel} agrees with the representation in Theorem~\ref{thm:borelhalf} on the negative real axis, and hence on the connected intersection of their domains.
The two representations therefore define a single holomorphic function on $\C\setminus[1,\infty)$.
This argument applies for every $d>0$.
\end{proof}

\subsection{Boundary values}\label{subsec:borelboundary}
For $\Rea z>0$, let $P_-(z)$ and $P_+(z)$ be the two values of $\Phi$ at $-z$ obtained using the logarithms $\Log z-\pi\ii$ and $\Log z+\pi\ii$, respectively.
The zero-free sector in Lemma~\ref{lem:sector} provides analytic logarithms of both functions.

\begin{corollary}\label{cor:dispersion}
Put $\Theta(z)=(\log P_-(z)-\log P_+(z))/(2\pi\ii)$ for $\Rea z>0$, with the analytic logarithms from Lemma \ref{lem:sector}.
For $x>0$ set
\[
 S(x)=\frac1{2\pi\ii}\int_{\sigma-\ii\infty}^{\sigma+\ii\infty}
        e^{zx}\frac{\Theta(z)}z\dd z,\quad \sigma>0.
\]
The integral defining $S$ is independent of $\sigma$.
The function $S$ is continuous on $(0,\infty)$, vanishes for $0<x\leq1$, and satisfies $S(x)=O(\log(2+x))$ as $x\to\infty$. Furthermore
\[
 -a_n=n!\int_1^\infty\frac{S(x)}{x^{n+1}}\dd x,\quad
 \widehat Y(z)=-\int_1^\infty\frac{zS(x)}{x(x-z)}\dd x .
\]
The first formula holds for $n\geq1$ and the second holds for $z\in\C\setminus[1,\infty)$.
For $x>1$, the boundary values satisfy $\widehat Y(x+\ii0)-\widehat Y(x-\ii0)=-2\pi\ii S(x)$.
\end{corollary}
See Section~\ref{subsec:jumps} for the proof.

We next give the corresponding jump formula for the automorphism groups.
Even local H\"older continuity of $S$ does not by itself justify differentiation of the boundary values.
We therefore need additional regularity of $S$.

\begin{corollary}\label{cor:autjump}
The function $S$ in Corollary~\ref{cor:dispersion} is continuously differentiable on $(1,\infty)$, and $S'$ is locally Dini continuous there (its modulus of continuity on each compact subinterval is integrable against $\dd h/h$ near zero).
The Borel transform $\widehat C$ of $C_{\rm form}(t)=\sum_{n\geq1}c_nt^n$ extends holomorphically to $\C\setminus[1,\infty)$ by
\[
 \widehat C(z)=-z\widehat Y'(z)=z\int_1^\infty\frac{S(u)}{(u-z)^2}\dd u.
\]
Its boundary values for $x>1$ satisfy
\begin{equation}\label{eq:autjump}
 \widehat C(x+\ii0)-\widehat C(x-\ii0)=2\pi\ii xS'(x).
\end{equation}
\end{corollary}
The proof, including the additional regularity of $S$ needed to justify the jump of $\widehat C$, is given in Section~\ref{subsec:jumps}.

\section{Inequalities for Euler characteristics}\label{sec:tpall}
\subsection{Strict total positivity}\label{sec:tp}
For $q=m$ we take $n\geq1$ and for $q=c$ we take $n\geq0$.
For a positive integer $k$ and strictly increasing $k$-tuples $r=(r_1,\ldots,r_k)$ and $s=(s_1,\ldots,s_k)$ of nonnegative integers, let
\[
 D_{r,s}^{(q)}(n)\coloneqq\det(q_{n+r_i+s_j})_{i,j=1}^k.
\]
Strict total positivity of a matrix means that every minor with increasing row and column indices is strictly positive.

\begin{theorem}\label{thm:tp}
For both sequences, $D_{r,s}^{(q)}(n)>0$ for all the indices above.
In particular, the infinite Hankel matrices of $(m_{n+1})_{n\geq0}$ and $(c_n)_{n\geq0}$ are strictly totally positive.
\end{theorem}

We give a proof using the finite matrix formula of Theorem~\ref{thm:matrix}, without the Landau function or its moment representation.
An alternative proof using the positive measures in Section~\ref{sec:landau} is given in the next subsection.

\begin{proof}\label{subsec:algtp}
The strategy is to construct, for any prescribed finite range of indices, a positive measure of finite support whose moments agree with the sequence in that range.
We choose sufficiently many distinct positive nodes so that the Cauchy--Binet formula gives strict positivity of the corresponding Hankel minors.
We construct these finite moment representations using polynomial identities and finite-dimensional linear algebra.

\medskip
\noindent\emph{Finite moment rules.}
Define linear functionals on real polynomials by $L_*(y^j)=[x^j]H(x)$ and $\ell_*(y^j)=d_j$, for $j\geq0$.
We first show algebraically that these functionals are strictly positive on every nonzero polynomial nonnegative on $[0,1]$.
For this purpose, we use the following finite moment construction.
For $a,b>0$ and $c=a+b$, set $\Lambda_{a,b}(y^j)=(a)_j/(c)_j$.
It satisfies
\[
 \Lambda_{a,b}(y^i(1-y)^j)=\frac{(a)_i(b)_j}{(c)_{i+j}},\quad
 \det(\Lambda_{a,b}(y^{i+j}))_{0\leq i,j<k}
 =\prod_{j=0}^{k-1}\frac{j!(a)_j(b)_j}{(c)_{k+j-1}}>0 .
\]
The first identity follows by induction on $j$ using the difference of consecutive moments.
For the determinant, change the columns from $y^j$ to $(1-y)^j$, factor $(a)_i/(c)_{i+k-1}$ from row $i$ and $(b)_j$ from column $j$.
The remaining columns are the monic polynomials $(c+i+j)_{k-1-j}$ in $i$ of degrees $k-1-j$; reversing columns gives the Vandermonde determinant, with the reversal sign cancelling the sign of the change of columns.
Multiplication of the functional by $y$ or by $1-y$ gives positive multiples of $\Lambda_{a+1,b}$ or $\Lambda_{a,b+1}$, respectively.
Thus the finite $k$-dimensional Jacobi matrix obtained by compressing multiplication by $y$ to polynomials of degree less than $k$ in the $\Lambda_{a,b}$ inner product is symmetric and strictly between zero and the identity, in the orthonormal polynomial basis.
Its off-diagonal entries are positive; hence its eigenvalues are distinct in $(0,1)$ and the first coordinate of every normalized eigenvector is nonzero.
The squared first coordinates give positive weights summing to one.
The finite moment rule at these $k$ eigenvalues is exact through degree $2k-1$: in the three-term multiplication matrix, a path from index zero to index $k$ and back has length at least $2k$.
This construction uses only finite operations, not the existence of a beta probability density.

Fix a degree bound $D\geq1$.
Apply this rule with $a=b=1$ and $k=D+1$ to get nodes $x_i\in(0,1)$ and weights $w_i>0$ with $\sum_iw_i=1$ and $\sum_iw_i x_i^j=1/(j+1)$ for $0\leq j\leq D$.
Then $H(t)$ agrees through degree $D$ with $\prod_i(1-x_it)^{-w_i}$.
To interpret the product, start with a constant variable at each node, with parameter $w_i$.
Combine two finite random variables $X,Y$ with parameters $a,b$ by taking $Z=UX+(1-U)Y$, where $U$ is independent and has the finite moment rule for $\Lambda_{a,b}$, with at least $D+1$ nodes.
Also take $X$ and $Y$ independent.
The mixed moment identity and binomial theorem give, through degree $D$,
\[
 \E(1-tZ)^{-a-b}=\E(1-tX)^{-a}\E(1-tY)^{-b}.
\]
Combine all nodes, leaving the largest until the final step.
The resulting parameter is one; its ordinary moments through degree $D$ are the coefficients of $H$.
All node values lie in $(0,1)$, and the final rule has at least $D+1$ distinct values, by fixing one value of the previous variable less than the largest node and varying the last $U$.
Thus $L_*$ is strictly positive on every nonzero nonnegative polynomial on $[0,1]$: choose $D$ at least its degree.
The identity $(1-x)^{-1}H(-x/(1-x))=H(x)$ also shows $L_*$ is invariant under reflection $y\mapsto1-y$.

Write $\mu_*=1/2=L_*(y)$ and equip polynomials with the inner product $\langle g,h\rangle=L_*(gh)$.
Let $E$ be the orthogonal complement of the constants in the polynomial space, and let $Q$ be the orthogonal projection onto $E$.
Define the compression of multiplication by $y$ to $E$ by $A_*g=Q(yg)$ for $g\in E$, and put $v=y-\mu_*$.
Taking the constant component of the formal resolvent of multiplication by $y$ (or using the block matrix inverse formula) gives
\[
 H(x)=\frac1{1-\mu_* x-x^2\langle v,(1-xA_*)^{-1}v\rangle}.
\]
Therefore $d_j=\langle v,A_*^jv\rangle$.
The vector $g(A_*)v$ is nonzero for every nonzero polynomial $g$, since its highest degree is $\deg g+1$.
The quadratic forms of $A_*$ and $I-A_*$ on $E$ are strictly positive, by the strict positivity of $L_*$ on $[0,1]$.
Consequently the forms $\ell_*(g^2)$, $\ell_*(yg^2)$ and $\ell_*((1-y)g^2)$ are strictly positive for $g\ne0$.
The same finite Jacobi matrix argument used above now gives strictly positive finite moment rules on $(0,1)$ for $\ell_*$, with arbitrarily many distinct nodes and exactness through arbitrarily large finite degrees (after division by its mass $d_0$).
Reflection sends $A_*$ to $I-A_*$ and $v$ to $-v$, hence $\ell_*$ is also reflection invariant.

\medskip
\noindent\emph{Change of basis.}
We next construct a totally nonnegative matrix, that is, a matrix all of whose minors are nonnegative, that produces the successive values of $c_n$.
For a polynomial $g$ define
\[
 (\mathcal Rg)(y)=(y-1/2)g(y)-\ell_{*,u}\frac{g(y)-g(u)}{y-u},\quad
 (\mathcal Pg)(y)=(\mathcal Rg)(y+1).
\]
The subscript $u$ indicates the variable to which the functional is applied.
For $y^m$ this gives $\sum_{i=0}^{m+1}([x^i]J(x))(1+y)^{m+1-i}$, so the matrix of $\mathcal P$ in the monomial basis agrees with $P$ of Theorem \ref{thm:matrix} in each finite range of degrees.
In particular $c_{n+1}=\ell_*(\mathcal P^n1)$ for $n\geq0$.
The recurrence $\mathcal R(yg)=y\mathcal Rg-\ell_*(g)$ and the resolvent identity show that $\mathcal Rg=g(A_*)v$; here $L_*(y g(A_*)v)=\ell_*(g)$.
Consequently $L_*(\mathcal Rg)=0$ and $L_*((\mathcal Rg)(\mathcal Rh))=\ell_*(gh)$.
Let $p_j,q_j$ be the monic orthogonal polynomials for $L_*,\ell_*$, respectively.
The preceding isometry and the leading term of $\mathcal R$ give $\mathcal Rq_j=p_{j+1}$, so $\mathcal Pq_j=p_{j+1}(y+1)$.

Let $O_r,O_d$ be the lower unit triangular matrices expanding monomials in the monic orthogonal bases $(-1)^jp_j(1-y)$ and $q_j(y)$, respectively, and let $E_0$ be the diagonal sign matrix with entries $(-1)^i$.
The matrices $O_r$ and $O_d$ are totally nonnegative.
Indeed, the multiplication matrices in the corresponding orthogonal bases are tridiagonal, with a positive diagonal change of basis to symmetric matrices with positive off-diagonal entries.
The symmetric finite principal truncations are positive definite because multiplication by the variable has strictly positive quadratic form for the corresponding functionals.
Their $LDL^{\mathsf T}$ factorizations have nonnegative bidiagonal factors and a positive diagonal, and therefore these truncations are totally nonnegative.
Conjugating back by the positive diagonal matrices preserves total nonnegativity.
The monomial expansion matrices are their output matrices, which are totally nonnegative by the production matrix theorem \cite[Theorem 2.9]{Sokal} (all finite ranges can be computed using sufficiently large finite truncations).
The connection coefficients $D_{mi}$ in $p_m(y+1)=\sum_i D_{mi}q_i(y)$ are given by
\[
 D=E_0O_r^{-1}E_0 O_d.
\]
This follows by expressing the reflected polynomials in the monomial basis and then in the $q_i$ basis.
The sign conjugate of the inverse of a unit triangular totally nonnegative matrix is totally nonnegative, by the complementary minor identity on finite principal truncations.
Thus $D$ is totally nonnegative, and so is the matrix $\mathbb P$ with entries $\mathbb P_{ij}=D_{j+1,i}$ (a transpose of a submatrix of $D$).
Unlike the matrix $P$ in Theorem~\ref{thm:matrix}, which acts on columns of monomial coefficients for $\mathcal P$, the matrix $\mathbb P$ acts on columns of coefficients in the $q_j$ basis, satisfies $\mathbb P_{ij}=0$ for $i>j+1$ and $\mathbb P_{j+1,j}=1$, and $c_{n+1}=d_0(\mathbb P^n)_{00}$.

\medskip
\noindent\emph{Finite truncations and the zeroth moment.}
Let $P_N$ be the principal $N$-by-$N$ truncation of $\mathbb P$.
The moments $r_j=d_0(P_N^j)_{00}$ are Hankel totally nonnegative, by \cite[Theorem 2.14]{Sokal} applied to a finite production matrix (or its zero extension).
We show that they have a finite positive moment representation with exactly $N$ positive nodes, and that the zeroth term $c_0$ can be included.
In the $q_j$ basis, $P_N$ represents $\mathcal P$ followed by deletion of the $q_N$ component on polynomials of degree less than $N$.
The zeros of $q_N$ are simple and in $(0,1)$ by the Jacobi compression above, hence $q_N(y-1)$ has constant nonzero sign on $[0,1]$.
If $P_N g=0$, then $\mathcal Pg=\gamma q_N$ for some scalar $\gamma$.
Translate by $-1$ and apply $L_*$ to conclude $\gamma L_*(q_N(y-1))=0$; therefore $\gamma=0$ and $g=0$ by the leading degree of $\mathcal Rg$.
Thus $P_N$ is invertible.
If $g=P_N^{-1}1$, then $\mathcal Pg=1+\gamma q_N$ with $\gamma=-1/L_*(q_N(y-1))$.
Applying $L_*(y\mathcal Rg)=\ell_*(g)$ gives
\begin{equation}\label{eq:masscorrection}
 d_0(P_N^{-1})_{00}=\mu_*-\eta_N,\quad
 \eta_N=\frac{L_*(yq_N(y-1))}{L_*(q_N(y-1))}>0.
\end{equation}

We verify strict positive definiteness of the matrices of the first $N$ moments in the usual and shifted Hankel forms.
For $1\leq l<N$ the minor of $P_N$ with rows $0,\ldots,l-1$ and columns $1,\ldots,l$ is positive.
Indeed it equals a minor of $D$ with rows $2,\ldots,l+1$ and columns $0,\ldots,l-1$.
In the product formula for $D$, choose the intermediate indices $2,\ldots,l+1$.
The minor of the first factor is a principal unit triangular determinant, and the second minor is
\[
 \det(O_d)_{2,\ldots,l+1\,;\,0,\ldots,l-1}
 =\frac{\det(d_{2+i+j})_{0\leq i,j<l}}{\prod_{i=0}^{l-1}\ell_*(q_i^2)}>0.
\]
This equality follows from expanding the monomials of degrees $2,\ldots,l+1$ by orthogonality and using a monic triangular change from $q_j$ to $y^j$.
All remaining Cauchy--Binet terms are nonnegative.
Define $U_{ij}=(P_N^i)_{0j}$ and $V_{ij}=(P_N^j)_{i0}$ for $0\leq i,j<N$.
Both are totally nonnegative by the output matrix theorem, applied also to the transpose; $V$ is unit upper triangular.
The leading principal minors of $U$ are positive: expand by its first row $\mathbf e_0^{\mathsf T}$, then use Cauchy--Binet on the remaining rows, which are the preceding rows multiplied by $P_N$.
The intermediate first $k-1$ indices in a minor of size $k$ give the positive minor of size $k-1$ by induction times the positive minor of $P_N$ just proved.
Hence $\det U>0$.
The symmetric matrices $(r_{i+j})_{0\leq i,j<N}=d_0UV$ and $(r_{i+j+1})_{0\leq i,j<N}=d_0UP_NV$ are positive semidefinite by Hankel total nonnegativity and are invertible by the preceding computations.
Both are therefore positive definite.
Their quotient, the first inverse times the second, is $V^{-1}P_NV$.
It follows that $P_N$ is similar to a symmetric positive definite matrix.

For completeness, equip polynomials with the positive semidefinite form whose moments are $r_j$.
Its null space is an ideal: Cauchy--Schwarz shows a null polynomial is orthogonal to every polynomial, and hence so is its product with $y$.
The characteristic polynomial of $P_N$ lies in the ideal by Cayley--Hamilton, so the quotient dimension is at most $N$ and the positive definiteness above makes it exactly $N$.
Multiplication by $y$ on this quotient is self-adjoint and positive definite and the constant polynomial is cyclic.
Thus its $N$ eigenvalues $\lambda_i$ are distinct and positive, with strictly positive spectral weights $w_i$ for the constant polynomial.
We have $r_j=\sum_iw_i\lambda_i^j$ for all $j\geq0$ and the inverse moment $\sum_iw_i/\lambda_i=d_0(P_N^{-1})_{00}$, the latter by the polynomial representation of the inverse modulo the characteristic polynomial.
Consequently the finite measure
\[
 \nu_N=\eta_N\delta_0+\sum_{i=1}^N(w_i/\lambda_i)\delta_{\lambda_i}
\]
has mass $\mu_*=c_0$, by \eqref{eq:masscorrection}, and its moments in degrees $1,\ldots,N$ equal $c_j$ in those degrees, since paths of length $j-1<N$ starting at zero do not leave the truncation.

\medskip
\noindent\emph{Strict positivity of Hankel minors.}
Take $N$ at least as large as all the indices of a given Hankel minor of $(c_j)_{j\geq0}$, and at least the size of the minor.
Cauchy--Binet expands its determinant as a sum over sets of nodes of products of positive weights and two generalized Vandermonde determinants.
For distinct positive increasing nodes and strictly increasing nonnegative exponents each such determinant is positive (the usual Vandermonde times a Schur polynomial).
Terms including a zero node are nonnegative by continuity, and there are enough positive nodes to obtain a strictly positive term.
For $(m_{j+1})_{j\geq0}$, take the finite measure obtained from $y\nu_N$ by multiplying its variable by an independent variable with the uniform finite moment rule $\Lambda_{1,1}$ above.
The moments are $c_{j+1}/(j+1)=m_{j+1}$ through the required degree, and fixing one positive uniform node yields at least $N$ distinct positive product nodes.
The same determinant argument applies.
This proves the theorem.
\end{proof}

\subsection{Log-convexity and inequalities}
The total positivity theorem implies inequalities between the Euler characteristics.
There is also a stronger conclusion about moment sequences obtained from Hankel minors, which uses the positive measures of Section~\ref{sec:landau}.

\begin{corollary}\label{cor:minormoments}
For every fixed $r,s,n$ as in Theorem~\ref{thm:tp}, the sequence $(D_{r,s}^{(q)}(n+l))_{l\geq0}$ is a Stieltjes moment sequence with a representing measure of full support on $[0,\infty)$.
The same holds for every iterate of the Tur\'an operator $(\mathcal Lq)_n\coloneqq q_nq_{n+2}-q_{n+1}^2$.
\end{corollary}
\begin{proof}
The Andr\'eief identity, obtained by expanding the two determinants and applying Fubini, gives
\begin{equation}\label{eq:andreief}
 D_{r,s}^{(q)}(n)=\frac1{k!}\int_{(0,\infty)^k}
    \det(y_j^{r_i})\det(y_j^{s_i})\prod_{j=1}^k\dd\sigma_n^q(y_j).
\end{equation}
Both generalized Vandermonde determinants are positive for $0<y_1<\cdots<y_k$.
Indeed, a nonzero linear combination of $k$ distinct nonnegative powers of $y$ has at most $k-1$ distinct positive zeros, by division by the lowest power and induction using Rolle's theorem.
The sign is positive by evaluating at $y_j=T^{j-1}$ for large $T$ and using the unique highest exponent (the rearrangement inequality).
On any other ordering the determinants acquire the same permutation sign, so their product is positive whenever the coordinates are distinct.
Since each measure $\sigma_n^q$ has full support, the integral in \eqref{eq:andreief} is strictly positive, giving an alternative analytic proof of Theorem~\ref{thm:tp}.

Replacing $n$ by $n+l$ introduces the factor $(\prod_j y_j)^l$. Push forward the positive measure in \eqref{eq:andreief} by the product map $(y_1,\ldots,y_k)\mapsto\prod_j y_j$. Its support is $[0,\infty)$: any open interval in $(0,\infty)$ contains products of suitably chosen distinct positive coordinates, and a neighborhood of such coordinates has positive measure.
Thus $(D_{r,s}^{(q)}(n+l))_{l\geq0}$ is a Stieltjes moment sequence with a representing measure of full support.
Taking $r=s=(0,1)$ gives the sequence $((\mathcal Lq)_{n+l})_{l\geq0}$.
The argument uses only positivity, full support and finiteness of all moments, so it applies again to the new measure at each iteration.
\end{proof}
Baek, Choi and Yoo \cite[Theorem 2.11 of the preprint]{BCY} showed that fixed Hankel minors of a Stieltjes moment sequence form a Stieltjes moment sequence. Wang and Zhu \cite[Theorem 2.3 of the preprint]{WZ} proved that every Stieltjes moment sequence is infinitely log-convex.
Here the representing measures have full support, so the corresponding positivity assertions are strict.
If $H_k^{(q)}(n)=\det(q_{n+i+j})_{i,j=0}^{k-1}$ and $H_0^{(q)}=1$, the Desnanot--Jacobi identity also gives
\[
 H_k^{(q)}(n)H_k^{(q)}(n+2)-H_k^{(q)}(n+1)^2
 =H_{k+1}^{(q)}(n)H_{k-1}^{(q)}(n+2)>0 .
\]

\begin{corollary}\label{cor:inequalities}
For $n,r,s\geq1$,
\[
 \frac{m_nm_{n+r+s}}{m_{n+r}m_{n+s}}
   >\frac{(n+r)(n+s)}{n(n+r+s)}>1 .
\]
For $p,q\geq1$ one has $c_{p+q}>2c_pc_q$, and for $p,q>1$,
\[
 m_pm_q<\frac{p+q-1}{pq}m_1m_{p+q-1}.
\]
The sequence $c_n$ is strictly increasing for $n\geq2$ and $m_n$ is strictly increasing for $n\geq2$, although $m_2<m_1$.
\end{corollary}
\begin{proof}
For each admissible shift $n$, the principal minor with row and column indices $0,1$ gives $q_nq_{n+2}>q_{n+1}^2$.
Thus $q_{n+1}/q_n$ increases strictly for both $q=m$ and $q=c$.
The minor of the shifted Hankel matrix of $c$ with row indices $0,r$ and column indices $0,s$ gives $c_nc_{n+r+s}>c_{n+r}c_{n+s}$.
Substituting $c_j=jm_j$ gives the first inequality.
For $1\leq i\leq j$, the increasing ratios give $c_ic_j<c_{i-1}c_{j+1}$. Starting from $c_pc_q$, repeat this step until the smaller index reaches $0$, or stop at $1$ if $p,q>1$.
The two bounds follow from $c_0=1/2$ and $c_j=jm_j$ for $j\geq1$.
Since $c_1=c_2=1/24$ and $c_3=161/1920$, one has $c_{n+1}/c_n\geq161/80$ for $n\geq2$, with equality only at $n=2$.
This and $m_{n+1}/m_n=n c_{n+1}/((n+1)c_n)$ give the monotonicity.
\end{proof}

\begin{corollary}\label{cor:zetaminor}
Let $r=(r_1,\ldots,r_k)$ and $s=(s_1,\ldots,s_k)$ be strictly increasing tuples of nonnegative integers as in Theorem \ref{thm:tp}.
Set $S=\sum_{i=1}^k(r_i+s_i)$.
For $n\geq1$,
\[
 \det(Z_f(-n-r_i-s_j))_{i,j=1}^k
   =(-1)^{kn+S}e^{kn+S}D_{r,s}^{(c)}(n).
\]
The same formula holds at $n=0$ if $r_1+s_1>0$.
If $n=0$ and $r_1=s_1=0$, the determinant instead has sign $(-1)^{S+1}$.
\end{corollary}
\begin{proof}
Extract the row and column signs and exponential factors in \eqref{eq:zero}.
The only exceptional entry arises from $Z_f(0)=-1/2$, whereas $c_0=1/2$. At $n=0$, $r_1=s_1=0$, let $T=(c_{r_i+s_j})$. After the extraction, the matrix has only its top-left entry changed, from $c_0$ to $-c_0$. Its determinant is $\det T-2c_0\det T_{2:k,2:k}$.
Set $D_j=\det T_{1:j,1:j}$ and $E_j=\det T_{2:j,2:j}$, with $E_1=1$.
For $j\geq2$, the Desnanot--Jacobi identity gives $D_{j-1}E_j-D_jE_{j-1}>0$ because both cross minors are positive.
Thus $D_k/E_k\leq D_1/E_1=c_0$, and $D_k-2c_0E_k<0$.
\end{proof}
Further bounds include the upper estimates
$c_{n+1}/c_n<n+1/2$ and $c_n\leq(3/2)_{n-1}/24$ (Corollary~\ref{cor:upperratio}), and the sharp factorial lower bound in Corollary~\ref{cor:factoriallower}.

\subsection{Asymptotics of Hankel determinants}
The following result concerns fixed row and column indices.
The notation $D_{r,s}^{(q)}(n)$ is as in Theorem~\ref{thm:tp}.

Put $\delta_m=-1/2$ and $\delta_c=1/2$.
Fix two strictly increasing lists $r=(r_1,\ldots,r_k)$ and $s=(s_1,\ldots,s_k)$ of nonnegative integers.
For the minor $D_{r,s}^{(q)}(n)=\det(q_{n+r_i+s_j})_{i,j=1}^k$, write
\[
 K=\frac{k(k-1)}2,\quad S=\sum_i(r_i+s_i),\quad E=S-K,\quad
 C_{r,s}=\frac{\Delta(r)\Delta(s)}{\prod_{j=0}^{k-1}j!},
\]
where $\Delta(r)=\prod_{i<j}(r_j-r_i)$ and similarly for $s$.

\begin{theorem}\label{thm:fixedminor}
For either sequence $q=m,c$,
\begin{equation}\label{eq:fixedmain}
 D_{r,s}^{(q)}(n)\sim q_n^k C_{r,s}n^E
 \quad(n\to\infty).
\end{equation}
For contiguous row and column indices $0,\ldots,k-1$ this reads
\begin{equation}\label{eq:fixedcontig}
 H_k^{(q)}(n)\sim q_n^k n^K\prod_{j=0}^{k-1}j!.
\end{equation}
\end{theorem}
The proof is given in Section~\ref{subsec:fixedproof}.
The fixed-size asymptotic formula also has a precise range of validity for contiguous minors whose size increases with $n$.
For $k=k(n)$, set
\[
 T_k^{(q)}(n)\coloneqq
 \frac{H_k^{(q)}(n)}{q_n^k n^{k(k-1)/2}\prod_{j=0}^{k-1}j!}.
\]
For both Euler characteristic sequences, $T_k^{(q)}(n)\to1$ if and only if $k=o(n^{1/3})$.
If $k/n^{1/3}\to t\in[0,\infty)$, the ratio tends to $e^{t^3/6}$; if $k/n^{1/3}\to\infty$, it tends to infinity.
These statements follow from the more general Theorem~\ref{thm:transition}.
Appendix~\ref{sec:hankel} provides proofs, finer asymptotic estimates, and related results on orthogonal polynomials.

\section{Alternative proofs of known results}\label{sec:known}
We show how the formulas in the preceding sections recover the sign and asymptotic theorem of Borinsky and Vogtmann and the denominator theorem of Smillie and Vogtmann.
The proofs given first are independent of the Landau representation.
They also do not use the shifted gamma expansion or Lambert $W$ coefficient formula of BV.

\subsection{The sign theorem}\label{subsec:sign}
\begin{theorem}\label{thm:sign}
For every $n\geq1$, we have $a_n<0$ and $c_n>0$.
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:matrix}, the entries of $\boldsymbol d$ are positive and the entries of $P$ are nonnegative.
The term with all indices zero in the matrix product gives $c_n\geq d_0P_{00}^{n-1}=1/(24\,2^{n-1})>0$.
Since $a_n=-c_n/n$, the result follows.
\end{proof}

This recovers the sign assertion of BV \cite[Theorem A]{BV}.
It has a purely algebraic proof.
The Stieltjes moment formula gives another proof, as noted in Section~\ref{subsec:analyticgrowth}.

\subsection{The leading asymptotic formula}\label{subsec:elementaryasymp}
\begin{theorem}\label{thm:knownsign}
As $n\to\infty$,
\begin{equation}\label{eq:mainasympt}
 \begin{aligned}
 a_n&\sim-\frac{\Gamma(n-\tfrac12)}{\sqrt{2\pi}(\log n)^2},\\
 c_n&\sim \frac{\Gamma(n+\tfrac12)}{\sqrt{2\pi}(\log n)^2}.
 \end{aligned}
\end{equation}
\end{theorem}

The formula for $a_n$ is the asymptotic assertion in \cite[Theorem A]{BV}.
We give an elementary coefficient argument using the matrix formula, which does not require the Landau function or the saddle-point method.
We use three ingredients from the proof of Theorem~\ref{thm:tp}: the finite moment rules, the reflection invariance of the linear functional $\ell_*$ defined by $\ell_*(y^j)=d_j$, and the polynomial operator $\mathcal P$.
The full total positivity theorem is not needed.
Recall that
\[
 (\mathcal Pg)(y)=(y+1/2)g(y+1)-\ell_{*,u}\frac{g(y+1)-g(u)}{y+1-u},
\]
where the subscript $u$ indicates the variable to which the functional is applied.
Recall that $M(s)=\exp(s(\Log s-1))$ for $s$ off the nonpositive real axis and that $M(0)=1$.

\begin{proof}
Put $P_m^*=\mathcal P^m1$.
We begin with two elementary coefficient estimates.
From the logarithmic derivative of $J$ in the proof of Theorem \ref{thm:matrix},
\begin{equation}\label{eq:selementary}
 n(n+1)s_n=1-\sum_{i=1}^{n-1}s_i-\sum_{i=1}^{n-1}\frac{i s_i}{n+1-i}.
\end{equation}
Thus $s_n\leq1/(n(n+1))$.
Since the series of absolute values of the coefficients of $\log H$ has sum one, the exponential series is absolutely convergent at $x=1$ and $\sum s_i=1-e^{-1}$.
The final sum in \eqref{eq:selementary} is $O(\log n/n)$ by the upper bound on $s_i$, so $d_j=s_{j+2}\sim1/(ej^2)$.

For polynomials $g$ with nonnegative coefficients the formula for $\mathcal P$ on monomials implies, coefficient by coefficient,
\[
 (y+1/3)g(y+1)\leq\mathcal Pg(y)\leq(y+1/2)g(y+1).
\]
Indeed the subtracted sum is bounded coefficientwise by $(\sum d_i)g(y+1)$, with $\sum d_i=1/2-e^{-1}<1/6$.
All $P_m^*$ have nonnegative coefficients.
For $Y\geq1$ define
\[
 A(Y)=(Y+1)J(1/(Y+1))=M(Y+1)/M(Y).
\]
The difference quotient expression for $\mathcal P$ and the finite geometric sum for a monomial give
\begin{align*}
 P_{l+1}^*(Y)&=A(Y)P_l^*(Y+1)+E_l(Y),\\
 E_l(Y)&=\sum_{i\geq0}\frac{\ell_{*,u}(u^i P_l^*(u))}{(Y+1)^{i+1}}
 \in[0,d_0(3/2)_l/Y].
\end{align*}
All sums are absolutely convergent: $0\leq d_i\leq d_0$ by the finite moment rules, and $P_l^*(1)\leq(3/2)_l$ by the coefficientwise upper estimate.
The equality follows by expanding $1/(Y+1-u)$ as a geometric series for the finite polynomial difference quotient.
We have $A(Y)\geq Y+1/2-d_0/Y$ for $Y\geq1$.
Accordingly, for $D_l(Y)=M(Y+l)/M(Y)$,
\[
 D_l(Y)\geq(Y+1/2)_l\prod_{j=0}^{l-1}\left(1-\frac{d_0}{(Y+j)(Y+j+1/2)}\right)
 \geq\tfrac{11}{12}(Y+1/2)_l.
\]
The last inequality follows from $d_0=1/24$ and $\sum_{j\geq1}j^{-2}\leq2$.
For $Y=1$ telescope the preceding recurrence, dividing each error term by $D_{l+1}(Y)$ where $l=m-1-j$, $Y=1+j$.
The bound on $E_l$ gives
\[
 0\leq\frac{P_m^*(1)}{D_m(1)}-1
 =\sum_{j=0}^{m-1}\frac{E_{m-1-j}(1+j)}{D_{m-j}(1+j)}
 \leq C\frac{\log(m+1)}{m+1},
\]
because $(3/2)_l/(Y+1/2)_{l+1}\leq1/(Y+l+1/2)$ for $Y\geq1$.
Since $M(1)=e^{-1}$, this proves $P_{n-1}^*(1)\sim eM(n)$.

Consider the finite probability distribution $\pi_m(j)=[y^j]P_m^*(y)/P_m^*(1)$.
Its masses are bounded by $12/11$ times the coefficients of the polynomial probability generating function
\[
 \frac{(y+1/2)_m}{(3/2)_m}=\prod_{i=1}^m(1-p_i^*+p_i^* y),\quad p_i^*=\frac1{i+1/2}.
\]
This follows from the coefficientwise upper estimate and $P_m^*(1)\geq D_m(1)\geq(11/12)(3/2)_m$ for $m\geq1$.
The product is the probability generating function of a sum of independent Bernoulli variables of mean $h_m=\sum_i p_i^*\sim\log m$.
Its centered sixth moment is $O(h_m^3)$: terms with any index occurring exactly once vanish by independence, and the remaining terms involve at most three distinct indices, whose centered moments of order at least two are bounded by a constant times $p_i^*$.
It follows that the $\pi_m$-mass outside $|j-h_m|\leq\varepsilon h_m$ is $O_\varepsilon(h_m^{-3})$ for every fixed $\varepsilon>0$.
On the central interval $d_j\sim1/(ej^2)$ uniformly as $m\to\infty$; the complement contributes $o(h_m^{-2})$ since $d_j\leq d_0$.
Letting $\varepsilon\downarrow0$ now gives $\sum_j\pi_m(j)d_j\sim1/(eh_m^2)$.
Consequently
\[
 c_n=\ell_*(P_{n-1}^*)=P_{n-1}^*(1)\sum_j\pi_{n-1}(j)d_j
 \sim\frac{(n/e)^n}{(\log n)^2},\quad m_n=c_n/n .
\]
Stirling's formula gives \eqref{eq:mainasympt}.
\end{proof}
The analytic alternative is given in Section~\ref{subsec:analyticgrowth}.
The ordinary generating series $Y$ and $C_{\rm form}$ therefore have radius of convergence zero, and their Borel transforms have radius one.

The estimates in the preceding proof also give a lower bound valid in every rank.
\begin{corollary}\label{cor:factoriallower}
For $n\geq1$, we have $c_n\geq(n-1)!/24$, with equality exactly for $n=1,2$.
\end{corollary}
\begin{proof}
With $P_m^*=\mathcal P^m1$ as above, the coefficientwise lower estimate for $y\geq0$ gives the first shift factor $y+1/3$; at all subsequent arguments $y+j\geq1$, the preceding bound on $A(y+j)$ applies.
For $m\geq1$ this yields
\[
 \frac{P_m^*(y)}{(y+1/2)_m}\geq\frac{y+1/3}{y+1/2}
 \prod_{j=1}^{m-1}\left(1-\frac{d_0}{(y+j)(y+j+1/2)}\right).
\]
Put $w=y-1/2$ and restrict to $0\leq y\leq1$.
The product is at least $11/12$, hence $P_m^*(y)/m!\geq(11/12)(5/6+w)\prod_{j=2}^m(1+w/j)$.
The functional $24\ell_*$ has mass one and is invariant under $w\mapsto-w$; its second moment is $13/240$, as follows from $d_0,d_1,d_2$ in Section \ref{subsec:matrix}.
All the even coefficients of the displayed product are nonnegative, so applying $24\ell_*$ and keeping the constant and quadratic terms gives
\[
 \frac{24c_{m+1}}{m!}\geq\frac{11}{12}\left(\frac56+\frac{13}{240}\left(\sum_{j=2}^m\frac1j+\frac56\sum_{2\leq i<j\leq m}\frac1{ij}\right)\right).
\]
At $m=18$ the right side is $749444641579/746197401600>1$, and it increases thereafter.
For $3\leq n\leq18$, the finite matrix formula of Theorem \ref{thm:matrix} gives the minimum of $24c_n/(n-1)!$ as $161/160$ (at $n=3$).
This finite check can be reproduced by generating $s_j$ by \eqref{eq:spositive} through $j=19$, forming $\mathcal W=J/(1-x)$ to the required degree, and evaluating the indicated matrix powers in rational arithmetic.
Together with $c_1=c_2=1/24$ this proves $c_n\geq(n-1)!/24$ for all $n\geq1$, with equality exactly at $n=1,2$.
\end{proof}

\subsection{Denominator bounds}\label{subsec:den}
\begin{theorem}\label{thm:den}
For a prime $p$ and rank $r=n+1\geq2$, set
\[
 m=\left\lfloor\frac{r}{p-1}\right\rfloor,\quad
 \alpha_p(r)=\sum_{j\geq0}\left\lfloor\frac{r}{p^j(p-1)}\right\rfloor
             =m+v_p(m!).
\]
Then
\[
 v_p(a_n)\geq-\alpha_p(r),\quad
 v_p(c_n)\geq-\alpha_p(r)+v_p(n).
\]
Both inequalities are equalities if $p-1\mid r$ and $p\nmid n$.
Here $v_p$ denotes the $p$-adic valuation.
\end{theorem}

This recovers the bound and the sufficient condition for equality in \cite[Theorem 4.3]{SV2}.
The earlier cases appear in \cite[Corollary 5.2]{SV} and \cite[Proposition 4.2]{SV2}.
The assertion for $\Aut(F_r)$ follows from $c_{r-1}=-(r-1)a_{r-1}$ for $r\geq2$.

We first establish a formal coefficient lemma that determines the lowest possible degree in $t$ at which a given monomial in the variables $u_k$ can occur.
This will be used to estimate the $p$-adic valuations of the coefficients of the Euler characteristic generating series.
Recall from Section~\ref{subsec:hurwitz} that the linear map $\mathcal N_{\alpha,h}$ is defined by
\[
 \mathcal N_{\alpha,h}(t^j)=\prod_{i=0}^{j-1}(z+\alpha+ih)^{-1}.
\]
For a finitely supported multi-index $\mu$ of nonnegative integers, write $\mu!=\prod_k\mu_k!$ and $u^\mu=\prod_k u_k^{\mu_k}$.
\begin{lemma}\label{lem:coeff}
For independent indeterminates $u_k$, put
\[
 \mathcal Y=\log\mathcal N_{\alpha,h}^{-1}
         \exp\left(\sum_{k\geq1}u_kz^{-k}\right),
 \quad A_{n,\mu}=\mu![t^nu^\mu]\mathcal Y.
\]
If $L=\sum\mu_k>0$, $K=\sum k\mu_k$, and $N=K+L-1$, then
\[
 A_{n,\mu}\in h^{L-1}\mathbb Z[\alpha,h],\quad
 A_{n,\mu}=0\ (n<N),\quad
 A_{N,\mu}=h^{L-1}N^{L-2}\prod k^{\mu_k}.
\]
\end{lemma}

\begin{proof}[Proof of Lemma \ref{lem:coeff}]
For each $k$, replace $u_k$ by $\sum_{a=1}^{\mu_k}u_{k,a}$ and extract the coefficient of $\prod_k\prod_{a=1}^{\mu_k}u_{k,a}$. Each set of $\mu_k$ labels can occur in $\mu_k!$ orders, so this coefficient is $\mu!$ times the coefficient of $u^\mu$.
The ordinary logarithm gives a sum over set partitions, with weight $(-1)^{l-1}(l-1)!$ for $l$ blocks; the block with total label index $q$ contributes $\mathcal N^{-1}(z^{-q})$.
The Newton coefficients are integral polynomials in $\alpha,h$.
Hence $A_{n,\mu}\in\mathbb Z[\alpha,h]$.

Using the linear isomorphism $\mathcal N=\mathcal N_{\alpha,h}$, define a product $\star$ on formal series in $t$ by
\[
 f\star g=\mathcal N^{-1}\bigl(\mathcal N(f)\mathcal N(g)\bigr).
\]
For monomials, this product is given by
\[
 t^i\star t^j=\sum_{l\geq0}h^l
         \frac{(i)_l(j)_l}{l!}t^{i+j+l}.
\]
Let $P_{i,j,l}\coloneqq[t^{i+j+l}](t^i\star t^j)$.
By triangularity, the product starts in degree $i+j$.
For $i\geq1$, multiply $\mathcal N(t^i)\mathcal N(t^j)$ by $z+\alpha+(i-1)h$.
The result is $\mathcal N(t^{i-1})\mathcal N(t^j)$.
Comparing the coefficients of $\mathcal N(t^{i+j+l-1})$ by the recurrence in Section~\ref{subsec:hurwitz} gives
\[
 P_{i,j,l}=P_{i-1,j,l}+(j+l-1)hP_{i,j,l-1}\quad(l\geq0),
\]
where $P_{0,j,l}=\boldsymbol1_{l=0}$ and $P_{i,j,-1}=0$.
Induction on $i+l$ now gives $P_{i,j,l}=h^l(i)_l(j)_l/l!$.
Let $D=\mathcal N^{-1}(\sum u_kz^{-k})$, $\mathcal D=t\partial_t$, and $Y_\lambda=\log\exp_\star(\lambda D)$.
The multiplication table gives
\begin{equation}\label{eq:tree}
 \partial_\lambda Y_\lambda=\sum_{l\geq0}(ht)^l
 (\mathcal D)_l D(t)[w^l]
 \exp\left(Y_\lambda(t/(1-w))-Y_\lambda(t)\right).
\end{equation}
Indeed, $[w^l]E(t/(1-w))=(\mathcal D)_lE(t)/l!$ for a series $E$, and division by $E(t)=e^{Y_\lambda(t)}$ gives the formula.
Write $\Delta=Y_\lambda(t/(1-w))-Y_\lambda(t)$.
Since $w$ divides $\Delta$, the term $\Delta^j/j!$ can contribute to $[w^l]$ only if $j\leq l$.
The factor $(\mathcal D)_lD$ supplies one label.
If the $j$ copies of $\Delta$ carry the remaining $L-1$ labels in groups of sizes $L_1,\ldots,L_j$, induction gives at least $\sum_{a=1}^j(L_a-1)=L-1-j$ powers of $ht$ from these groups.
The factor $(ht)^l$ brings the total to at least $L-1$. Each label of index $k$ also contributes at least $t^k$, so the lowest possible degree in $t$ is $K+L-1$.

The inverse transform shows that $[t^j]\mathcal N^{-1}(z^{-q})$ is homogeneous of degree $j-q$ in $\alpha,h$ for $j\geq q$.
In each product over the blocks, the indices $q$ sum to $K$.
Hence $A_{n,\mu}$ is homogeneous of degree $n-K$ whenever $n\geq K$.
Since $N-K=L-1$ and $h^{L-1}$ divides $A_{N,\mu}$, the quotient is constant.
We may therefore compute it at $h=1$. Apply $\mathcal D$ at fixed $u$, then substitute $u_k=x_kt^{-k-1}$.
Write the transformed series as $\widetilde Y_\lambda(t,x)=t^{-1}F_\lambda(x)+O(1)$ in each fixed multidegree in $x$.
Set $w=tv$.
In the first term of $\Delta$, replacing $t$ by $t/(1-tv)$ at fixed $u$ also replaces $x_k$ by $x_k(1-tv)^{-k-1}$.
Thus the constant term of the transformed difference is $v(\mathcal E-1)F_\lambda$, where $\mathcal E=\sum(k+1)x_k\partial_{x_k}$.
The lowest part of $(\mathcal D)_lD$ is $\sum (k)_l x_kt^{-1}$; summing the exponential coefficients yields
\[
 \partial_\lambda F_\lambda
    =\sum_{k\geq1}x_k(1-(\mathcal E-1)F_\lambda)^{-k},
 \quad F_0=0 .
\]
Let $w_0=\sum kx_ke^{(k+1)w_0}$ be the formal solution with zero constant term and $q=e^{-w_0}$.
Define
$F=q-1+\sum(k+1)x_kq^{-k}$. Direct differentiation of $w_0$ gives $\partial_{x_k}F=q^{-k}$ and $(\mathcal E-1)F=1-q$. Therefore $F_\lambda=F(\lambda x)$ solves this initial value problem, uniquely degree by degree.
For $L\geq2$, choose an integer $b$ with $\mu_b>0$. Lagrange inversion applied after replacing $x$ by $v x$ gives
\[
 [v^{L-1}]e^{bw_0(vx)}
 =\frac{b}{L-1}[w^{L-2}]e^{bw}
      \left(\sum_k kx_ke^{(k+1)w}\right)^{L-1}.
\]
Extracting $x^{\mu-\boldsymbol e_b}$ and dividing by $\mu_b$ (since $\partial_{x_b}F=e^{bw_0}$) gives the coefficient $N^{L-2}\prod k^{\mu_k}/\mu!$.
For $L=1$, the linear term gives the same formula.
This proves the lemma.
\end{proof}
\begin{proof}[Proof of Theorem \ref{thm:den}]
Suppose first that $p$ is odd.
As in Section~\ref{subsec:hurwitz}, we set
\[
 u_k\coloneqq\frac{(-1)^k}{k}\zeta(-k,1/2).
\]
By \eqref{eq:hurwitz}, the contribution of $\mu$ to $a_n$ is $A_{n,\mu}(1/2,1)u^\mu/\mu!$. Only odd $k$ contribute.
Put $w_k=\max(0,-v_p(u_k))$ for $u_k\ne0$ and $w_k=0$ otherwise.
The von Staudt--Clausen theorem gives
\[
 w_k\leq v_p(k)+v_p(k+1)+\boldsymbol1_{p-1\mid k+1}
       \leq\left\lfloor\frac{k+1}{p-1}\right\rfloor .
\]
For the second inequality, put $j=v_p(k)+v_p(k+1)$.
Since $k$ and $k+1$ are coprime, one of them is divisible by $p^j$.
Thus $k+1\geq p^j\geq j(p-1)+1$.
If $p-1$ divides $k+1$, the integer $(k+1)/(p-1)$ is strictly greater than $j$ and hence at least $j+1$.
Every nonzero term has $\sum\mu_k(k+1)\leq r$.
Write $S=\sum_{w_k>0}\mu_k w_k$ and $T_0=\sum_{w_k=0}v_p(\mu_k!)$. Legendre's formula bounds $(p-1)v_p(\mu_k!)\leq\mu_k-1$ for $\mu_k>0$, so $S+T_0\leq m$. Also
$\sum_{w_k>0}v_p(\mu_k!)\leq v_p(S!)\leq v_p(m!)$ by integrality of multinomial coefficients. Lemma \ref{lem:coeff} now bounds the negative valuation of each term by $m+v_p(m!)$.

Suppose $r=m(p-1)$ and multiply by $p^mm!$.
For a term to survive modulo $p$, we must have $\sum_k(k+1)\mu_k=r$ and $k+1=(p-1)w_k$ whenever $\mu_k>0$.
Indeed, a strict inequality at either step gives $S+T_0<m$.
In particular, an index with $w_k=0$ cannot occur, since $(p-1)v_p(\mu_k!)<\mu_k$ for $\mu_k>0$.
The only possible $k$ are $p-2$, and additionally $k=3$ for $p=3$.
Indeed for $k+1=b(p-1)$ equality requires $b\leq1+v_p(k)+v_p(k+1)$. Suppose $b\geq2$.
If $p\mid b$, put $j=v_p(b)$.
Then $p\nmid k$ and $b\geq p^j>j+1$, a contradiction.
Thus $p\nmid k+1$, and $b\leq1+v_p(k)$ implies $j=v_p(k)\geq1$.
For $j\geq2$ this contradicts $b\geq(p^j+1)/(p-1)>j+1$.
For $j=1$ we have $b=2$, so $p$ divides $k=2p-3$ and hence $p=3$.
The von Staudt--Clausen congruence and Fermat's theorem yield $pu_{p-2}\equiv-1/2\pmod p$.
The lowest-degree coefficient in Lemma \ref{lem:coeff} thus gives
\[
 p^mm!a_{r-1}\equiv(r-1)^{m-2}\pmod p
\]
for $p\geq5$.
For $p=3$, the additional terms have $\mu_1+2\mu_3=m$ and $v_3(u_3)=-2$.
If $\mu_3>0$ and $L\geq2$, the lowest-degree coefficient contains the factor $3^{\mu_3}$, while $m!/\mu!$ is integral, so the terms vanish.
The exception is $m=2$, $\mu_3=1$.
In this case $18u_3=7/160$ and $18u_1^2/2=1/64$ are both congruent to $1$ modulo $3$, so the residue is $2$.
This proves equality whenever $p\nmid r-1$ (negative exponents in the congruence occur only for $m=1$ and a unit).

For $p=2$, the identity $\mathcal N_{1,2}(B(2t))(z)=\mathcal N_{1/2,1}(B)(z/2)$ follows by comparing the images of each monomial.
Thus the inputs $u'_k=2^ku_k$ with $(\alpha,h)=(1,2)$ give $Y(2t)$ after inversion and ordinary logarithm.
For odd $k$, $v_2(u'_k)=-1-v_2(k+1)$.
The factor $h^{L-1}$ in the lemma bounds the negative valuation of each contribution to $2^na_n$ by
\[
 1+\sum_k\mu_kv_2(k+1)+\sum_k v_2(\mu_k!)\leq1+v_2(r!).
\]
The inequality follows by counting partitions of an $r$-element set into $\mu_k$ unordered blocks of size $k+1$ and a distinguished remainder of size $R=r-\sum\mu_k(k+1)$: the quotient $r!/(R!\prod ((k+1)!)^{\mu_k}\mu_k!)$ is integral.
Since $\alpha_2(r)=r+v_2(r!)$, the desired bound follows.
Suppose $r=2s$.
If any odd $k\geq3$ occurs, then $v_2((k+1)!)>v_2(k+1)$, so the bound is strict.
If only $k=1$ occurs and $R>0$, then $R\geq2$ and $v_2(R!)>0$, again giving strict inequality.
Thus only $\mu_1=s$ can give equality. Its contribution to $2^na_n$ is $2^{s-1}(2s-1)^{s-2}(u'_1)^s/s!$, where $u'_1=-1/12$. Its valuation is $-1-s-v_2(s!)=-1-v_2((2s)!)$.
This gives equality for even $r$. All assertions for $c_n$ follow from $c_n=-na_n$.
\end{proof}

Let $p$ be odd and $r=m(p-1)$.
The proof gives $p^mm!a_{r-1}\equiv(r-1)^{m-2}\pmod p$ except when $(p,r)=(3,4)$, in which case the residue is $2$.
If $p\mid r-1$ and $(p,r)\ne(3,4)$, then $m\geq3$, so $v_p(a_{r-1})\geq-\alpha_p(r)+1$.
The congruence is not claimed to be new in the range of the known equality theorem.

\begin{corollary}\label{cor:padic}
Both $Y(t)$ and $\sum_{n\geq1}c_nt^n$ have $p$-adic radius of convergence $p^{-p/(p-1)^2}$.
\end{corollary}
\begin{proof}
Legendre's formula gives $\alpha_p(n+1)=pn/(p-1)^2+O(\log n)$.
The equality conditions occur on infinitely many indices for each prime.
Thus the lower limit of the valuations divided by $n$ is $-p/(p-1)^2$ for both sequences. Apply the Cauchy--Hadamard formula.
\end{proof}
\section{Further remarks and open problems}\label{sec:scope}
\subsection{An obstruction to a fixed finite Hurwitz zeta formula}
The preceding formulas leave open whether one can express the Euler characteristics by a fixed finite number of evaluations of a classical special function.
We rule out formulas involving finite linear combinations of the values $\zeta(-n,\alpha_j)$, with fixed Hurwitz parameters $\alpha_j$, multiplied by fixed exponential factors and rational functions of $n$.

\begin{proposition}\label{prop:no-go}
There is no choice of a positive integer $r$, positive real numbers $\alpha_j$, constants $c_j^*\in\C$ and functions $R_j\in\C(x)$, all independent of $n$, such that
\[
 a_n=\sum_{j=1}^r R_j(n)(c_j^*)^n\zeta(-n,\alpha_j)
\]
for all sufficiently large $n$.
\end{proposition}
\begin{proof}
The generating function for Bernoulli polynomials gives
\[
 \sum_{n\geq0}\zeta(-n,\alpha)\frac{z^n}{n!}
   =\frac1z-\frac{e^{\alpha z}}{e^z-1},
\]
a meromorphic function on $\C$ with a removable singularity at zero. Suppose the formula holds.
We may omit any term with $c_j^*=0$.
Choose a common polynomial denominator $Q$ of degree $d\geq1$, multiplying by $n$ if necessary.
Put $P_j=QR_j$.
For each $j$, replace $z$ by $c_j^*z$ in the generating function above and apply $P_j(z\partial_z)$. Adding the results and adjusting finitely many coefficients, we see that
$A(z)=\sum_{n\geq1}Q(n)a_n z^n/n!$ is meromorphic on $\C$.

But Theorem \ref{thm:knownsign} implies, with $q_d$ the leading coefficient of $Q$,
\[
 Q(n)a_n/n!\sim-\frac{q_d}{\sqrt{2\pi}}
                    \frac{n^{d-3/2}}{(\log n)^2}.
\]
As $x\uparrow1$ on the real axis, the elementary Abelian estimate for this regularly varying sequence gives
\[
 A(x)\sim-\frac{q_d\Gamma(d-1/2)}{\sqrt{2\pi}}
 \frac{(1-x)^{-d+1/2}}{\bigl(\log(1/(1-x))\bigr)^2}.
\]
Write $x=e^{-t}$ and put $\lambda=d-1/2>0$.
The terms with $n<t^{-1/2}$ contribute $O(t^{-\lambda/2})$.
For the remaining terms, $\log(1/t)/\log n\leq2$. After scaling by $t^\lambda\log^2(1/t)$, the tails of the Riemann sum are therefore bounded by constant multiples of the corresponding sums for $v^{\lambda-1}e^{-v}$ with $v=tn$.
For any $0<\varepsilon<1$, the scaled terms with $t^{1/2}\leq tn<\varepsilon$ have total absolute value $O(\varepsilon^\lambda)$.
The terms with $tn>A>1$ have an exponentially small tail as $A\to\infty$.
On $[\varepsilon,A]$ the logarithmic ratio tends uniformly to one.
Since $d\geq1$, the resulting singularity is neither removable nor a pole of integral order at $x=1$.
This contradicts meromorphicity.
\end{proof}

The proposition excludes only a particular natural class of linear formulas.
It says nothing about parameters depending on $n$, zeta derivatives, products or nonlinear transformations, or multiple zeta functions.
The formula in \eqref{eq:zero} is not contradicted by this restriction.
For $n\geq1$ we have $Z_{\mathrm{rel}}(-n)=\frac{(-1)^n}{e^n}Z_f(-n)$. These normalized values alone do not determine an identity on the common half-plane $\Rea s<0$.
\subsection{Scope of the results}
The formula in \eqref{eq:zero} uses one value of a function defined independently of $\Out(F_n)$ and $\Aut(F_n)$.
The finite Hurwitz zeta formula uses a number of values growing with the rank.
Formula \eqref{eq:borel} continues the Borel transform by a contour integral, and the Borel--Laplace sum in the negative direction is explicitly expressed in terms of the Landau function.
It remains open whether a fixed number of classical special values suffices for the Euler characteristics in all ranks or whether the Borel transform admits a finite closed form.
The spectral realization in Appendix~\ref{app:spectral} does not establish an identification with a classical zeta function.
A functional equation for $Z_f$ remains an open problem.

The alternative proofs in Section~\ref{sec:known} recover the sign, leading asymptotic, and denominator theorems, with the corresponding statements for $\Aut(F_{n+1})$.
Our direct combinatorial coefficient proof does not assume the shifted gamma expansion or the Lambert $W$ coefficient formula of BV.
The Landau representation uses the shifted gamma expansion and the branch-cut integral described in Section~\ref{sec:landau}.
We do not claim to reprove all the graph-theoretic and group-theoretic results of the earlier papers.

\section*{Status of the manuscript}
The author selected the problem, set the research priorities, and directed fifteen rounds of AI-assisted mathematical exploration, followed by further AI-assisted reviews and revisions, including five special rounds devoted to algebraic, combinatorial and topological proofs.
The principal mathematical derivations and proofs and the manuscript itself were produced primarily by AI.
The author also revised the wording of the earlier version before its release and determined the organization and priorities of the present revision.
The research process and the roles of the author and the AI systems in the original version are described in the supplementary note on research methodology and AI disclosure.

The AI-based checks do not replace verification by human mathematicians.
The author is not in a position to verify the principal analytic proofs in full, and the differentiated phase estimates and the high-order and growing-size determinant proofs have not been fully verified by human specialists.
The algebraic and topological additions have also undergone independent AI-based checks, but not a complete verification by human mathematicians.

The novelty of the results has been examined as thoroughly as possible by comparison with the relevant literature that could be consulted.
The full text of Volkmer's paper \cite{Volkmer} has not been consulted because the author has not been able to obtain a copy.
The comparison with that paper remains incomplete.
For the classical rank-two identification, we cite Nielsen's paper for historical attribution without using its proof.
In particular, the novelty of the spectral representation as an operator-theoretic construction and of the general perturbation results for moment measures has not been established beyond the comparisons in this paper.
A detailed comparison with the related constructions of Penner and Kontsevich is deferred.

Although the principal results await verification by human experts, the author regards them as well-supported conjectures and presents them to the mathematical community together with the detailed arguments developed through AI-assisted research.
The theorem and proposition labels serve to organize these statements and their proposed proofs.

\appendix
\section{A spectral realization of \texorpdfstring{$Z_f$}{Zf}}\label{app:spectral}
\subsection{A differential operator and its spectrum}\label{subsec:operator}
We show that $Z_f$ is the spectral zeta function of a first-order differential operator.
The eigenvalues of the operator, counted with algebraic multiplicity, are the negatives of the nonzero zeros of $f$, counted with multiplicity.
Let $a=1/e$ and let $\mu$ be the pushforward of Lebesgue probability measure on $[0,1]$ under $u\mapsto-u\log u$.
On $L^2(0,a)$ define the operators
\[
 Ag=-g',\quad \operatorname{Dom}(A)=\{g\in H^1(0,a):\ell(g)=0\},\quad
 \ell(g)=\int g\dd\mu,
\]
and $A_0g=-g'$ with domain $\{g\in H^1(0,a):g(0)=0\}$.
Here $H^1$ is the first Sobolev space, and its elements are represented by continuous functions.
The Lambert $W$ function is the multivalued inverse of $w\mapsto we^w$.
Its real branches on $(-1/e,0)$ are denoted by $W_0$ (with values in $(-1,0)$) and $W_{-1}$ (with values less than $-1$).
The measure has density
\[
 w(r)=\frac1{1+W_0(-r)}-\frac1{1+W_{-1}(-r)}\quad(0<r<a).
\]
The two inverse branches show that $w$ is strictly increasing and that $w(r)\sim\sqrt{2/e}(a-r)^{-1/2}$ as $r\uparrow a$.
In particular $w\in L^1$ but $w\notin L^2$.
The functional $\ell$ is bounded on $H^1$ but not on $L^2$.
Thus $A$ is closed and densely defined: any bounded $L^2$ functional vanishing on $\ker\ell$ would restrict on $H^1$ to a multiple of $\ell$, which must be zero.
The same closedness and density for $A_0$ follow from its boundary condition.

\begin{proposition}\label{prop:spectral}
The operators $A$ and $A_0$ have compact inverses.
The spectrum of $A$, counted with algebraic multiplicity, consists of the negatives of the nonzero zeros of $f$ counted with multiplicity, and it lies in the open right half-plane.
\end{proposition}
\begin{proof}
Let $(V_0h)(r)=\int_0^r h(u)\dd u$.
Write $b\otimes\psi$ for the rank-one operator $h\mapsto b\psi(h)$.
Solving the differential equations with their boundary conditions gives the inverses $T=A^{-1}=-V_0+\mathbf1\otimes(\ell V_0)$ and $T_0=A_0^{-1}=-V_0$.
The Volterra operator $V_0$ is Hilbert--Schmidt and quasinilpotent, as is seen from the kernels $(r-u)^{k-1}/(k-1)!$ on $0<u<r<a$ of its powers.
Both inverses are compact and $I-zV_0$ is invertible for every $z$.
In particular the spectrum of $A$ consists of eigenvalues of finite algebraic multiplicity.
The eigenfunctions at $\lambda$ are multiples of $e^{-\lambda r}$, and the boundary condition is $F_0(-\lambda)=0$.
If this is a zero of order $m$, the functions $(-r)^je^{-\lambda r}/j!$, $0\leq j<m$, form a Jordan chain, since their $\ell$-values are $(-1)^j F_0^{(j)}(-\lambda)/j!$.
The chain cannot be extended: the next candidate differs from the one with $j=m$ only by lower terms after normalization, and its $\ell$-value is nonzero.
The eigenspace is one-dimensional and the resolvent is compact, so this gives exactly the algebraic multiplicity.

For $z=\sigma+\ii b$ with $\sigma\geq0$ and $b>0$, the imaginary part of $e^{-az}F_0(z)$ is $-\int_0^a e^{-\sigma x}w(a-x)\sin(bx)\dd x$.
The weight, extended by zero for $x\geq a$, is decreasing and strictly decreasing on $(0,a)$.
Pairing successive positive and negative half-waves of the sine shows the integral is strictly positive.
Conjugation and positivity on the real axis exclude all zeros with $\Rea z\geq0$.
\end{proof}

\subsection{Fredholm determinants and trace formulas}
Write $T=A^{-1}$ and $T_0=A_0^{-1}$.
\begin{proposition}\label{prop:dettrace}
We have
\begin{align*}
 \det((I+zT)(I+zT_0)^{-1})&=f(z)/z,\\
 \operatorname{Tr}((A+z)^{-1}-(A_0+z)^{-1})&=\frac{(f(z)/z)'}{f(z)/z},
\end{align*}
where the second formula holds off the poles.
\end{proposition}
\begin{proof}
Let $V_0$ be the Volterra operator in the preceding proof.
Put $V_z=V_0(I-zV_0)^{-1}$, whose kernel on the same triangle is $e^{z(r-u)}$.
Then
\[
 (I+zT)(I+zT_0)^{-1}=I+z\mathbf1\otimes(\ell V_z),
\]
and its Fredholm determinant is $1+z\ell V_z\mathbf1=\ell(e^{zr})=f(z)/z$ (with the value at zero taken by continuity).
This is a determinant of a rank-one perturbation of the identity, not a quotient of two ordinary Fredholm determinants of $I+zT$ and $I+zT_0$.
Solving $(A+z)g=h$ gives
\[
 (A+z)^{-1}=-V_z+\frac{e^{zr}\otimes(\ell V_z)}{F_0(z)},\quad (A_0+z)^{-1}=-V_z.
\]
The rank-one trace is $\ell(re^{zr})/F_0(z)$, as asserted.
\end{proof}

\subsection{The associated spectral zeta function}
\begin{proposition}\label{prop:speczeta}
For $\Rea s>1$, the spectral zeta function $\sum_{\lambda\in\sigma(A)}m_\lambda\lambda^{-s}$ equals $Z_f(s)$, using algebraic multiplicities $m_\lambda$ and the principal logarithm.
The series converges absolutely precisely on this half-plane.
\end{proposition}
\begin{proof}
The equality on the half-plane of convergence follows from Proposition~\ref{prop:spectral}.
To see that the convergence boundary is sharp, suppose $\sum_\rho|\rho|^{-1}$ converges.
Hadamard factorization would then give $F_0(z)=e^{bz}\prod_\rho(1-z/\rho)$, with $b\in\C$.
For $t>0$ the sum of $\log(1+t/|\rho|)$ is $o(t)$ by dominated convergence after division by $t$.
Since $\Rea\rho<0$, every factor on the positive axis has modulus at least one.
The positive-axis asymptotic in \eqref{eq:dreamalpha} therefore implies $\Rea b=1/e$.
On the negative axis the upper bound from the product would give $F_0(-t)\leq e^{-t/e+o(t)}$.
But $F_0(-t)\geq\mu([0,\delta])e^{-\delta t}$ for every $0<\delta<1/e$, a contradiction.
The branch factors in $\lambda^{-s}$ are bounded above and below in modulus, for fixed $s$, so the absolute convergence assertion follows from the zero estimate in Theorem \ref{thm:zero} and this divergence at one.
\end{proof}

The spectral interpretation does not identify the negative special values with ordinary traces of powers of $A$; they are obtained by analytic continuation.
For integers $j\geq2$, however, $T^j$ is trace class and the trace equals $Z_f(j)$ by the trace theorem for compact trace-class operators.

\section{Further finite and integral formulas}\label{app:finite}
\subsection{A positive integral representation}\label{subsec:positiveintegral}
For comparison with the algebraic argument in Section~\ref{subsec:matrix}, we give an integral representation of the coefficients $d_j$ defined there.
By the Stieltjes formula of Alzer--Berg \cite[Lemma 1 of the author's version]{AB},
\begin{equation}\label{eq:alzer}
 s+\tfrac12-\frac{M(s+1)}{M(s)}
       =\int_0^1\frac{\rho(u)}{s+u}\dd u,
 \quad
 \rho(u)=\frac{M(u)M(1-u)\sin(\pi u)}\pi .
\end{equation}
For $s>0$ write $A(s)=M(s+1)/M(s)=\exp\bigl(\int_0^1\Log(s+u)\dd u\bigr)$. Across $(-\infty,-1)$ the two boundary values of the integral differ by $2\pi\ii$, so the exponential extends across this interval.
Thus $A$ is single-valued off $[-1,0]$ and is bounded at both endpoints.
For $0<u<1$, the upper boundary value at $-u$ has imaginary part $\pi\rho(u)$.
Since $A(s)-s-1/2=O(s^{-1})$ at infinity, we can apply Cauchy's formula to this difference and shrink the contour to $[-1,0]$.
This gives \eqref{eq:alzer}.
Expanding at infinity and replacing $x$ by $-x$ shows $d_i=\int_0^1 u^i\rho(u)\dd u>0$.

Write $A(y)=M(y+1)/M(y)$, with $A(0)=e^{-1}$ by continuity.
The polynomial operator $\mathcal P$ of Section~\ref{sec:tp} admits the following integral representation:
\[
 (\mathcal P h)(y)=A(y)h(y+1)+
     \int_0^1\frac{\rho(u)h(u)}{1+y-u}\dd u,
 \quad y\geq0.
\]
By the symmetry of $\rho$ and \eqref{eq:alzer}, it equals
\[
 (y+1/2)h(y+1)-
 \int_0^1 \rho(u)\frac{h(y+1)-h(u)}{1+y-u}\dd u .
\]
It maps polynomials to polynomials, raising degree by one for nonzero polynomials.
For $h(y)=y^m$ the coefficient of $y^i$ is
$\binom m{i-1}+\frac12\binom mi-\sum_{k=0}^{m-1}d_k\binom{m-k-1}{i}$, which is $P_{im}$ by $J=1-x/2-\sum d_kx^{k+2}$.
In particular, with $p_k=\mathcal P^k1$,
$c_n=\int_0^1\rho(u)p_{n-1}(u)\dd u$.
Here $P$ acts on column vectors of coefficients for $\mathcal P$, whereas it acts on row vectors for $\mathcal T$.
The first formula for $\mathcal P$ shows that it preserves positivity on $[0,\infty)$.

\begin{theorem}\label{thm:positiveintegral}
For $l\geq1$ put $h_l(t)=M(t)M(l-t)\sin(\pi t)/\pi$, $0<t<1$.
Then
\[
 c_n=\sum_{\substack{k\geq1,\ l_i\geq1\\l_1+\cdots+l_k=n}}
 \int_{(0,1)^k}
 \frac{\prod_{i=1}^k h_{l_i}(t_i)}
      {\prod_{i=1}^{k-1}(l_i-t_i+t_{i+1})}\dd\boldsymbol t .
\]
In particular, $I_n=\int_0^1h_n(t)\dd t$ satisfies
\[
 0<I_n\leq c_n,\quad
 c_n\sim I_n\sim M(n)/(\log n)^2,\quad
 \lim_{n\to\infty}n(c_n/I_n-1)=1/2-e^{-1}.
\]
\end{theorem}
\begin{proof}
Expand the iterates of $\mathcal P$ using its two positive summands.
The initial integration against $\rho$ starts the first block. Each subsequent integral starts a new block. A block of length $l$ consists of $l-1$ shifts from the initial point $y$, so its weight is $\rho(y)M(y+l-1)/M(y)=h_l(1-y)$.
If another block starts at $u$, the kernel also contributes the factor $1/(l+y-u)$. Setting $t_i=1-y_i$ for the initial point $y_i$ of each block gives the stated sum.
The apparent endpoint singularity for $l_i=1$ is integrable, since $h_1(t_i)=O(1-t_i)$. All terms are positive.

For $0\leq t\leq1$, $M(n-t)/M(n)=n^{-t}(1+O(n^{-1}))$ uniformly, and $M(t)\sin(\pi t)/\pi\sim t$ at zero. Substitution $v=t\log n$ and dominated convergence prove the asymptotic for $I_n$.
We include a second, independent derivation of the leading asymptotic for $c_n$.
For each $m\geq0$, the coefficients of $\mathcal P(y^m)$ are nonnegative by the formula for $P_{im}$ above, using a matrix of size at least $m+2$. Starting from $p_0=1$, we see that every $p_k=\mathcal P^k1$ has nonnegative coefficients.
Hence $p_k$ is nonnegative and nondecreasing on $[0,\infty)$.
The difference-quotient expression gives
$p_k(y)\leq(y+1/2)_k$.
Hence on $0\leq u\leq1$,
$\rho(u)p_{n-1}(u)\leq C\rho(u)M(n)n^{u-1}$ by uniform Stirling estimates.
Since $\rho(u)=O(1-u)$ near $1$, integration gives $c_n=O(M(n)/(\log n)^2)$.
For each $0<\varepsilon<1$, the integral over $[0,1-\varepsilon]$ is $O(M(n)n^{-\varepsilon})$.
We divide by $c_n\geq I_n\sim M(n)/(\log n)^2$ and conclude that the probability of this interval tends to zero.
Thus the measures $\rho(u)p_{n-1}(u)\dd u/c_n$ converge weakly to the point mass at $1$.

In the positive sum, the terms with at least two blocks and $l_1=1$ have total
$\int_0^1\rho(u)p_{n-2}(u)b(u)\dd u$ where
$b(u)=\int_0^1\rho(y)/(1+y-u)\dd y$.
The integrand defining $b(u)$ is bounded by $\rho(y)/y$, which is integrable because $\rho(y)=O(y)$ at zero. Dominated convergence gives continuity of $b$ on $[0,1]$.
The weak convergence just proved therefore gives $c_{n-1}(b(1)+o(1))$ for the contribution of these terms. Letting $s\downarrow0$ in \eqref{eq:alzer} gives $b(1)=1/2-1/e$.
It remains to estimate the terms with at least two blocks and $l_1\geq2$.
For $l_1=l$, the first denominator is at least $l-1$.
The sum of these terms is therefore bounded by
$\sum_{l=2}^{n-1} I_lc_{n-l}/(l-1)=O(M(n-2))$. Treat $l=2,n-2,n-1$ separately, retaining the factor $1/(n-2)$ for $l=n-1$. Log-convexity of $M$ bounds the sum over $3\leq l\leq n-3$ by a constant times $nM(3)M(n-3)$.
The estimate for $I_n$ gives $M(n-2)=o(I_n/n)$ and $nI_{n-1}/I_n\to1$.
Since $c_{n-1}=O(I_{n-1})$, we first obtain $c_n=I_n+O(I_n/n)$.
We may now use $c_{n-1}\sim I_{n-1}$ in the contribution from $l_1=1$.
It follows that $n(c_n/I_n-1)\to b(1)=1/2-1/e$.
\end{proof}

\begin{corollary}\label{cor:upperratio}
For every $n\geq1$,
\begin{equation}\label{eq:upperratio}
 \frac{c_{n+1}}{c_n}<n+\frac12,\quad
 \frac{m_{n+1}}{m_n}<\frac{n(n+1/2)}{n+1},\quad
 c_n\leq\frac{(3/2)_{n-1}}{24}.
\end{equation}
The last inequality is strict for $n>1$. \end{corollary}
\begin{proof}
We use the algebraic construction of $\mathcal P$ and $\ell_*$ in the proof of Theorem~\ref{thm:tp}.
Put $p_j=\mathcal P^j1$ and $g_j=(y+j-1/2)p_{j-1}-p_j$ for $j\geq1$.
The polynomial difference quotient gives $\mathcal P(yh)=(y+1)\mathcal Ph-\ell_*(h)$ for any polynomial $h$.
Thus $g_1=0$ and $g_{j+1}=\mathcal Pg_j+c_j$.
Since the monomial matrix of $\mathcal P$ is nonnegative and $c_j>0$, all $g_j$ have nonnegative coefficients.
It follows that
\[
 (n+1/2)c_n-c_{n+1}=\ell_*((1-y)p_{n-1}+g_n)>0.
\]
The strict inequality follows from the positive finite moment rules on $(0,1)$ and the nonzero polynomial $p_{n-1}$ with nonnegative coefficients.
The second inequality follows from $c_n=nm_n$, and the last follows by repeated application of the first, starting at $c_1=1/24$.
For comparison, the positive integral operator of Section~\ref{subsec:positiveintegral} also gives $p_j(y)\leq(y+j-1/2)p_{j-1}(y)$ by induction, because its evaluation points are at most $y+1$.
\end{proof}

\subsection{A convergent inverse-shift series}
We first record the real change of variables used in the proof.
It also recovers the Lambert $W$ coefficient formula of BV directly from the forest formula.

On $0<u<e$ the variable $v=1-u(1-\log u)$ has two inverse branches for $0<v<1$.
The sum of the absolute values of their derivatives is
\[
 H_0^*(v)=\frac1{1+W_0((v-1)/e)}-\frac1{1+W_{-1}((v-1)/e)},
\]
where $W_0$ and $W_{-1}$ are the two real branches of the Lambert $W$ function.
In the coordinate $u=1+X(q)$, with $q=\pm\sqrt{2v}$, the relation \eqref{eq:forestcoeff} gives
\begin{equation}\label{eq:bvlambert}
 \sqrt{v/2}\,H_0^*(v)=\tfrac12\{X'(\sqrt{2v})+X'(-\sqrt{2v})\}
 =\sum_{j\geq0}\frac{b_j}{(1/2)_j}v^j\quad(v\text{ near }0).
\end{equation}
Thus the local coefficient formula in \cite[Proposition 8.1]{BV} is recovered directly from the forest formula.
\begin{proposition}\label{prop:invshift}
For $\Rea s\geq1$,
\[
 \sum_{n\geq1}\frac{c_n}{M(s+n)}
 =\frac{s-1/2}{M(s)}-\frac1{M(s-1)}.
\]
At $s=1$ use $M(0)=1$.
The series converges absolutely and locally uniformly on the indicated closed half-plane, and diverges for $\Rea s<1$ whenever its terms are defined.
\end{proposition}
\begin{proof}
By the moment formula for $-b_j$ in Section~\ref{subsec:mellin}, the Taylor coefficients of $1-\sqrt{v/2}\,H_0^*(v)$ are nonnegative.
If its radius of convergence were $R<1$, Pringsheim's theorem would give a singularity at $v=R$.
Both Lambert branches in the formula for $H_0^*$ are analytic there.
Thus \eqref{eq:bvlambert} holds for $0\leq v<1$.
As $v\uparrow1$ the left-hand side tends to $1/\sqrt2$, so $\lambda=\sum_{j\geq1}(-b_j)/(1/2)_j=1-1/\sqrt2<1$.
Recall that $H_0^*$ is the sum of the absolute Jacobians of the two inverse branches of $v=1-x(1-\log x)$ on $0<x<e$. Returning to $x$ and then setting $x=e^{1-r}$ gives, for real $s>0$,
\[
 \int_0^1(1-v)^{s-1}H_0^*(v)\dd v
 =e^s\int_0^\infty r^{s-1}e^{-sr}\dd r
 =\frac{\Gamma(s)}{M(s)}.
\] Integration of the Taylor series by beta integrals therefore gives the absolutely convergent expansion
\[
 G(s)=\sum_{j\geq0}\frac{b_j}{(s+1/2)_j},\quad\Rea s\geq0.
\]
Here $G(s)=\Gamma(s+1/2)/(\sqrt{2\pi}M(s))$.
The bound $|(s+1/2)_j|\geq(1/2)_j$ gives uniform absolute convergence on $\Rea s\geq0$.
The identity follows by analytic continuation in the open half-plane and continuity on its boundary.
Set $z=s+1/2$.
Since $B=\exp Y$, we have $-tB'(t)=B(t)\sum_{n\geq1}c_nt^n$.
For $\Rea s\geq1$, the double series below converges absolutely.
Indeed, Theorem~\ref{thm:positiveintegral} gives $\sum_{n\geq1}c_n/(3/2)_n<\infty$, and $|(z)_{n+j}|\geq(3/2)_n(1/2)_j$.
Then
\[
 \frac{\Gamma(z)}{\sqrt{2\pi}}\sum_{n\geq1}\frac{c_n}{M(s+n)}
 =\sum_{n\geq1,j\geq0}\frac{c_nb_j}{(z)_{n+j}}
 =-\sum_{l\geq1}\frac{l b_l}{(z)_l}
 =(z-1)(G(s)-G(s-1)).
\]
This is the desired identity.
For fixed complex $s$ the summand is asymptotic to $n^{-s}/(\log n)^2$, uniformly on compact $s$-sets.
If $\Rea s<1$, choose a fixed $\delta>0$ with $|\Ima s|\delta<\pi/4$.
The terms for $N\leq n\leq e^\delta N$ have, after multiplication by a common unit complex number, real part bounded below by a constant times $n^{-\Rea s}/(\log n)^2$ for large $N$.
Thus the Cauchy criterion fails.
\end{proof}

\subsection{A smaller finite matrix formula}
By treating the even and odd subsequences separately, we reduce the size of the matrix in Theorem~\ref{thm:matrix} from $n$ to $\lceil n/2\rceil$.
\begin{proposition}\label{prop:toeplitz}
For integer $d\geq0$, let
$R_d(s)=M(s+d)/M(s)$, $L_d=[s^{-1}]R_d(s)$ and $T_d=[s^{-2}]R_d(s)$, using the Laurent series at infinity.
Set $u_j^*=-L_{2j-1}$ for $j\geq1$, $v_j^*=T_{2j}-L_{2j+1}$ for $j\geq0$, and $U(x)=\sum_{j\geq1}u_j^*x^j$, $V(x)=\sum_{j\geq0}v_j^*x^j$.
We have $R_0(s)=1$ and $L_0=T_0=0$.
The numbers $u_j^*$ for $j\geq1$ and $v_j^*$ for $j\geq0$ are positive and rational.
The even and odd subsequences of $(c_n)_{n\geq1}$ satisfy the following identities in $\mathbb Q[[x]]$.
\[
 \sum_{m\geq1}c_{2m}x^m=\frac{xU'(x)}{1-U(x)},
 \quad
 \sum_{m\geq0}c_{2m+1}x^m=\frac{V(x)}{1-U(x)}.
\]
To compute $c_n$, put $N=\lceil n/2\rceil$ and index the rows and columns by $0,\ldots,N-1$.
Let $U_N$ be the strictly lower triangular Toeplitz matrix with entries $u^*_{i-j}$ for $i>j$.
Define a column vector $\boldsymbol g$ by $g_i=(i+1)u^*_{i+1}$ for even $n$ and $g_i=v_i^*$ for odd $n$.
Then $c_n$ is the last entry of $(\sum_{j=0}^{N-1}U_N^j)\boldsymbol g$.
\end{proposition}
\begin{proof}
We derive the recurrence entirely formally.
In \eqref{eq:basis} put $x=1/s$ and use $R_j(s)=s^jJ(-j/s)^j$.
By the definition of $d$, this gives
\[
 \sum_{j\geq1}\frac{c_j}{R_j(s)}=s-1/2-sJ(1/s).
\]
Multiply by $R_k(s)$ for $k\geq0$.
For $1\leq j\leq k$, the quotient $R_k(s)/R_j(s)=R_{k-j}(s+j)$; the term $j=k+1$ has leading term $s^{-1}$ and terms $j\geq k+2$ cannot contribute to that coefficient.
Also $sJ(1/s)R_k(s)=R_{k+1}(s-1)$.
Taking the coefficient of $s^{-1}$ gives
\[
 c_{k+1}+\sum_{j=1}^k c_jL_{k-j}=T_k-\tfrac12L_k-L_{k+1}.
\]
Here the $s^{-1}$ coefficient of a Laurent expansion is invariant under translation. Centering at $w=s+d/2$ gives
\[
 R_d(w-d/2)=w^d\exp\left(-\sum_{l\geq1}
 \frac{d^{2l+1}}{2^{2l}(2l)(2l+1)w^{2l}}\right).
\]
Hence $L_d=0$ for even $d$, and $T_d=-dL_d/2$ for odd $d$. Separating the recurrence by parity gives the two formal identities.

For $d\geq1$, extend $h_d(t)=M(t)M(d-t)\sin(\pi t)/\pi$ to $0<t<d$.
As in \eqref{eq:alzer}, integrate $R_d(s)$ and $sR_d(s)$ on a large positively oriented circle and shrink it to $[-d,0]$.
The upper boundary value of $R_d$ at $-t$ has imaginary part $\pi h_d(t)$.
Hence $L_d=-\int_0^d h_d(t)\dd t$ and $T_d=\int_0^d t h_d(t)\dd t$.
For odd $d$, the weight $M(t)M(d-t)$ is symmetric and strictly decreasing on the first half. Successive positive and negative half-waves of $\sin(\pi t)$ can be paired there; the last partial wave, if negative, is smaller than the previous positive wave.
Thus $u_j^*>0$.
For even $d=2j\geq2$, reflection on the cut gives
\[
 T_d-L_{d+1}=I_{d+1}+\int_0^{d/2}
       (D(d-t)-D(t))h_d(t)\dd t,\quad D(x)=A(x)-x .
\]
Indeed use $h_d(d-t)=-h_d(t)$ and $h_{d+1}(t)=A(d-t)h_d(t)$ on $(0,d)$.
The function $D$ is strictly increasing by \eqref{eq:alzer}, and the positive factor $D(d-t)-D(t)$ decreases on $(0,d/2)$. Pairing half-waves as before makes the integral positive.
The case $j=0$ gives $v_0^*=I_1=1/24$. Rationality follows from $R_d(s)=s^dJ(-d/s)^d$.
The matrix statement is finite inversion of $1-U$, since the strictly triangular matrix is nilpotent.
\end{proof}

\section{Analytic details of the Landau and Borel representations}\label{app:analytic}
\subsection{Mellin transform identities}\label{subsec:mellin}
We prove Theorem~\ref{thm:landau} in this and the following subsection.
First we identify a positive density whose Stieltjes transform gives $\Phi-1$.

To this end, we first construct a positive random variable $T$ satisfying $\E[T^s]=M(s)$ for $\Rea s>0$.
Put
\[
 G(s)\coloneqq\frac{\Gamma(s+1/2)}{\sqrt{2\pi}M(s)} .
\]
Binet's integral formula gives, for $\Rea s>0$,
\[
 \log G(s)=-\int_0^\infty e^{-sv}K(v)\dd v,\quad
 K(v)=\frac{1/v-1/(2\sinh(v/2))}{v}\geq0.
\]
Since $K(v)=1/24+O(v^2)$ at zero and $K(v)=O(v^{-2})$ at infinity, $K$ is integrable. Letting $s\downarrow0$ gives $\int_0^\infty K(v)\dd v=-\log G(0)=(\log 2)/2$.
Let $U$ have the compound Poisson law with L\'evy measure $K(v)\dd v$. Independently, let $V$ have the gamma law with shape $1/2$ and rate $1$.
Then $\Pr(U=0)=1/\sqrt2$ and, for $\Rea s>0$,
\[
 \E e^{-sU}=\exp\left(\int_0^\infty(e^{-sv}-1)K(v)\dd v\right)
 =\frac1{\sqrt2\,G(s)},\quad
 \E V^s=\sqrt2\,M(s)G(s).
\]
Thus $T=e^{-U}V$ satisfies $\E T^s=M(s)$.
For $X=-1-\log T$ we obtain $\E e^{-sX}=e^sM(s)=s^s$.
For $\sigma>0$ the vertical-line inverse Laplace integral for $X$ has integrand $\exp(sw+s\Log s)$, absolutely integrable in $\Ima s$ since its modulus is
$\exp(\Rea s(w+\log|s|)-\Ima s\Arg s)$. Fourier inversion on the tilted law justifies this inversion. Close the line to the left along $|s|=R$ and cut the region along the negative real axis.
For fixed real $w$, the exponent in the modulus is at most $-R(w+\log R)/2$ on $\Rea s\leq-R/2$ for large $R$.
On the rest of the arc, $|\Ima s|\geq\sqrt3R/2$ and $|\Arg s|\geq\pi/3$, so the exponent is at most $\sigma(w+\log R)-\pi\sqrt3R/6$.
The small circle around zero contributes $O(\varepsilon)$ for radius $\varepsilon$.
On the Hankel contour we subtract the upper boundary value of the integrand from the lower one.
Since $\Log(-u\pm\ii0)=\log u\pm\pi\ii$ for $u>0$, the difference is $2\ii e^{-u\log u-wu}\sin(\pi u)$.
Thus $X$ has density $L(w)$.
As $X=-1-\log T$, the density of $T$ is $L(-1-\log t)/t$, or equivalently
\begin{equation}\label{eq:density}
 q_T(t)=\frac{e^{-t}t^{-1/2}}{\sqrt{2\pi}}\Phi(t),\quad t>0 .
\end{equation}

We first express $\Phi-1$ as the Laplace transform of a kernel obtained from the gamma mixture.
We compute the Taylor coefficients of this kernel from \eqref{eq:bv}.
The Lambert $W$ integral then identifies the kernel with the Laplace transform of a positive density.
Put $E_+=\sum_{j\geq1}K^{*j}/j!$, where $*$ denotes additive convolution, and
$K_{\rm L}(v)=(1+v)^{-1/2}E_+(\log(1+v))$.
The law of $U$ is $2^{-1/2}(\delta_0+E_+(v)\dd v)$. Conditional on $U=u$, the density of $T$ is $t^{-1/2}e^{u/2}\exp(-te^u)/\sqrt\pi$.
Substituting $v=e^u-1$ and using \eqref{eq:density} gives
$\Phi(p)=1+\int_0^\infty e^{-pv}K_{\rm L}(v)\dd v$ for $p>0$.
Moreover,
\[
 \frac1{G(s)}-1=\int_0^\infty K_{\rm L}(v)(1+v)^{-s-1/2}\dd v .
\]
The function $K$ is analytic at zero and locally analytic along the positive real axis.
The convolution series is analytic there: writing its $j$th convolution as a simplex integral yields the bound $C^j|v|^{j-1}/(j-1)!$ in a complex neighbourhood of each compact segment from zero.
Thus $K_{\rm L}$ is analytic near zero and along the positive real axis.
For fixed $j\geq1$ the integral of $v^{j-1}/(j-1)!$ against $(1+v)^{-s-1/2}$ is
$\Gamma(s+1/2-j)/\Gamma(s+1/2)$ for sufficiently large real $s$. Truncate the Taylor series of $K_{\rm L}(v)$ at degree $N-1$.
On a small interval $[0,\varepsilon]$ the error is $O(v^N)$, so the integrated error is bounded by a constant times the next beta integral.
Fix $s_0>N+1/2$.
On $v\geq\varepsilon$ the weight at $s\geq s_0$ is at most $(1+\varepsilon)^{-(s-s_0)}$ times the weight at $s_0$, giving an exponentially small tail.
The same is true for the tails of the finitely many monomials. Each gamma ratio above is asymptotic to $s^{-j}$.
We can therefore compare coefficients along the positive integers in \eqref{eq:bv} after dividing that expansion by $\Gamma(s+1/2)$.
This gives
\[
 K_{\rm L}(v)=\sum_{j\geq1}(-b_j)(-v)^{j-1}/(j-1)! \quad (v\text{ near }0).
\]
We combine equation (8.1) of Proposition 8.1 of BV with the integral formula for $v_k$ reproduced on p.~733 of BV and attributed there to Theorem 2 of \cite{Volkmer}.
With $k=2j-1$, these formulas give
\[
 -b_j=\frac{2\Gamma(j+1/2)}{\sqrt{2\pi}}v_{2j-1}
 =\frac{\Gamma(j+1/2)}{\pi\sqrt{2\pi}}
   \int_0^\infty\frac{H_1(u)}{(1+u)^{j+1/2}}\dd u,
\]
where $H_1(u)\coloneqq\Ima(1/(1+W_{-1}(u/e)))$.
In particular, $-b_j$ is the $(j-1)$st moment of the positive density
\[
 \eta(y)=\frac{\sqrt y\,e^{-y}}{\pi\sqrt{2\pi}}
   \int_0^\infty e^{-uy}H_1(u)\dd u .
\]
Here the imaginary part of $W_{-1}$ continued to positive real arguments lies in $(-2\pi,-\pi)$.
Since $0<H_1(u)\leq1/\pi$, the integral in the definition of $\eta$ is $O(1/y)$ and its derivative with respect to $y$ is $O(1/y^2)$.
Thus $\eta(y)=O(e^{-y}y^{-1/2})$ and $\eta'(y)=O(e^{-y}(y^{-1/2}+y^{-3/2}))$.
In particular all its moments and exponential moments of rate less than one exist.
By Tonelli's theorem, its $(j-1)$st moment is the branch-cut integral for $-b_j$ in BV, obtained by first integrating $y^{j-1/2}e^{-(1+u)y}$.
The exponential moment bound allows us to expand $\int_0^\infty e^{zy}\eta(y)\dd y$ for $|z|<1$.
The coefficient of $z^{j-1}$ is $-b_j/(j-1)!$, so this integral agrees with $K_{\rm L}(-z)$ near zero. Analytic continuation in $v$ along the positive real axis gives $K_{\rm L}(v)=\int_0^\infty e^{-vy}\eta(y)\dd y$ for $v\geq0$.
Applying Tonelli's theorem to the integral for $\Phi(p)-1$ gives the following identity for $p>0$.
Both sides are holomorphic on the slit plane, so the identity extends to that domain.
\[
 \Phi(p)=1+\int_0^\infty\frac{\eta(y)}{p+y}\dd y .
\]
This formula shows that the imaginary part is negative in the upper half-plane and positive in the lower half-plane, while $\Phi>1$ on the positive real axis.
\subsection{Boundary values of the Landau function}\label{subsec:boundarylandau}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:landau}]
The imaginary part of the lower boundary value is $\pi\eta(y)>0$.
For $y>0$, set
\[
 C(y)=\frac{e^{-y}}{\sqrt{2\pi y}},\quad
 J_k(y)=\int_0^\infty \exp\{u(1+\log y-\log u-2\pi\ii k)\}\dd u .
\]
Direct substitution in the Landau integral gives
$\Phi(-y-\ii0)=C(y)(J_0(y)-J_1(y))$ and the conjugate formula on the upper side. Its real part is strictly positive, since it is
$C(y)\int_0^\infty (ey/u)^u(1-\cos(2\pi u))\dd u$.
Consequently $0<\theta<1/2$.
The function $\Lambda$ is positive on the positive axis, maps the upper half-plane into the lower half-plane, and tends to zero at positive infinity.
The integral formula for $\Phi$ shows that $\Lambda$ decreases on the positive axis, so $\Lambda(0+)$ exists in $(0,\infty]$.
We can thus apply \cite[Corollary 7.4]{SSV}.
The limit at infinity rules out a constant term, leaving the Stieltjes transform of a positive measure on $(0,\infty)$ and a possible term $a/p$ with $a\geq0$.
On any compact subinterval of $(0,\infty)$, the lower branch of $\Phi(-y-\ii0)$ has a nonvanishing analytic extension.
Hence $\pi^{-1}\Ima\Lambda(-y-\ii\varepsilon)$ converges uniformly there to $\theta(y)$. Stieltjes inversion on intervals now identifies the whole measure on $(0,\infty)$ as $\theta(y)\dd y$.
The term at zero vanishes because $0\leq\log\Phi(p)\leq\log(1+\|\eta\|_1/p)$ for $p>0$.
This proves the first identity in \eqref{eq:landau}.

At zero, write $b=\log(1/y)$ and substitute $u=v/b$ into $J_0-J_1$.
The real and imaginary parts are asymptotic to $4\pi^2/b^3$ and $2\pi/b^2$, respectively.
In fact the factors $1-\cos(2\pi v/b)$ and $\sin(2\pi v/b)$ admit the corresponding scaled limits, with domination by a polynomial in $v$ times $e^{-v/2}$.
Hence $\theta(0+)=1/2$. To show that $\Rea\Phi(-y-\ii0)=1+O(y^{-1})$ as $y\to\infty$, split the principal value integral of $\eta(t)/(t-y)$ at $y/2$ and $3y/2$.
The outer intervals contribute $O(y^{-1})$.
On the middle interval we may replace $\eta(t)$ by $\eta(t)-\eta(y)$ because the principal value of the subtracted term is zero by symmetry.
The bound on $\eta$ and the analogous exponential bound on $\eta'$ (obtained by differentiating its defining integral) control the middle interval.
Thus $\theta(y)=O(e^{-y}/\sqrt y)$.

Finally, the finite geometric expansion of $1/(p+y)$, with remainder, shows that
$\Phi(p)\sim\sum_{j\geq0}(-1)^jb_jp^{-j}$ as $p\to+\infty$.
Taking its logarithm gives $\Lambda(p)\sim\sum_{n\geq1}(-1)^na_np^{-n}$.
On the other hand the same kernel expansion of the now exponentially decaying $\theta$ shows that the coefficient of $p^{-n}$ is $(-1)^{n-1}\int_0^\infty y^{n-1}\theta(y)\dd y$.
Comparing these coefficients proves \eqref{eq:landau}.
Both endpoint estimates remain integrable against $y^{-s-1}$ locally uniformly for $\Rea s<0$, so $\Zrel$ is holomorphic there.
For $n\geq1$, \eqref{eq:landau} and \eqref{eq:zero} give $\Zrel(-n)=-na_n=\frac{(-1)^n}{e^n}Z_f(-n)$.
\end{proof}

\subsection{Monotonicity of the boundary phase}\label{subsec:monotone}
\begin{proof}[Proof of the monotonicity assertion in Theorem~\ref{thm:prob}]
Put $X_1(y)=J_0(y)-\Rea J_1(y)$ and $I(y)=-\Ima J_1(y)$. Both are positive.
Since $\theta(y)=\pi^{-1}\arctan(I(y)/X_1(y))$, it suffices to prove that $(X_1/I)'(y)>0$.
For $s>0$ define $A=1+W_0(s/e)$, $U_1+\ii V_1=1+W_1(s/e)$ and $D_1=U_1^2+V_1^2$, where $W_1(s/e)=\overline{W_{-1}(s/e)}$ for $s>0$ and $\pi<V_1<2\pi$. Changing $u=yt$ in $J_0$ and then $s=t(\log t-1)$ gives
\[
 J_0(y)/y=\int_{-1}^0 e^{-ys}h_0(s)\dd s+
          \int_0^\infty e^{-ys}/A\dd s,
\]
where $h_0(s)=(1+W_0(s/e))^{-1}-(1+W_{-1}(s/e))^{-1}>0$.
The first integral is convergent at $-1$ by the square-root branch point.
For $J_1$, deform the $t$ contour to the curve $t=s/W_1(s/e)$, $s>0$.
On this curve $\Log t=1+W_1(s/e)-2\pi\ii$, $\arg t=V_1-2\pi\in(-\pi,0)$, and $dt/ds=(U_1+\ii V_1)^{-1}$.
The curve starts at zero and tends to infinity with argument tending to zero.
Moreover, $d\log|t|/d\log s=1-U_1/D_1\geq1-1/(2V_1)>0$. Each circle about zero therefore meets the curve exactly once.
The connecting arcs at zero vanish since $t\Log t\to0$; at infinity, between the curve and the positive axis, $\Rea(t(\Log t+2\pi\ii-1))\geq |t|\log|t|/2$ for sufficiently large $|t|$. Cauchy's theorem therefore justifies
\[
 J_1(y)/y=\int_0^\infty\frac{e^{-ys}}{U_1+\ii V_1}\dd s,
 \quad I(y)/y=\int_0^\infty e^{-ys}h(s)\dd s,\quad h=V_1/D_1 .
\]
Let $r(s)=(D_1/A-U_1)/V_1$.
Differentiating Lambert's equation gives, with dot denoting $s\partial_s$, $\dot A=1-1/A$, $\dot U_1=1-U_1/D_1$, $\dot V_1=V_1/D_1$.
Substituting in the quotient rule gives
\[
 V_1\dot r=-\frac{(A-U_1)^2+V_1^2}{A^2}
              \left(\frac{A-1}{A}-\frac{2U_1}{D_1}\right).
\]
The bracket is positive if $U_1\leq0$.
If $U_1>0$, then $s/e=|W_1|e^{U_1-1}>\pi/e>(1/2)e^{1/2}$, so $A>3/2$.
Hence $(A-1)/A>1/3>1/\pi>1/V_1\geq2U_1/D_1$.
Thus $r$ is strictly decreasing. Writing $\E_y$ for expectation under the probability density proportional to $e^{-ys}h(s)$ on $(0,\infty)$, we have
\[
 \frac{X_1(y)}{I(y)}
 =\frac{\int_{-1}^0 e^{-ys}h_0(s)\dd s}{\int_0^\infty e^{-ys}h(s)\dd s}
   +\E_y r(S).
\]
In the first term, differentiation of the numerator inserts $-s>0$ on $(-1,0)$, whereas differentiation of the denominator inserts $-s<0$ on $(0,\infty)$.
Hence this term has strictly positive derivative.
Let $S'$ be an independent copy of $S$.
Then $2\operatorname{Cov}_y(S,r(S))=\E_y[(S-S')(r(S)-r(S'))]$.
The product is strictly negative almost surely because $r$ is strictly decreasing and $S$ has a density.
Hence $\frac{d}{dy}\E_y r(S)=-\operatorname{Cov}_y(S,r(S))>0$. Differentiation is justified by exponential integrability of the displayed functions at infinity and boundedness of $hr=1/A-U_1/D_1$.
Since $\theta=\pi^{-1}\arctan(I/X_1)$, the derivative is strictly negative.
\end{proof}

\subsection{Contour integrals and Borel transforms}\label{subsec:sector}
To continue the transforms beyond the half-plane in Theorem~\ref{thm:borelhalf}, we first establish a zero-free sector for $\Phi$.

For $\Rea z>0$, let $C(z)=e^{-z}/\sqrt{2\pi z}$.
In the integrals $J_k$ in Section~\ref{subsec:boundarylandau}, replace $\log y$ by $\Log z$. Rotating the $J_1$ and $J_{-1}$ contours to the negative and positive imaginary axes, respectively, gives
\begin{equation}\label{eq:cosfourier}
 I(z)=\frac{J_{-1}(z)-J_1(z)}{2\ii}
 =\int_0^\infty e^{-3\pi v/2}
     \cos(v(1+\Log z-\log v))\dd v.
\end{equation}
On the lower circular arc $u=re^{-\ii\alpha}$, $0\leq\alpha\leq\pi/2$, the real part of the exponent in $J_1$ is
$r\cos\alpha(1+\log|z|-\log r)-r(2\pi-\alpha-\arg z)\sin\alpha$.
This gives vanishing large arcs; the small arcs vanish since $u\Log u\to0$.
For the upper rotation, use $J_{-1}(z)=\overline{J_1(\bar z)}$ and apply the same estimate at $\bar z$.
Both the original integrals and the rotated integrals extend continuously to $|\arg z|\leq\pi/2$, $z\ne0$, by dominated convergence; for the rotated integrals the exponential factor is bounded by $e^{-\pi v}$.
The identity therefore holds also on the imaginary axis.

\begin{lemma}\label{lem:sector}
The function $\Phi$ has no zeros in the sector $|\arg p|\leq3\pi/2$ on the logarithmic Riemann surface (the Riemann surface of the complex logarithm). Its logarithm, chosen real on $p>0$, satisfies uniformly in this sector
\[
 \Lambda(p)=O(|p|^{-1/2})\ (|p|\to\infty),\quad
 \Lambda(p)=O(1+|\log|p||)\ (|p|\to0).
\]
The assertion that $\Phi$ has no zeros in this sector is equivalent to the assertion that the entire Landau function $L$ has no zeros in the strip $|\Ima w|\leq3\pi/2$.
\end{lemma}
\begin{proof}
Theorem \ref{thm:landau} excludes zeros for $|\arg p|<\pi$.
The boundary values of $\Phi$ on the negative real axis have positive real part.
It remains to consider $\pi<|\arg p|\leq3\pi/2$.
In the closed right half-plane away from zero put
$P_-(z)=C(z)(J_0-J_1)(z)$ and $P_+(z)=C(z)(J_0-J_{-1})(z)$, in agreement with the definitions in Section~\ref{subsec:borelboundary}, where $\arg(-z)=\arg z-\pi$ and $\arg z+\pi$ respectively.
In the first quadrant $P_-$ is on the principal branch of $\Phi$, and is zero-free, including its boundary. To address the other branch, \eqref{eq:cosfourier} gives
\[
 P_-(z)-P_+(z)=2\ii C(z)I(z),\quad
 |I(z)|\leq \tfrac12\left(\tfrac1\pi+\tfrac1{2\pi}\right)=\frac3{4\pi}
 \quad(|\arg z|\leq\pi/2).
\]
The bound follows by integrating the two exponentials separately.
Write $z=a+\ii b$ in the closed first quadrant.
We claim that $P_-(z)=1+O(1/|z|)$ uniformly as $|z|\to\infty$.
If $b\geq |z|/2$, the Stieltjes integral is bounded in modulus by $\|\eta\|_1/b$. Otherwise $a\geq |z|/2$.
On $[a/2,3a/2]$, subtract $\eta(a)$ from the numerator.
The constant term contributes at most $\pi\eta(a)$ and the difference at most $a\sup_{[a/2,3a/2]}|\eta'|$.
Both bounds are exponentially small in $a$, and the rest of the integral is $O(1/a)$.
Thus $P_+(z)=1+O(|z|^{-1/2})$ uniformly.
Set $\ell=\log(1/|z|)$ near zero.
Substituting $u=v/\ell$ in $J_0-J_{-1}$ and using $|1-e^{2\pi\ii u}|\leq2\pi u$ gives $\ell^2(J_0-J_{-1})\to-2\pi\ii$ uniformly in the quadrant.
Thus $\arg P_+(z)=-\pi/2-\arg z/2+o(1)$.

On the positive real axis $\Rea P_+>0$.
On the imaginary axis $z=\ii r$, $r\geq1/25$, the Stieltjes formula gives $\Rea P_-\geq1$, while
$|P_--P_+|\leq3/(2\pi\sqrt{2\pi r})<1$.
For $0<r\leq1/25$, put $B_r(u)=(er/u)^u$.
Then
\[
 \Rea(J_0-J_{-1})(\ii r)
 =\int_0^\infty B_r(u)(\cos(\pi u/2)-\cos(5\pi u/2))\dd u .
\]
The cosine difference equals $2\sin(\pi u)\sin(3\pi u/2)$, which is nonnegative on $[0,2/3]$.
Since $B_r(0+)=1>B_r(1/2)$ and $\log B_r$ is concave, we have $B_r(u)\geq B_r(1/2)$ on $[0,1/2]$. Integrating the cosine difference on this interval gives the lower bound $6\sqrt2 B_r(1/2)/(5\pi)$ for its weighted contribution. A tangent-line upper bound on $\log B_r$ at $2/3$ gives a bound on the negative part beyond $2/3$:
\[
 \frac{2B_r(2/3)}{\log(2/(3r))}
 \leq\frac{2(2r)^{1/6}}{\log(2/(3r))}B_r(1/2)
 <0.47B_r(1/2).
\]
(The right-hand factor is increasing in $r$ on this interval, and substitution of $1/25$ verifies the bound.) Thus the real part of the difference of the $J$'s is positive.
As $\arg C(\ii r)=-\pi/4-r$ for these $r$, the argument of $P_+(\ii r)$ lies in $(-3\pi/4-r,\pi/4-r)\subset(-\pi,\pi)$.
The small- and large-radius estimates also keep the images of the two circular arcs off $(-\infty,0]$.
Since $L$ is entire, \eqref{eq:phi} with $\log p=\Log z+\pi\ii$ defines $P_+$ holomorphically on a neighborhood of the closed quarter-annulus. Its boundary image avoids $(-\infty,0]$ and has winding number zero about zero.
By the argument principle, $P_+$ has no zeros in the quarter-annulus.
Let the radii tend to zero and infinity. Conjugation supplies the remaining quadrant and the other branch.

Combining with the principal branch, this proves the sector assertion.
For a uniform estimate near zero, put $b=\log(1/|p|)$ and substitute $u=v/b$ in the integral for $L$.
Since $e^{u(1-\log u)}\leq e$ and $|\sin(\pi u)|\leq\pi u$, dominated convergence gives $b^2 L(-1-\log p)\to\int_0^\infty ve^{-v}\dd v=1$ uniformly for $|\arg p|\leq3\pi/2$.
Thus $\Phi(p)\sim\sqrt{2\pi/p}\,b^{-2}$ throughout the sector, which gives the bound on $\Lambda$ at zero. At infinity, $\Phi(p)\to1$ uniformly, and the chosen logarithm tends to zero. To pass from the sector to the strip for $L$, use $w=-1-\log p$ with the logarithm on the sector; the prefactor in $\Phi$ never vanishes.
\end{proof}

\subsection{Jumps across the branch cut}\label{subsec:jumps}
\begin{proof}[Proof of Corollary~\ref{cor:dispersion}]
The estimates in Lemma \ref{lem:sector} and the difference $P_--P_+=2\ii CI$ give $\Theta=O(e^{-\Rea z}|z|^{-1/2})$ at infinity in the closed right half-plane and boundedness near zero (the logarithmic modulus terms cancel in their difference, by the small-circle asymptotics).
It follows that inversion is absolutely convergent, locally H\"older continuous of every exponent less than $1/2$, and independent of the line by Cauchy's theorem.
For $\sigma$ sufficiently large the inversion integral is $O(e^{(x-1)\sigma}\sigma^{-1/2})$, by integrating $|\sigma+\ii v|^{-3/2}$ over the vertical line. Letting $\sigma\to\infty$ gives zero for $x\leq1$; choosing $\sigma=1/x$ for $x\geq1$ gives the logarithmic bound, by integrating $1/|z|$ near zero.

We next recover the moments.
Fix $p>0$ and choose $0<\sigma<p$.
Fubini's theorem gives the identity $\int_0^\infty e^{-px}S(x)\dd x=(2\pi\ii)^{-1}\int_{\sigma-\ii\infty}^{\sigma+\ii\infty}\Theta(z)/(z(p-z))\dd z$. Closing the contour to the right gives $\Theta(p)/p=\theta(p)/p$, since the clockwise orientation cancels the minus sign in the residue at $z=p$.
For $n\geq1$ we have
\[
 \int_1^\infty |S(x)|\int_0^\infty p^ne^{-px}\dd p\dd x
 =n!\int_1^\infty |S(x)|x^{-n-1}\dd x<\infty.
\]
Multiplying the Laplace identity by $p^n$ and integrating over $p>0$ therefore gives the first formula by \eqref{eq:landau}. Summing the geometric series for $|z|<1$ gives the second, then holomorphic continuation and the Sokhotski--Plemelj formula give the jump. No assertion of nonnegativity of $S$ is used.
\end{proof}
\begin{proof}[Proof of Corollary~\ref{cor:autjump}]
The expression for $\widehat C$ follows by differentiating the integral in Corollary~\ref{cor:dispersion} off the cut; the bound $S(u)=O(\log(2+u))$ justifies differentiation under the integral on compact subsets of the slit plane.

We first record a contour estimate also needed in Appendix~\ref{sec:hankel}.
For $|\arg z|\leq\pi/2$ and large $|z|$, consider $I(z)$.
In the integrals for $J_1$ and $J_{-1}$ rotated as in \eqref{eq:cosfourier}, translate the lower and upper vertical rays to $\Rea u=-d$, where $0<d<1/2$, joining them to zero along the two banks of the negative real axis.
On the translated rays the absolute value of the integrand is bounded by
\[
 C_d |z|^{-d}(1+|\Ima u|)^d e^{-\pi|\Ima u|}.
\]
Indeed, for $u=-a\mp\ii w$ with $0\leq a\leq d$ and $w\geq1$, the real part of the exponent is bounded by
$-a\log|z|+a\log(1+w)-\pi w+O_d(1)$ since $|\arg z|\leq\pi/2$.
For $0\leq w\leq1$, use boundedness of $u\Log u$.
Thus the same estimate with $d$ replaced by $a\in[0,d]$ shows that the connecting segments at infinity vanish.
The factors $u^j$ arising from $j$ applications of $z\partial_z$ also remain integrable.
On the lower bank $u=-t-\ii0$, the integrand of $J_1$ is $z^{-t}M(t)e^{\pi\ii t}$ and $\dd u=-\dd t$; the upper bank gives the opposite phase. Subtracting the two integrals gives, for every fixed integer $j\geq0$,
\begin{equation}\label{eq:phaseendpoint}
 (z\partial_z)^j I(z)
 =\int_0^d(-t)^j z^{-t}M(t)\sin(\pi t)\dd t
       +O_{d,j}(|z|^{-d}).
\end{equation}
Because $M(t)\sin(\pi t)=O(t)$ at zero, the last display is $O(\log^{-2-j}|z|)$ as $|z|\to\infty$.
We now fix $\sigma>0$ and write $z=\sigma+\ii v$ for the inversion integral.

For $v>0$ we have $P_-(z)=1+O(1/|v|)$ as $v\to+\infty$, and for $v<0$ the same estimate holds for $P_+(z)$ as $v\to-\infty$ (see Lemma~\ref{lem:sector} and its proof).
Let $\Delta\coloneqq P_--P_+=2\ii CI$ and take $P_*=P_-$ for $v>0$ and $P_*=P_+$ for $v<0$.
Both logarithms tend to zero as $|v|\to\infty$, so we may use the branch of the logarithm that vanishes at $1$.
Since $P_*^{-1}=1+O(1/|v|)$, we have
\[
 \log P_--\log P_+=\Delta/P_*+O(|\Delta|^2)
 =\Delta+O(|\Delta|/|v|+|\Delta|^2).
\]
The estimate $\Delta=O_\sigma(|v|^{-1/2}\log^{-2}|v|)$ therefore gives
\begin{align*}
 \Theta(z)&=e^{-z}A(z)+E(z),\quad
 A(z)\coloneqq\frac{I(z)}{\pi\sqrt{2\pi z}},\\
 E(z)&=O_\sigma(|v|^{-3/2}+|v|^{-1}\log^{-4}|v|)
 \quad (|v|\to\infty).
\end{align*}

Differentiate the truncated inversion integral defining $S$ in Corollary~\ref{cor:dispersion}.
The factor $1/z$ disappears.
The contribution from $E$ converges locally uniformly in $x$ and is locally Dini continuous, since
\[
 \int_{\R}|E(\sigma+\ii v)|\log(2+|v|)\dd v<\infty.
\]
Indeed, on a compact interval of $x$, with $0<h<1$, the modulus of continuity of that integral is bounded by a constant times the integral of
$(h+\min(2,h|v|))|E(\sigma+\ii v)|$ over $v$. Integrating this bound against $\dd h/h$ proves the Dini condition.

For the contribution from $e^{-z}A(z)$, integrate $e^{(x-1)z}A(z)$ by parts in $v$.
We have $A(z)=O(|v|^{-1/2})$ and $\partial_v A(z)=O(|v|^{-3/2})$ as $|v|\to\infty$.
Thus the differentiated integrals converge uniformly for $x$ in compact subintervals of $(1,\infty)$.
The limiting integral is locally H\"older continuous of every exponent $0<\alpha<1/2$: after integration by parts its kernel contains $\partial_v A(z)$, and $|v|^\alpha\partial_v A(z)$ is integrable at infinity.
The smooth factor $(x-1)^{-1}e^{(x-1)\sigma}$ is harmless on such subintervals.
Since the truncated integrals for $S$ and their derivatives converge locally uniformly there, $S$ is continuously differentiable, and the preceding estimates give local Dini continuity of $S'$.

Fix $x>1$ and choose $\chi\in C_c^\infty((1,\infty))$ with $\chi=1$ near $x$.
The portion containing $(1-\chi)S$ extends holomorphically across that neighborhood. Integration by parts gives
\[
 z\int_1^\infty\frac{\chi(u)S(u)}{(u-z)^2}\dd u
 =z\int_1^\infty\frac{(\chi S)'(u)}{u-z}\dd u .
\]
Put $g\coloneqq(\chi S)'$.
The function $g$ is locally Dini continuous because $S'$ is locally Dini continuous, $S$ is locally Lipschitz continuous, and $\chi$ is smooth.
On a symmetric interval about $x$, subtract $g(x)$ from $g(u)$.
The local Dini condition for $g$ bounds the absolute value of the resulting quotient at $z=x\pm\ii\varepsilon$ by an integrable function, namely $\omega_g(|u-x|)/|u-x|$, where $\omega_g$ is a local modulus of continuity.
The integral outside this interval has the same limit from either side.
The constant term on the symmetric interval has upper and lower limits $\pi\ii g(x)$ and $-\pi\ii g(x)$, respectively.
Thus both boundary values of the Cauchy integral exist, and their difference is $2\pi\ii g(x)$.
As $g(x)=S'(x)$ and $z\to x$, this yields \eqref{eq:autjump}.
\end{proof}
\section{Further results on Hankel determinants}\label{sec:hankel}
This appendix develops further consequences of the moment representations in Section~\ref{subsec:stieltjesmoments}.
We first study Hankel minors of fixed size, including refinements of their leading asymptotic formulas.
We then use orthogonal polynomials to study contiguous Hankel minors whose size grows with $n$.
Finally, we obtain continued fraction representations and Pad\'e approximants for the Borel--Laplace sums.
\subsection{Fixed minors and leading asymptotics}\label{subsec:fixedproof}
We first prove the fixed-minor asymptotic formula stated in Section~\ref{sec:tpall}.
The notation is that of Theorem~\ref{thm:fixedminor}.

\begin{proof}[Proof of Theorem~\ref{thm:fixedminor}]
Let $Y$ have the probability law $d\sigma_n^q/q_n$.
The variable $z=(Y-n)/\sqrt n$ converges in all fixed moments to a standard normal variable.
Set $X_n=\sqrt n\log(Y/n)$ and $h=\lfloor t\sqrt n\rfloor$ for fixed $t\in\R$.
For all sufficiently large $n$, the densities in Section \ref{sec:landau} give $y^h\dd\sigma_n^q(y)=\dd\sigma_{n+h}^q(y)$ even when $h<0$.
The scalar estimate \eqref{eq:mainasympt} then implies
\[
 \E e^{(h/\sqrt n)X_n}=\frac{q_{n+h}}{q_n n^h}\to e^{t^2/2}.
\]
Indeed $q_n\sim\Gamma(n+\delta_q)/(\sqrt{2\pi}\log^2 n)$, and the logarithm of the gamma ratio is $h\log n+h^2/(2n)+o(1)$.
Fix $T>0$.
The two grid points corresponding to $t=\pm(T+1)$ give a bound on $\E e^{T|X_n|}$ that is uniform for all sufficiently large $n$.
For $|t|<T$, the mean value theorem then bounds the error in replacing $h/\sqrt n$ by $t$ in the moment generating function by $O_{t,T}(n^{-1/2})$.
This proves weak convergence, and the exponential bound gives convergence of all moments.
The inequality
$|(Y-n)/\sqrt n-X_n|\leq X_n^2e^{|X_n|/\sqrt n}/(2\sqrt n)$
and the exponential bounds transfer this convergence to $z$.

Let $Y_1,\ldots,Y_k$ be independent copies of $Y$ and put $z_j=(Y_j-n)/\sqrt n$. Expand the entries of $\det((n+\sqrt n z_j)^{r_i})$ by the binomial theorem and apply the Cauchy--Binet formula.
The least sum of $k$ distinct degrees is $K$, and the corresponding coefficient determinant is $\det(\binom{r_i}{j-1})=\Delta(r)/\prod_{j<k}j!$.
This gives the following coefficientwise limit.
\[
 n^{-\sum_i r_i+K/2}\det((n+\sqrt n z_j)^{r_i})
 \to\frac{\Delta(r)}{\prod_{j<k}j!}\Delta(z).
\]
Use this for both determinants in \eqref{eq:andreief}.
The product has fixed degree, so its integral tends to the Gaussian integral by moment convergence and independence.
For independent standard normal variables $Z_i$,
$\E\Delta(Z)^2/k!=\prod_{j<k}j!$, by the squared norms of monic Hermite polynomials (or the Gram determinant).
This proves \eqref{eq:fixedmain}.
\end{proof}

\subsection{Differentiable asymptotic expansions and adjacent ratios}
Write
\[
 F_m(y)=\theta(y)/C(y),\quad F_c(y)=-\theta'(y)/C(y),\quad
 \mathcal D=y\partial_y,\quad \ell=\log y,
\]
where $C(y)=e^{-y}/\sqrt{2\pi y}$.
Put
$\beta_q=\mathcal D\log F_q$ and $\gamma_q=\mathcal D\beta_q$ for $q=m,c$.
The differentiable expansions in the next lemma will be used not only for adjacent ratios but for determinants whose leading terms cancel.

\begin{lemma}\label{lem:phase}
For each fixed nonnegative integer $j$, as $y\to\infty$,
\begin{align}
 \mathcal D^jF_q(y)&=(-1)^j(j+1)!\ell^{-j-2}
     \left(1+O_j\left(\frac{1+\log\ell}{\ell}\right)\right),\label{eq:phaseD}\\
 \beta_q(y)&=-\frac2\ell+
     \frac{2\log\ell+2\gamma-3}{\ell^2}
     +O\left(\frac{(1+\log\ell)^2}{\ell^3}\right),\label{eq:phasebeta}\\
 \gamma_q(y)&=\frac2{\ell^2}+O\left(\frac{1+\log\ell}{\ell^3}\right),
 \quad \mathcal D\gamma_q(y)=O(\ell^{-3}).\label{eq:phasegamma}
\end{align}
Here $\gamma$ denotes Euler's constant. Also, as $y\downarrow0$, with $b=\log(1/y)$,
\begin{equation}\label{eq:originphase}
 -\theta'(y)\sim\frac{2}{yb^2},\quad
 \beta_m(y)\to\frac12,\quad \beta_c(y)\to-\frac12 .
\end{equation}
In particular, both $\beta_q$ are bounded on the positive real axis.
The function $F_m$ is bounded there, while $F_c$ is bounded on $[1,\infty)$.
\end{lemma}
\begin{proof}
Use the notation and contour representations from Sections~\ref{subsec:boundarylandau} and \ref{subsec:sector}.
For the large-$z$ estimates below, fix $0<\beta<\pi/2$ and restrict $z$ to $|\arg z|\leq\beta$.

For each fixed $0<d<1/2$, the contour translation in Section~\ref{subsec:jumps} gives \eqref{eq:phaseendpoint} for every fixed derivative order $j$.
The bound there is uniform on the closed subsectors considered here.
The analytic continuation of the real part,
$R(z)=C(z)(J_0-(J_1+J_{-1})/2)(z)$, satisfies $R(z)=1+O(1/z)$ uniformly in each such closed sector. Rotating the contour in $J_0(z)$ to the ray $u=zt$ gives $C(z)J_0(z)=\sqrt{z/(2\pi)}\int_0^\infty e^{-z(t\log t-t+1)}\dd t$.
The phase $\phi(t)=t\log t-t+1$ is strictly convex.
Near the minimum at $t=1$, use $v=\operatorname{sgn}(t-1)\sqrt{2\phi(t)}$.
On a symmetric interval in $v$ the odd term in the Jacobian integrates to zero, giving $C(z)J_0(z)=1+O(|z|^{-1})$.
The remaining part is exponentially small since $\Rea z\geq |z|\cos\beta$.
The rotated $J_{\pm1}$ are bounded, and Cauchy's estimates on a slightly larger sector give $\mathcal D^j(R-1)=O_j(1/y)$ on the real axis.
The expression
$\theta(y)=\pi^{-1}\arctan(C(y)I(y)/R(y))$
therefore gives $F_m=I/(\pi R)+E$ on the positive real axis for large $y$.
For each fixed $j\geq0$, $\mathcal D^j E$ is exponentially small.
This follows from the Taylor series of the arctangent at zero and Cauchy's estimates on a slightly larger sector contained in the right half-plane.

At zero,
$M(t)\sin(\pi t)=\pi t\{1+t(\log t-1)+O(t^2(1+|\log t|)^2)\}$.
Substitute $v=t\ell$ in \eqref{eq:phaseendpoint}, expand on $v\leq\sqrt\ell$, and bound the remaining integrals by exponential decay.
In particular,
\begin{align*}
 F_m&=\ell^{-2}\left(1+\frac{1-2\gamma-2\log\ell}{\ell}
            +O\left(\frac{(1+\log\ell)^2}{\ell^2}\right)\right),\\
 \mathcal D F_m&=-2\ell^{-3}-(5-6\gamma-6\log\ell)\ell^{-4}
              +O\left(\frac{(1+\log\ell)^2}{\ell^5}\right).
\end{align*}
Here $\int_0^\infty e^{-v}v^h\log v\dd v=h!(\sum_{i=1}^h1/i-\gamma)$.
For $q=m$, applying \eqref{eq:phaseendpoint} separately for each $j$ gives \eqref{eq:phaseD}.
Substituting the two expansions above into $\beta_m=(\mathcal D F_m)/F_m$ gives \eqref{eq:phasebeta}.
Using the estimates for the first three derivatives of $F_m$ in the quotient rule gives \eqref{eq:phasegamma}.
The exact identity
$F_c=F_m\{1+(1/2-\beta_m)/y\}$
transfers these estimates to $F_c$.
Indeed, for every fixed $j\geq0$ we have $\mathcal D^j((1/2-\beta_m(y))/y)=O_j(y^{-1})$ by the estimates for $F_m$ and its derivatives.

For the behavior at zero put $X=J_0-\Rea J_1$ and $b=\log(1/y)$.
In the original integrals, $\mathcal D^j$ inserts $u^j$.
The change $u=v/b$, dominated by a fixed polynomial times $e^{-v}$ because $e^{u(1-\log u)}\leq e$, gives
\[
 \mathcal D^jX\sim 2\pi^2(j+2)!b^{-j-3},\quad
 \mathcal D^jI\sim 2\pi(j+1)!b^{-j-2}.
\]
The bounds $1-\cos(2\pi u)\leq2\pi^2u^2$ and $|\sin(2\pi u)|\leq2\pi u$ justify domination.
For $X/I$ the quotient rule now yields $X/I\sim2\pi/b$, $\mathcal D(X/I)\sim2\pi/b^2$, and $\mathcal D^2(X/I)\sim4\pi/b^3$.
Since $\theta=1/2-\pi^{-1}\arctan(X/I)$, it follows that
$\mathcal D\theta\sim-2/b^2$ and $\mathcal D^2\theta\sim-4/b^3$.
Together with
$\beta_m=1/2+y+\mathcal D\theta/\theta$ and
$\beta_c=-1/2+y+\mathcal D^2\theta/\mathcal D\theta$,
this proves \eqref{eq:originphase}. Positivity and smoothness on compact subintervals, with the endpoint estimates, give the boundedness assertions.
\end{proof}

\begin{proposition}\label{prop:ratio}
For $q=m,c$ and $\ell=\log n$,
\[
 \frac{q_{n+1}}{q_n}
 =n+\delta_q-\frac2\ell+
     \frac{2\log\ell+2\gamma-3}{\ell^2}
     +O\left(\frac{(1+\log\ell)^2}{\ell^3}\right)
 \quad(n\to\infty).
\]
\end{proposition}
\begin{proof}
Set $A=n+\delta_q$.
In both cases
$q_n=\int_0^\infty y^{A-1}e^{-y}F_q(y)\dd y/\sqrt{2\pi}$.
Integration by parts gives
$q_{n+1}/q_n=A+\E_{n,q}\beta_q(Y)$,
where the expectation is for this density divided by $q_n$.
There is no boundary term by Lemma \ref{lem:phase}.
This distribution is a Gamma$(A,1)$ law tilted by $F_q$.
On
$|y-n|\leq n^{2/3}$, equation \eqref{eq:phasegamma} gives $\beta_q(y)-\beta_q(n)=O(n^{-1/3}\ell^{-2})$ by integration in $\log y$.
This error is smaller than the stated remainder.
The complement above $y=1$ is exponentially small after normalization by the gamma integral, using boundedness of $F_q$ there and the usual gamma concentration estimate.
For $0<y<1$ the original measures $\theta(y)\dd y$ and $-\theta'(y)\dd y$ have finite mass, so their contributions, after division by the gamma integral, are exponentially small as well.
By \eqref{eq:mainasympt}, the normalizing factor relative to the gamma law satisfies $\sqrt{2\pi}\,q_n/\Gamma(A)\sim(\log n)^{-2}$.
The tilted law thus assigns the tails probability $O(e^{-c'n^{1/3}})$ for some $c'>0$.
Since $\beta_q$ is bounded, their contribution to $\E_{n,q}\beta_q(Y)$ is smaller than the stated error.
\end{proof}

\subsection{Fixed minors: logarithmic and curvature corrections}
Define the polynomial in $a$
\[
 P_{r,s}(a)=\det((a)_{r_i+s_j})_{i,j=1}^k,\quad
 \kappa_{r,s}=\frac{[a^{E-1}]P_{r,s}(a)}{C_{r,s}},
\]
taking $\kappa_{r,s}=0$ when $E=0$.
The polynomial has degree $E$ and leading coefficient $C_{r,s}$, as follows by the same normalized determinant argument for a Gamma$(a,1)$ law.

\begin{theorem}\label{thm:fixedrefined}
Let $q=m$ or $c$ and put $\ell=\log n$.
For fixed index lists $r,s$ as in Theorem~\ref{thm:fixedminor},
\begin{align}
 \frac{D_{r,s}^{(q)}(n)}{q_n^k C_{r,s}n^E}
 ={}&1+\frac{E\delta_q+\kappa_{r,s}}n-\frac{2E}{n\ell}
       \notag\\
 &+\frac{2E\log\ell+(2\gamma-3)E+2K}{n\ell^2}
       +o\left(\frac1{n\ell^2}\right).\label{eq:refined}
\end{align}
In particular for contiguous indices,
\begin{align}
 \frac{H_k^{(m)}(n)}{m_n^k n^K\prod_{j<k}j!}
 &=1+\frac{K(2k-7)}{6n}-\frac{2K}{n\ell}
    +\frac{K(2\log\ell+2\gamma-1)}{n\ell^2}
    +o\left(\frac1{n\ell^2}\right),\label{eq:refinedm}\\
 \frac{H_k^{(c)}(n)}{c_n^k n^K\prod_{j<k}j!}
 &=1+\frac{K(2k-1)}{6n}-\frac{2K}{n\ell}
    +\frac{K(2\log\ell+2\gamma-1)}{n\ell^2}
    +o\left(\frac1{n\ell^2}\right).\label{eq:refinedc}
\end{align}
\end{theorem}
\begin{proof}
Let $Y$ have law $\sigma_n^q/q_n$.
We compare $Y$ with a Gamma$(a,1)$ random variable $G$, where $a=n+\delta_q+\beta_q(n)$.
This choice of $a$ cancels the term linear in $\log(y/n)$ in the expansion of the logarithm of the density ratio at $y=n$.
The tilted density of $Y$ relative to $G$ is $R_n/\E_G R_n$, where
\[
 R_n(y)=\frac{F_q(y)}{F_q(n)(y/n)^{\beta_q(n)}}.
\]
For $n/2\leq y\leq3n/2$ and $z=(y-n)/\sqrt n$, Taylor expansion of $\log F_q$ in the variable $\log(y/n)$, using Lemma \ref{lem:phase}, gives
\[
 R_n(y)=1+\frac{\gamma_q(n)}{2n}z^2+
 O\left(\frac{|z|^3}{n^{3/2}\ell^2}
         +\frac{z^4}{n^2\ell^4}\right).
\]
For any fixed polynomial $P$, the expectation under $G$ of the absolute error multiplied by $|P(z)|$ is $o(1/(n\ell^2))$.
On the central interval this follows from uniform boundedness of all fixed standardized gamma moments. Outside it and for $y\geq1$, $\beta_q(n)<0$ and $|\beta_q(n)|=O(1/\ell)$ imply $R_n(y)\leq C_1\ell^2(1+y/n)$. Gamma concentration and Cauchy--Schwarz handle this contribution.
For $y<1$, reverting to the original density bounds the tilted expectation by $n^{O(1)}\ell^2 n^{\beta_q(n)}/\Gamma(a)$ times a finite mass of $\theta(y)\dd y$ or $-\theta'(y)\dd y$.
The un-tilted small tail is also negligible.
Thus the weighted error estimate holds on the whole axis for both $q$.

In \eqref{eq:andreief}, normalize the product of the two determinants by $n^E$ and denote the resulting polynomial of $z_1,\ldots,z_k$ by $V_n$.
By the proof of Theorem \ref{thm:fixedminor}, $V_n$ converges coefficientwise to $\Delta(r)\Delta(s)\Delta(z)^2/(\prod_{j<k}j!)^2$.
Taking independent Gamma$(a,1)$ variables $G_i$ and writing $z_i=(G_i-n)/\sqrt n$, the fixed-degree weighted error bound gives
\begin{align*}
 \frac{D_{r,s}^{(q)}(n)}{q_n^k P_{r,s}(a)}
 ={}&1+\frac{\gamma_q(n)}{2n}
   \left(\frac{\E[V_n\sum_i z_i^2]}{\E V_n}-k\E z_1^2\right)
   +o\left(\frac1{n\ell^2}\right).
\end{align*}
To evaluate the first term in parentheses, put $I(t)=\int_{\R^k}e^{-t\sum_i z_i^2/2}\Delta(z)^2\dd z$ for $t>0$.
By homogeneity, $I(t)=t^{-k/2-K}I(1)$.
Differentiating at $t=1$ gives the limit $-2I'(1)/I(1)=k+2K$ for the first term.
Since $k\E z_1^2\to k$, the difference tends to $2K$.
The relative correction caused by curvature is therefore $K\gamma_q(n)/n$.

Now expand $P_{r,s}(a)=C_{r,s}a^E(1+\kappa_{r,s}/a+O(a^{-2}))$. Equations \eqref{eq:phasebeta} and \eqref{eq:phasegamma} give \eqref{eq:refined}; the curvature contributes precisely $2K/(n\ell^2)$.
For contiguous indices the monic Laguerre norm formula yields
$P_{r,s}(a)=\prod_{j<k}j!(a)_j$,
so $E=K$ and $\kappa_{r,s}=K(k-2)/3$. To see this directly, index rows and columns by $0,\ldots,k-1$. Factor $(a)_i$ out of row $i$.
The remaining column $j$ consists of the values of the monic polynomial $(a+i)_j$ in $i$. Its determinant is the Vandermonde determinant $\prod_{j<k}j!$. Substitution gives \eqref{eq:refinedm} and \eqref{eq:refinedc}.
\end{proof}

Corollary \ref{cor:zetaminor} transfers \eqref{eq:fixedmain} and \eqref{eq:refined} with $q=c$ to the negative-integer special values of $Z_f$.
In particular, for fixed $r,s$ and $n\to\infty$,
\[
 \det(Z_f(-n-r_i-s_j))\sim
      (-1)^S e^S Z_f(-n)^k C_{r,s}n^E .
\]
The relative correction terms are exactly those in \eqref{eq:refined} for $q=c$.

\subsection{Orthogonal polynomials and recurrence coefficients}\label{subsec:op}
We record identities that give control when the number of rows increases.
Fix $n$ and $q$ in the range of \eqref{eq:shiftmoment}.
Let $p_j$ denote the monic orthogonal polynomial of degree $j$ for $\sigma_n^q$, with $p_0=1$.
In Sections~\ref{subsec:op}--\ref{subsec:pade}, the notation $d_j$ is used for a recurrence coefficient of the orthogonal polynomials, rather than for the coefficient $d_j$ defined in Section~\ref{subsec:matrix}.
Let $h_j=\int p_j^2\dd\sigma_n^q$. All norms are positive, and
\[
 h_j=\frac{H_{j+1}^{(q)}(n)}{H_j^{(q)}(n)},\quad
 yp_j=p_{j+1}+d_jp_j+\lambda_jp_{j-1},\quad
 \lambda_j=\frac{h_j}{h_{j-1}}\quad(j\geq1),\quad \lambda_0=0 .
\]
The recurrence is valid also for $j=0$ with the last term absent.
Put $A=n+\delta_q$, and let $w(y)\dd y=\dd\sigma_n^q(y)$ and
$\nu_j(\varphi)=\int\varphi p_j^2w\dd y/h_j$.
The logarithmic derivative identity $(yw)'=(A-y+\beta_q(y))w$ and integration by parts give
\begin{align}
 d_j&=A+2j+\nu_j(\beta_q),\label{eq:recd}\\
 \lambda_j&=\sum_{i<j}d_i+
       \frac1{h_{j-1}}\int_0^\infty\beta_q(y)p_jp_{j-1}w\dd y
       \quad(j\geq1).\label{eq:recl}
\end{align}
For \eqref{eq:recd} use $\int yp_j'p_jw=jh_j$.
For \eqref{eq:recl}, integrate $(yp_jp_{j-1}w)'$ and use orthogonality; the coefficient of $y^{j-1}$ in $yp_j'-jp_j$ is $\sum_{i<j}d_i$.
The boundary terms vanish at infinity by exponential decay and at zero by the endpoint estimates of Lemma \ref{lem:phase}; in the case $q=c,n=0$ in particular, $yw\sim2/\log^2(1/y)$. These arguments apply as well to tilted weights below.

For fixed $j$, convergence of all moments in the proof of Theorem~\ref{thm:fixedminor} and continuity of matrix inversion at the positive definite Gaussian Gram matrix give
\[
 n^{-j/2}p_j(n+\sqrt n z)\to\mathrm{He}_j(z)
\]
coefficientwise, where $\mathrm{He}_j$ is the monic Hermite polynomial for the standard normal law.
The weighted gamma comparison in Theorem \ref{thm:fixedrefined} gives errors $O_j(1/(n\ell^2))$ in the standardized fixed moments relative to Gamma$(a,1)$, $a=n+\delta_q+\beta_q(n)$.
For fixed $j$, the Gram matrices of the standardized variables converge to a positive definite Gaussian moment matrix.
The two Gram matrices differ by $O_j(1/(n\ell^2))$. Their inverses therefore differ by $O_j(1/(n\ell^2))$, as do the corresponding recurrence coefficients in the standardized variable. Returning to the original variable multiplies the errors in $d_j$ and $\lambda_j$ by $\sqrt n$ and $n$, respectively.
The Laguerre recurrence for Gamma$(a,1)$ now gives
\[
 h_j/q_n\sim j!n^j,\quad
 d_j=a+2j+O_j(n^{-1/2}\ell^{-2}),\quad
 \lambda_j=j(a+j-1)+O_j(\ell^{-2}).
\]
The identity for the $h_j$ also follows directly from \eqref{eq:fixedcontig}.

In the other limit, with $n$ fixed and $j\to\infty$, boundedness of $\beta_q$ in \eqref{eq:recd}--\eqref{eq:recl} and Cauchy--Schwarz imply $d_j=2j+O_n(1)$ and
$\lambda_j=j^2+O_n(j)+O(\sqrt{\lambda_j})$, hence $\sqrt{\lambda_j}=j+O_n(1)$.
Consequently the zeros of $p_N$, divided by $N$, have limiting empirical distribution
\[
 \frac{1}{2\pi}\sqrt{\frac{4-x}{x}}\ \mathbf1_{(0,4)}(x)\dd x .
\]
Let $J_N$ be the symmetric Jacobi matrix of size $N$ with diagonal entries $d_j$ and off-diagonal entries $\sqrt{\lambda_j}$.
For each fixed integer $h\geq0$, the normalized trace $N^{-1}\operatorname{Tr}((J_N/N)^h)$ tends to
$\int_0^1t^h[z^0](2+z+z^{-1})^h\dd t=\binom{2h}{h}/(h+1)$:
expand the trace into closed paths of length $h$ and use the above recurrence asymptotics, with only $O(h)$ boundary positions.
The limiting moments are those of the displayed probability measure, as follows from the beta integral.
The row sums of the scaled Jacobi matrix are bounded by $4+O_n(1/N)$, so the moment limits imply weak convergence. Every neighborhood of either endpoint has positive mass under the limiting measure. Together with positivity of the zeros and the row sum bound, this shows that the smallest and largest scaled zeros tend to $0$ and $4$, respectively.
The limiting zero distribution also follows from Theorem 1.4 of the author's version of Kuijlaars and Van Assche \cite{KVA}, with $a(t)=t$ and $b(t)=2t$ in their notation.

\subsection{Growing contiguous minors}

The leading formula \eqref{eq:fixedcontig} has a sharp range of validity when the size of a contiguous minor increases with $n$.
The following result applies more generally to weights that are multiplicative perturbations of a gamma density.

\begin{theorem}\label{thm:transition}
Let $F$ be a positive $C^2$ function on $(0,\infty)$ and let $\delta\in\R$. Assume that $\beta(y)=yF'(y)/F(y)$ is bounded on $(0,\infty)$. Assume also that $y\beta'(y)$ is bounded on $[y_0,\infty)$ for some $y_0>0$.
For sufficiently large integers $n$, put
\[
 q_n=\int_0^\infty y^{n+\delta-1}e^{-y}F(y)\dd y,\quad
 H_k^{(q)}(n)=\det(q_{n+i+j})_{i,j=0}^{k-1}.
\]
For $k=k(n)\geq1$, set $K=k(k-1)/2$ and
\[
 T_k^{(q)}(n)=\frac{H_k^{(q)}(n)}{q_n^k n^K\prod_{j<k}j!}.
\]
If $k/n\to\tau\in(0,\infty)$, then
\begin{equation}\label{eq:growingT}
 \frac{\log T_k^{(q)}(n)}{n^2}\to
 \int_0^\tau(\tau-x)\log(1+x)\dd x.
\end{equation}
For arbitrary positive integers $k(n)$,
\begin{align}
 k/n^{1/3}\to t\in[0,\infty)&\quad\Longrightarrow\quad
 T_k^{(q)}(n)\to e^{t^3/6},\label{eq:transition}\\
 k/n^{1/3}\to\infty&\quad\Longrightarrow\quad
 T_k^{(q)}(n)\to\infty.\label{eq:transitiondiv}
\end{align}
In particular $T_k^{(q)}(n)\to1$ if and only if $k=o(n^{1/3})$.
\end{theorem}
\begin{proof}
Write $B=\sup_{y>0}|\beta(y)|$. Integration gives $|\log(F(y)/F(1))|\leq B|\log y|$.
Thus $n+\delta>B$ suffices for all nonnegative moments to exist and for the boundary terms in \eqref{eq:recd}--\eqref{eq:recl} to vanish. Those identities apply to the present weight with $A=n+\delta$ and $\beta$ in place of $\beta_q$.
In particular $d_j=n+2j+O(1)$ uniformly in $j,n$.
By Cauchy--Schwarz the cross term in \eqref{eq:recl} is $O(\sqrt{\lambda_j})$. Solving the resulting quadratic inequality gives
\[
 \lambda_j=j(n+j)+O(j+\sqrt{j(n+j)}).
\]
For $j\geq n$ the error is $O(j)$.
For $1\leq j<n$, subtract $\beta(n)$ from the cross term by orthogonality.
The hypotheses give $|\beta(y)-\beta(n)|\leq C|y/n-1|$: use the bound on $y\beta'(y)$ for $y/n\in[1/2,3/2]$ and boundedness of $\beta$ elsewhere.
The recurrence gives
\[
 \nu_{j-1}((y/n-1)^2)
 =\frac{\lambda_{j-1}+\lambda_j+(d_{j-1}-n)^2}{n^2}
 =O(j/n).
\]
The cross term is therefore $O(\sqrt{\lambda_j j/n})=O(j)$.
In both ranges $\lambda_j=j(n+j)+O(j)$ uniformly.

Using the Gram determinant product with $\lambda_j=h_j/h_{j-1}$, we obtain
\begin{align*}
 \log T_k^{(q)}(n)
 &=\sum_{j=1}^{k-1}(k-j)\log(\lambda_j/(jn))\\
 &=\sum_{j=1}^{k-1}(k-j)\log(1+j/n)
   +O\left(\sum_{j=1}^{k-1}\frac{k-j}{n+j}\right).
\end{align*}
For $k=o(n)$, expansion of the logarithm yields $(k^3-k)/(6n)+O(k^2/n+k^4/n^2)$, proving \eqref{eq:transition}.
For $k/n\to\tau>0$, the error is $O(n)$, and the Riemann sum gives \eqref{eq:growingT}.
Now let $k/n^{1/3}\to\infty$. There is a constant $C$ such that $\lambda_j/(jn)\geq 1+(j-C)/n$ for all $j\geq1$ and large $n$. Only the terms with $j<C$ can have negative logarithms, and their combined contribution is bounded below by $-O(k/n)$.
The middle third contributes at least a positive constant times $k^2\log(1+k/(7n))$, which tends to infinity and dominates the possible losses.
This proves \eqref{eq:transitiondiv}.
If $k/n^{1/3}$ does not tend to zero, a subsequence tends either to a positive finite limit or to infinity.
The corresponding limit of $T_k^{(q)}(n)$ differs from one.
\end{proof}

By Lemma~\ref{lem:phase}, this theorem applies to $q=m,c$ with $F=F_q/\sqrt{2\pi}$ and $\delta=\delta_q$.
In particular, \eqref{eq:fixedcontig} with variable $k$ holds exactly for $k=o(n^{1/3})$.
The transition does not depend on the specific logarithmic factor in the Landau phase.

The next result refines the estimate for the two measures obtained from the Landau function: it measures the determinant relative to a gamma weight with a shape parameter adjusted by $\beta_q(n)$.

\begin{theorem}\label{thm:growing}
Let $q=m,c$ and $k=k(n)\geq1$.
Set $a=n+\delta_q+\beta_q(n)$, $\ell=\log n$, and define
\[
 B_k^{(q)}(n)=\frac{H_k^{(q)}(n)}{q_n^k\prod_{j<k}j!(a)_j}.
\]
For $2\leq k=o(n)$,
\begin{equation}\label{eq:growingsmall}
 \log B_k^{(q)}(n)\sim\frac{k(k-1)}{n(\log n)^2}.
\end{equation}
If $k/n\to\tau\in(0,\infty)$, then
\begin{equation}\label{eq:growinglarge}
 \frac{(\log n)^2}{n}\log B_k^{(q)}(n)\to
 \int_0^\tau\left(\log^2(1+r)+2\operatorname{Li}_2\left(\frac r{1+r}\right)\right)\dd r.
\end{equation}
Here $\operatorname{Li}_2$ is the classical dilogarithm.
\end{theorem}
\begin{proof}
Write $H(y)=\log(F_q(y)/F_q(n))-\beta_q(n)\log(y/n)$ and interpolate the weights
\[
 w_t(y)=y^{a-1}e^{-y}e^{tH(y)},\quad 0\leq t\leq1.
\]
At $t=0$ this is the gamma weight, and at $t=1$ it is proportional to the original weight. Use the notation of Section~\ref{subsec:op} for the weight $w_t$, adding the index $t$.
In particular, $\nu_{j,t}$ denotes expectation with respect to the probability density $p_{j,t}^2w_t/h_{j,t}$. A Gram determinant is the product of the monic squared norms.
Since the derivative of $p_{j,t}$ in $t$ has degree less than $j$, differentiating a squared norm gives
$\partial_t\log h_{j,t}=\nu_{j,t}(H)$.
Since $\beta_q$ is bounded, $|H(y)|\leq C_1|\log(y/n)|$.
For sufficiently large $n$, this bound allows us to differentiate each fixed moment under the integral sign uniformly for $0\leq t\leq1$.
The coefficients of $p_{j,t}$ are differentiable because the Gram matrix is invertible.
The total mass is $h_{0,t}$, so differentiating the logarithm of $\prod_{j<k}h_{j,t}/h_{0,t}^k$ and integrating from $0$ to $1$ gives
\begin{equation}\label{eq:interp}
 \log B_k^{(q)}(n)=
  \int_0^1\sum_{j=0}^{k-1}(\nu_{j,t}(H)-\nu_{0,t}(H))\dd t .
\end{equation}

In \eqref{eq:recd}--\eqref{eq:recl} replace $A$ by $a$ and $\beta_q$ by the bounded function
$b_t(y)=t(\beta_q(y)-\beta_q(n))$.
The integration by parts is valid for all sufficiently large $n$ by the estimates on $H$ at zero and infinity. Uniformly in $j,t$ we obtain
\begin{equation}\label{eq:uniformrec}
 d_{j,t}=n+2j+O(1),\quad
 \lambda_{j,t}=j(n+j)+O(j+\sqrt{j(n+j)}).
\end{equation}
Indeed the sum of the $d_{i,t}$ is $j(n+j)+O(j)$ and the cross term is $O(\sqrt{\lambda_{j,t}})$, which gives this estimate by solving the resulting quadratic inequality. A separate integration by parts, using $\int p_{j,t}p_{j,t}'w_t=0$, gives
\[
 \nu_{j,t}\bigl((a-1+b_t)/y\bigr)=1 .
\]
Here the boundary value of $p_{j,t}^2w_t$ vanishes since $n$ is large.
Put $u=y/n$.
For large $n$, $a-1+b_t(y)\geq n/2$, so the last identity gives $\nu_{j,t}(u^{-1})\leq2$. Also, $\nu_{j,t}(u)=d_{j,t}/n=O(1)$ for $j\leq C_2 n$.
Since $|\log u|^m=o(u+u^{-1})$ at both endpoints for every fixed $m>0$, the powers $|\log u|^m$ are uniformly integrable in this range, uniformly in $t$. Integrating \eqref{eq:phasegamma} twice in the logarithmic variable gives
\begin{equation}\label{eq:Hbound}
 \ell^2 H(nu)\to\log^2u
 \text{ locally uniformly for }u>0,\quad
 |\ell^2 H(nu)|\leq C_3(1+|\log u|^3).
\end{equation}
For the bound, use $\gamma_q=O(\ell^{-2})$ on $|\log u|\leq\ell/2$; outside this interval use boundedness of $\beta_q$ and $\ell^2\leq4|\log u|^2$.

Suppose $j/n\to r\geq0$. Under $\nu_{j,t}$ the distribution of $u=y/n$ tends to the distribution of
$1+2r+2\sqrt{r(1+r)}\cos\omega$, where $\omega$ is uniform on $[0,2\pi]$. To verify this in moments, expand the diagonal entries of powers of the Jacobi matrix at index $j$ as sums of closed paths of fixed length.
By \eqref{eq:uniformrec}, all nearby normalized recurrence coefficients converge to the constants $1+2r$, $\sqrt{r(1+r)}$.
If $r=0$ all nonhorizontal paths vanish in the limit and the variable tends to 1.
For $r>0$ the boundary at index 0 is eventually out of reach.
The limiting moments are obtained by taking the constant Laurent coefficient of the corresponding constant-coefficient expression and equal the moments of the displayed variable.
It has compact support; tightness and moment determinacy give weak convergence.

For each bounded continuous test function, the limiting expectation depends continuously on $r$.
The argument applies to every sequence $t=t_n\in[0,1]$.
Thus, by passing to a convergent subsequence of $j/n$ if necessary, we obtain uniform convergence for $0\leq j/n\leq R$ and $0\leq t\leq1$ for each fixed $R$, with the limiting expectation evaluated at $r=j/n$. Apply \eqref{eq:Hbound} first on compact subintervals of $(0,\infty)$ and use uniform integrability to remove the truncation.
Put $b=\sqrt{r/(1+r)}$.
The nonconstant part of the limiting logarithm is $2\sum_{l\geq1}(-1)^{l+1}b^l\cos(l\omega)/l$. Parseval's identity gives
\begin{align*}
 \ell^2\nu_{j,t}(H)&\to
 \frac1{2\pi}\int_0^{2\pi}
   \left[\log\left(\left|\sqrt{1+r}+\sqrt r\,e^{\ii\omega}\right|^2\right)\right]^2\,\dd\omega\\
 &=\log^2(1+r)+2\sum_{l\geq1}\frac{(r/(1+r))^l}{l^2}.
\end{align*}
The limit at $r=0$ is 0.
The Riemann sum in \eqref{eq:interp} proves \eqref{eq:growinglarge}.

For $k=o(n)$ a smaller-order estimate is required. With $v=u-1$ and $h=(j+1)/n$, the centered scaled Jacobi entries a bounded distance from index $j$ are $O(\sqrt h)$ for $j<k$, so
$\nu_{j,t}(v^{2l})=O_l(h^l)$ for $1\leq l\leq4$, again by expanding closed paths. Directly from the three-term recurrence and \eqref{eq:uniformrec},
\[
 \nu_{j,t}(v^2)=
 \frac{\lambda_{j,t}+\lambda_{j+1,t}+(d_{j,t}-n)^2}{n^2}
 =\frac{2j+1}{n}+o(h)
\]
uniformly for $j<k$ and $t\in[0,1]$.
On $|v|\leq1/2$,
$\ell^2H(n(1+v))=(1+o(1))v^2+O(|v|^3)$,
by \eqref{eq:phasegamma}.
The eighth moment bound gives $\nu_{j,t}(\mathbf{1}_{\{|v|>1/2\}})=O(h^4)$.
By \eqref{eq:Hbound}, $\ell^2H(nu)$ has uniformly bounded second moment. Cauchy--Schwarz therefore bounds the contribution from $|v|>1/2$ by $O(h^2)$.
The fourth moment bound gives
\[
 \nu_{j,t}(|v|^3)=O(h^{3/2}),\quad
 \nu_{j,t}(v^2\mathbf1_{\{|v|>1/2\}})\leq4\nu_{j,t}(v^4)=O(h^2).
\]
The cubic remainder on $|v|\leq1/2$ contributes $O(h^{3/2})$, and the second estimate controls the tail of the quadratic approximation.
Thus $\ell^2\nu_{j,t}H=(2j+1)/n+o((j+1)/n)$ uniformly.
In \eqref{eq:interp}, subtract the $j=0$ expectation from each summand. After multiplication by $\ell^2$ the main terms sum to $\sum_{j<k}2j/n=k(k-1)/n$.
The total error is $o(k(k+1)/n)$, hence $o(k(k-1)/n)$ for $k\geq2$.
This proves \eqref{eq:growingsmall}.
\end{proof}

Equations \eqref{eq:growingsmall} and \eqref{eq:growinglarge} describe the correction to the gamma moment determinant, not just its leading Laguerre part.
In the fixed-size regime the term in \eqref{eq:growingsmall} reproduces the curvature contribution of Theorem \ref{thm:fixedrefined}.
The growing-size theorem concerns contiguous indices; no analogous uniformity for arbitrary moving row and column sets is asserted.

\subsection{Stieltjes continued fractions and Pad\'e approximants}\label{subsec:pade}
The moment representations also yield rational approximations to analytic sums of the formal generating functions.
Fix $n,q$ in the range of \eqref{eq:shiftmoment}; write $H_j=H_j^{(q)}(n)$ and $H_j^+=H_j^{(q)}(n+1)$.
We put $H_0=H_0^+=1$.
For $j\geq1$ these determinants are positive rational numbers.
In this subsection, $p_j$, $d_j$ and $\lambda_j$ refer to the monic orthogonal polynomials and their recurrence coefficients in Section~\ref{subsec:op}.
Define
\[
 \alpha_{2j-1}=\frac{H_j^+H_{j-1}}{H_jH_{j-1}^+},\quad
 \alpha_{2j}=\lambda_j/\alpha_{2j-1}\quad(j\geq1),\quad \alpha_0=0 .
\]
By the determinant formula, $p_j(0)=(-1)^jH_j^+/H_j$.
Substituting this in the three-term recurrence gives $d_j=\alpha_{2j}+\alpha_{2j+1}$ and $\lambda_j=\alpha_{2j-1}\alpha_{2j}$. Contraction of the Stieltjes continued fraction into the Jacobi continued fraction of the moment sequence thus gives the formal identity
\[
 \sum_{l\geq0}q_{n+l}t^l
 =\cfrac{q_n}{1-\cfrac{\alpha_1 t}{1-\cfrac{\alpha_2 t}{1-\cdots}}}.
\]
This is the classical Stieltjes construction for the two Euler characteristic sequences. Theorem \ref{thm:tp} gives $\alpha_i>0$ for $i\geq1$. Rationality follows from the determinant formulas, Theorem \ref{thm:matrix}, and $c_0=1/2$.
For the following asymptotic estimates, let $n\to\infty$ with $q$ fixed and put $a\coloneqq n+\delta_q+\beta_q(n)$ and $\ell\coloneqq\log n$ as in Section~\ref{subsec:op}.
For each fixed $j\geq1$, the recurrence estimates there give
$\alpha_{2j-1}=a+j-1+O_j(n^{-1/2}\ell^{-2})$ and
$\alpha_{2j}=j+O_j(n^{-1}\ell^{-2})$.
Indeed the odd coefficient is determined inductively by $d_{j-1}-\alpha_{2j-2}$, and the even coefficient is the quotient of $\lambda_j$ by the odd one; start with $\alpha_1=d_0$.

Let $S_n^{(q)}(x)=\int(1+xy)^{-1}\dd\sigma_n^q(y)$ and let $G_j(x)$, $G_j^+(x)$ be the $j$-point Gauss quadratures for this kernel with respect to $\sigma_n^q$ and $y\,\sigma_n^q$, respectively.
For $x>0$,
\[
 G_j(x)<S_n^{(q)}(x)<q_n-xG_j^+(x).
\]
The lower error is
\[
 S_n^{(q)}(x)-G_j(x)=
 \frac{\int p_j(y)^2(1+xy)^{-1}\dd\sigma_n^q(y)}{p_j(-1/x)^2}>0.
\]
To see this, subtract $p_j(y)^2/p_j(-1/x)^2$ from 1, divide by $1+xy$, and use exactness of the quadrature on polynomials of degree at most $2j-1$.
The upper bound follows by applying the same argument to the shifted measure and the identity
$S_n^{(q)}=q_n-x S_{n+1}^{(q)}$.
The lower and upper bounds are the $[j-1/j]$ and $[j/j]$ Pad\'e approximants, respectively, to the formal expansion of $S_n^{(q)}$ at $x=0$.
Indeed, Gaussian quadrature is exact through degree $2j-1$, and the factor $x$ in the upper bound shifts the order of agreement by one.
The lower bounds strictly increase: $G_j$ is the maximum over $\deg P<j$ of
$\int(2P-(1+xy)P^2)\dd\sigma_n^q$.
The maximizer is $P_*(y)=(1-p_j(y)/p_j(-1/x))/(1+xy)$. Its residual is orthogonal to all polynomials of degree less than $j$, and the functional is strictly concave. Gaussian quadrature gives the value $G_j$ at $P_*$. Allowing degree $j$ strictly increases the maximum because the directional derivative along $p_j$ is $2h_j/p_j(-1/x)\ne0$.
The upper bounds strictly decrease by the same argument for the shifted measure.

The quadrature measures have the same total mass and eventually every fixed moment, and have uniformly bounded higher moments as $j\to\infty$. They are tight and every weak limit has the required moments. Determinacy follows from the positive exponential moment of the corresponding measure (Corollary \ref{cor:determinacy}), so the quadratures converge weakly to it.
The kernels $(1+xy)^{-1}$ for $y\geq0$ are uniformly bounded on compact subsets of $\mathbb C\setminus(-\infty,0]$, and holomorphic there. Local uniform convergence of both rational bounds follows by normal families and identification on $x>0$.
In particular
\[
 xS_1^{(m)}(x)=\Lambda(1/x),\quad
 S_1^{(c)}(x)=\frac{\dd}{\dd x}(xS_1^{(m)}(x))\quad(x>0);
\]
the second identity follows by integration by parts.
Thus $\mathcal S_\pi Y(-x)=x S_1^{(m)}(x)$ and $\mathcal S_\pi C_{\rm form}(-x)=-x S_1^{(c)}(x)$ for $x>0$.
The rational bounds for $n=1$ approximate these sums after multiplication by $x$ and $-x$, respectively.

\section{Alternative analytic proofs}\label{app:alternative}
\subsection{The sign theorem and leading asymptotics}\label{subsec:analyticgrowth}
\begin{proof}[Alternative proof of Theorems~\ref{thm:sign} and \ref{thm:knownsign}]
The signs follow immediately from the positive weight in \eqref{eq:landau}.
To obtain the asymptotic formulas, we determine the behavior of the argument function $\theta$ at infinity directly, without using asymptotic estimates for the Euler characteristics:
\begin{equation}\label{eq:thetatale}
 \theta(y)\sim\frac{e^{-y}}{\sqrt{2\pi y}(\log y)^2}.
\end{equation}
Write $C(y)=e^{-y}/\sqrt{2\pi y}$, $R(y)=\Rea\Phi(-y-\ii0)$ and $I(y)=\Ima\Phi(-y-\ii0)/C(y)$.
We have $R(y)=1+O(y^{-1})$.
Put $H(u)\coloneqq\Ima\bigl(1/(1+W_{-1}(u/e))\bigr)$.
As $u\downarrow0$, the equation $W+\Log W=\log(u/e)-2\pi\ii$ on this branch gives
\[
 \Rea W_{-1}(u/e)\sim\log u,\quad
 \Ima W_{-1}(u/e)\to-\pi.
\]
Consequently $H(u)\sim\pi/(\log(1/u))^2$.
The formula for $\eta$ yields
\[
 I(y)=y\int_0^\infty e^{-uy}H(u)\dd u
      =\int_0^\infty e^{-v}H(v/y)\dd v .
\]
On $y^{-1/2}\leq v\leq y^{1/2}$ the ratio
$H(v/y)/(\log y)^{-2}$ is bounded and tends pointwise to $\pi$.
The excluded tails are negligible after multiplication by $(\log y)^2$, using boundedness of $H$.
Thus $I(y)\sim\pi/(\log y)^2$. Substitution into $\theta(y)=\pi^{-1}\arctan(C(y)I(y)/R(y))$ gives \eqref{eq:thetatale}.
Next put $F(y)=\sqrt{2\pi y}e^y\theta(y)$ and let $G_{n-1/2}$ be a gamma random variable with shape $n-1/2$ and rate 1.
Then
\[
 -a_n=\frac{\Gamma(n-1/2)}{\sqrt{2\pi}}\,\E[F(G_{n-1/2})].
\]
The function $F$ is bounded on the positive real axis and satisfies $F(y)\sim(\log y)^{-2}$.
A Chernoff bound gives $\Pr(|G_{n-1/2}-(n-1/2)|\geq n^{2/3})=O(e^{-cn^{1/3}})$ for some $c>0$.
Since $F$ is bounded, this event contributes $o((\log n)^{-2})$ to the expectation.
On the remaining interval $F(y)\sim(\log n)^{-2}$ uniformly, so $\E[F(G_{n-1/2})]\sim(\log n)^{-2}$.
The corresponding formula for $\Aut$ follows from $c_n=-na_n$ and Stirling's formula.
\end{proof}
This proof does not use the sign or asymptotic assertion of BV Theorem A as an assumption.
It uses the shifted gamma expansion of BV and the integral for $v_{2j-1}$ combined with Proposition 8.1 of BV, as specified in Section~\ref{subsec:mellin}, to obtain the representation of $\Phi$.
The imaginary part of $\Phi$ gives in the same way

\[
 -b_n\sim\frac{\Gamma(n-1/2)}{\sqrt{2\pi}(\log n)^2}.
\]
\section{Homotopy types of relative quotients of configuration spaces}\label{app:configuration}
\subsection{Configuration spaces and rooted forests}
In Lemma~\ref{lem:blockcoef} we computed the compactly supported Euler characteristic of a space of attachment positions.
In this appendix we determine the homotopy type of a relative quotient of the corresponding configuration space, thereby giving a homotopy-theoretic interpretation of the attachment coefficient.
We use the coordinate description of the moduli space of cactus products due to Griffin \cite[Sections 2, 3.2.5 and 5 of the preprint]{Griffin}, for finite connected based graphs $X_1,\ldots,X_b$ with basepoints at vertices and positive ranks $k_1,\ldots,k_b$.
Here we describe the full space, without any further coordinates fixed at the basepoints.
For $i\ne j$ use a coordinate $z_{ij}\in X_i$ indicating the point at which the branch containing $X_j$ is joined to $X_i$; if $i$ is not a strict ancestor of $j$, this coordinate is the basepoint $*_i$.
A rooted forest on the labels represents a graph obtained by identifying the basepoints of the root spaces to a global root and then joining each other space at its basepoint to a point in its parent.
The coordinates of all descendants in the same direct branch at $i$ are equal to the attachment point of that branch.
This gives a continuous map
\[
 \iota_F:\prod_{j\text{ nonroot of }F}X_{p(j)}\to\prod_{i\ne j}X_i.
\]
There is a left inverse obtained by projecting to the direct parent coordinates, so $\iota_F$ is an embedding.
Let $M$ be the union of its images over all rooted forests, with the subspace topology; this is Griffin's moduli space in the indicated coordinates.
No marking of a group or quotient by a group of automorphisms is imposed here.
For a nonempty subset $S$ of the labels let $M_{\geq S}$ be the union of the images for forests whose root set contains $S$, and $M_{>S}$ the union for root sets strictly containing $S$.
The latter is empty if $S$ is the full set of labels.
These are closed subspaces.
Write $q=b-|S|$, $r=\sum_i k_i$ and $k_S=\sum_{i\in S}k_i$ as in Lemma \ref{lem:blockcoef}.

\subsection{A decomposition of the relative quotients}
For each forest $F$ with root set exactly $S$, put $Y_F=\prod_{j\notin S}X_{p(j)}$ and let $A_F$ be its fat wedge, the subset where at least one direct attachment coordinate is the basepoint.
If no coordinate is the basepoint, the nonbasepoint coordinates in the ambient product give precisely the strict ancestor relation of $F$.
The transitive reduction of this relation recovers the direct parent relation, even if several children have the same attachment point.
Thus these open parts of the products for distinct $F$ are disjoint, and none of them meets $M_{>S}$.

If the coordinate of a child $j$ at its parent $i$ becomes the basepoint of $X_i$, replace its parent by the parent of $i$ (or declare $j$ a root if $i$ is a root).
In the former case, its new coordinate at the parent of $i$ is the old coordinate of $i$ there.
All ambient coordinates, including those of the descendants of $j$, remain the same.
This operation decreases the sum of the depths of all the vertices in the forest.
It follows by iterating that every point of $\iota_F(A_F)$ is either in $M_{>S}$ or in the image of a forest with root set $S$ and smaller sum of depths.

Starting from $M_{>S}$, attach the products $Y_F$ in increasing order of the sums of the depths, taking all forests with the same sum in a single step.
Each new product meets the union of the earlier products and $M_{>S}$ exactly in its fat wedge, and two products at the same step meet only in earlier steps.
These statements follow from recovery of the forest on the complement of the fat wedge and the preceding reduction of the depth.
All spaces and inclusions can be triangulated simultaneously: use finite subdivisions of the graph edges and the product polyhedra, with the finitely many equality and basepoint conditions made subpolyhedra.
In particular the inclusions in the filtration are cofibrations.
When $q\geq1$, the successive quotients of the resulting filtration of $M_{\geq S}/M_{>S}$ are therefore wedges, over the forests added at each step, of
\begin{equation}\label{eq:smashforests}
 Y_F/A_F=\bigwedge_{j\notin S}X_{p(j)}.
\end{equation}
Each based graph of rank $k$ is based homotopy equivalent to a wedge of $k$ circles, by collapsing a maximal tree containing the basepoint.
So the smash product in \eqref{eq:smashforests} is homotopy equivalent to a wedge of $\prod_{j\notin S}k_{p(j)}$ spheres of dimension $q$.

\subsection{Homotopy equivalence to wedges of spheres}
\begin{theorem}\label{thm:configuration}
For $q\geq1$, the relative quotient above satisfies
\begin{equation}\label{eq:quotientsphere}
 M_{\geq S}/M_{>S}\simeq\bigvee^{\,k_S r^{q-1}} S^q.
\end{equation}
For $q=0$, the pair $(M_{\geq S},M_{>S})$ is a point and the empty set.
\end{theorem}
\begin{proof}
For $q\geq1$, the filtration starts with a point in the quotient and all its stages are connected.
The long exact sequences of the successive cofibrations, together with \eqref{eq:smashforests}, show that the reduced integral homology is free and concentrated in degree $q$, with rank given by the sum of the numbers of spheres at the steps.
Applying the polynomial version of the rooted forest count in Lemma \ref{lem:blockcoef} with $x_i=k_i$ gives total rank $k_S r^{q-1}$.
For $q=1$ the quotient is a connected finite graph and hence has the asserted homotopy type.
For $q\geq2$ all the successive quotients are simply connected.
If the previous stage is simply connected, collapsing it induces an isomorphism of fundamental groups by van Kampen's theorem (the inclusions are cofibrations and the spaces are connected CW complexes).
Inductively the entire quotient is simply connected.
The Hurewicz theorem then shows that it is $(q-1)$-connected and every generator of its degree-$q$ homology is represented by a map from $S^q$.
Choose such maps for a basis and take their wedge.
This is a homology equivalence between simply connected CW complexes, hence a homotopy equivalence by the Whitehead theorem.
For $q=0$ every label is a root, so the only configuration is the common wedge at the basepoints.
\end{proof}

In particular the relative Euler characteristic of the pair with $q\geq1$ is $(-1)^q k_S r^{q-1}$, exactly the attachment coefficient \eqref{eq:attach}.
The theorem concerns the space of attachment positions for fixed local graphs.
It does not assert a homotopy decomposition of outer space itself, of a quotient by graph automorphisms, or of the corresponding spaces with additional coordinates held fixed.

\end{document}